\documentclass[11pt,a4paper,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=160mm,top=24mm,bottom=26mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[unicode,bookmarksnumbered=true,bookmarksdepth=2,linktoc=all]{hyperref}
\definecolor{ink}{RGB}{22,60,95}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Edge bounds for a matching game with unrestricted vertex requests},
  pdfauthor={Youcheng Wang},pdfsubject={Extremal graph theory},
  pdfkeywords={matching game, vertex deletion, extremal graphs, entropy, random graphs}}
\newcommand{\runningtitle}[1]{\markright{\normalfont\small
  \textsc{Youcheng Wang}\hfill #1\hfill}}

\runningtitle{Matching with unrestricted requests}
\makeatletter
\renewcommand*\l@section[2]{\addpenalty{-100}\vskip3pt
  \@dottedtocline{1}{0em}{3.35em}{\bfseries #1}{#2}}
\makeatother
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newcommand{\head}[1]{\par\medskip\noindent\phantomsection\textbf{#1.}\enspace\ignorespaces}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathsf H}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\eps}{\varepsilon}

\newcommand{\ind}{\mathbf 1}
\newcommand{\Os}{O^{*}}
\newcommand{\pool}{\mathcal P}
\newcommand{\qedmark}{\unskip\nobreak\hfill\ensuremath{\square}\par}
\newcommand{\us}[1]{Section~\ref{u:#1}}
\newcommand{\ue}[1]{\eqref{u-eq:#1}}
\newcommand{\ul}[1]{Lemma~\ref{u-lem:#1}}
\newcommand{\beginpart}[1]{\clearpage\part{#1}\runningtitle{#1}\setcounter{section}{0}%
  \renewcommand{\thesection}{\thepart.\arabic{section}}%
  \renewcommand{\theHsection}{\arabic{part}.\arabic{section}}}
\title{\bfseries Edge bounds for a matching game\\with unrestricted vertex requests}
\author{Youcheng Wang}
\date{}
\begin{document}
\maketitle
\begin{abstract}
On a graph of odd order, an adversary requests any surviving vertex and a responder must match it to a surviving neighbor. Both vertices are deleted. Let $f(n)$ be the minimum number of edges that allow the responder to reach a single vertex against every sequence of requests. We prove
\[
  c n^{5/3}(\log n)^{1/3}
  \ \le\ f(n)\ \le\
  n^{22/13}\exp\!\bigl(C(\log n)^{4/5}\bigr)
\]
for absolute constants $c,C>0$ and all sufficiently large odd $n$.
The lower bound holds even for the union of the edges used in the last eight rounds of plays of any one winning strategy. We construct a distribution on positions with seventeen vertices and compare two orders of revealing them. For the upper bound we use a hierarchy of cliques. We change the scale at which unmatched vertices are assigned to cliques, postponing the reservation of particular neighbors until the remaining sizes determine which reservations are needed.
\end{abstract}
\smallskip
\noindent\textit{2020 Mathematics Subject Classification.} Primary 05C35, 05C57. Secondary 05C70, 05C80.\\
\textit{Keywords.} Matchings, vertex deletion, extremal graph theory, entropy, random graphs.

\section*{Introduction}\addcontentsline{toc}{section}{Introduction}
All graphs are finite and simple. A singleton is \emph{good}. A graph $G$ of odd order at least three is good if for every $x\in V(G)$ there exists $y\in N_G(x)$ for which $G-\{x,y\}$ is good. Equivalently, the responder wins the game in the abstract. At any nonterminal position the adversary may request an isolated vertex, which ends the game in the adversary's favor. We write
\[
 f(n)=\min\{e(G): |V(G)|=n,\ G\text{ is good}\}\qquad(n\text{ odd}).
\]
The choice of the neighbor can depend on the entire history. A complete graph of odd order is good, so the minimum exists.

The freedom to request an isolated vertex changes the extremal question. In the Min-start matcher game of Goddard and Henning \cite[Theorem~1]{GH} the initiator must name a nonisolated vertex, and the responder can attain the ordinary matching number. For instance, a disjoint union of edges and one isolated vertex already gives a matching of size $(n-1)/2$. Here it loses on the first request. The generalized matcher game of Bachstein, Goddard and Lehmacher \cite{BGL} also restricts initiation to a legal placement. Our question concerns the number of available edges needed to guarantee a response even when the adversary can name any vertex.

\clearpage
\head{Results}
Fix a winning strategy $\mathcal S$. On the original vertex set, let $F_r(\mathcal S)$ have as edges all pairs deleted in the last $r$ rounds of at least one play consistent with $\mathcal S$. In particular, we take a union over plays with the strategy fixed throughout.
\begin{theorem}\label{thm:lower}
There is an absolute $c>0$ such that, for all sufficiently large odd $n$, every winning strategy $\mathcal S$ on an $n$-vertex graph satisfies
\[
 e(F_8(\mathcal S))\ge c n^{5/3}(\log n)^{1/3}.
\]
\end{theorem}
\begin{theorem}\label{thm:upper}
For every sufficiently large odd $n$ there exists a good graph on $n$ vertices with at most
\[
 n^{22/13}\exp\!\bigl(C(\log n)^{4/5}\bigr)
\]
edges, where $C$ is an absolute constant.
\end{theorem}
Since $F_8(\mathcal S)\subseteq G$, the two theorems give the bounds in the abstract. The exponents differ by $1/39$. We do not know whether $\log f(n)/\log n$ has a limit.

\head{Why the last eight rounds matter}
Build an auxiliary matching from nonedges of $F_8(\mathcal S)$ on a surviving set of odd order, covering all but one vertex. Whenever the adversary requests the unmatched vertex, the response exposes the former partner of the reply in the auxiliary matching. The last seventeen vertices encode eight pairs and a singleton. We construct many such records with small joint probabilities for every set of specified pairs. A large independent set in a good graph of odd order imposes a common-neighbor condition. Repeated use of this condition forces adjacencies among the recorded vertices. We use conditional entropy to show that these adjacencies contradict the probability bounds, using just the seven replies that lead from seventeen to three vertices.

\head{Why the construction uses several scales}
A fixed matching leaves the responder unable to deal with requests at the uncovered vertex. In the construction, potential partners are kept in cliques, and a vertex may rely on more than one clique. When an entire clique is released from that role, its remaining vertices must still be served. We control this cost by first following individual cliques, then groups of cliques, and finally selected sets of neighbors in individual cliques. A separate family of random labels allows those sets to be chosen after the requests have begun. Part~II starts with the parameter calculation and a guide to the different endgames.

\head{Probabilistic conventions}
Logarithms are natural unless a base is displayed. All asymptotic statements are for odd $n$ tending to infinity. Parts I and II have independent notation. In particular, the letter $H$ has different local uses in the two arguments.
\clearpage
\begingroup
\small
\tableofcontents\runningtitle{Contents}
\endgroup

\beginpart{The edges used in the last eight rounds}
\section{From an auxiliary matching to a random record}\label{sec:records}

Suppose that $F=F_8(\mathcal S)$ has fewer than $cn^{5/3}(\log n)^{1/3}$ edges, where $c$ will be a sufficiently small absolute constant. Request any remaining vertex whose degree in the \emph{original} $F$ exceeds
\[
 D=10^3 c n^{2/3}(\log n)^{1/3},
\]
until no such vertex remains. By the degree sum, there were fewer than $2n/10^3$ such vertices. Write $V$ for the surviving set and $H=F[V]$. Then
\[
 |V|\ge .99n,\qquad \Delta(H)\le D.
\]
Keep this particular history fixed. Every subsequent reachable position on at most seventeen vertices induces a good graph in $H$. Indeed, once such a position is reached, at most eight rounds remain. Every continuation of the strategy from that position therefore uses only edges of $F$. Earlier moves need not have this property.

Let $b=\lceil n/100\rceil$ and $\eps=10^{-5}$. Call the set of pairs across two disjoint $b$-subsets of $V$ a \emph{large cut}. We shall need the following sampling result.
\begin{lemma}[Auxiliary pairs]\label{lem:pairs}
If $c$ is sufficiently small, there is a random graph $K$ on $V$ with the following properties.
\begin{enumerate}
\item Every edge of $K$ is a nonedge of $H$ whose endpoints have at most $n^{1/3}\log n$ common neighbors in $H$.
\item Between any two disjoint edges of $K$ there are at most two edges of $H$.
\item With probability at least $1/2$, every large cut contains at least $10n$ edges of $K$.
\item For any $r$ distinct specified pairs, $1\le r\le 8$, the probability that all belong to $K$ is at most $(C_0 n^{-1+\eps})^r$, where $C_0$ is absolute.
\end{enumerate}
\end{lemma}

We prove this lemma in Sections~\ref{sec:conflict}--\ref{sec:walk}, independently of the game. We first explain how the last two properties work together. The third gives many opportunities to construct a record. Using each recorded pair only once improves the probability bound in the fourth property by an additional factor of $n$.

\head{Making a near-perfect matching}
Consider any auxiliary graph on $V$ meeting every large cut. Within the current surviving set, whenever some set $S$ of size $1\le |S|\le 2b$ has at most $|S|$ external neighbors in the auxiliary graph, request its surviving vertices until $S$ is empty. Repeat. The sum of the sizes of the successive sets cannot reach $b$. At the first crossing that sum would be $s<3b$, at most $2s$ vertices would have disappeared, and at most $s$ surviving vertices could have been neighbors of any of the chosen sets. The union of the sets and the at least $|V|-3s>b$ surviving nonneighbors yield an empty large cut.

Thus more than $|V|-2b$ vertices remain. Write $J$ for the remaining auxiliary graph, of odd order. For every $X\subset V(J)$, the number of components of $J-X$ is at most $|X|+1$. For $|X|\ge 2b$, even $2b$ components would give an empty cut by taking representatives. For $|X|<2b$ there must be a component of order at least $b$, since otherwise we could combine components until their order first reaches $b$, using fewer than $2b$ vertices. The union of the other components has size less than $b$, and, if nonempty, has size strictly less than $|X|$ by the stopping rule. This proves the component bound. Add a universal vertex. The resulting even graph satisfies Tutte's condition \cite{Tutte}, by the component bound when the universal vertex is deleted and by connectivity otherwise. A perfect matching in this graph gives a matching in $J$ missing just one vertex.

\head{A distribution on positions of order seventeen}
Always request the unmatched vertex. Delete the reply and its matching edge, leaving its former partner unmatched. At order seventeen record the eight remaining pairs and the singleton, and continue the same rule to order three, retaining the order in which the pairs were broken.

Condition $K$ on the event in Lemma~\ref{lem:pairs}(3). Starting from the same history on $V$ each time, produce $n$ records, deleting from the auxiliary graph after each play just its eight recorded pairs. Before each play every large cut is still met. Break all choices by a fixed rule and choose one of the $n$ records uniformly. Any specified collection of $r\ge 1$ distinct pairs can occur together in at most one record, and they must all have belonged to the original $K$. Thus, for $1\le r\le 8$,
\begin{equation}\label{eq:spread}
 \PP(\text{all $r$ pairs are recorded})\le
 \frac2n(C_0n^{-1+\eps})^r.
\end{equation}
No independence between the plays is needed.

\head{Reading the play backwards}
Let the final three vertices be the last intact pair $Q_0=\{a_0,b_0\}$, in a fixed order, and the exposed vertex $x_1$. In reverse step $s$, put back the reply $y_s$ and the requested vertex $x_{s+1}$. Thus
\[
 Q_s=\{x_s,y_s\}\in E(K),\qquad y_s\sim x_{s+1}\quad(1\le s\le 7),
\]
where $\sim$ denotes adjacency in $H$. Set
\[
 R_s=\bigcup_{i=0}^s Q_i,\qquad A_s=R_s\cup\{x_{s+1}\}\quad(0\le s\le 7).
\]
Each $H[A_s]$ is good. Condition once more on a most probable labeled adjacency pattern of the seventeen positions in $H$. This costs only an absolute constant in \eqref{eq:spread}.

Use entropy $\HH$ to base $n$ for the random vertices occupying positions, and define the deficit $\Delta(U)=|U|-\HH(U)$ for a set of positions $U$. Put
\[
 \alpha=\tfrac13-\eps,\qquad \sigma=10^{-3}.
\]
If $U$ contains $r\ge 1$ complete pairs, any one assignment has probability at most $n^{-r-1+\sigma}$ for large $n$, since $8\eps<\sigma$. Hence
\begin{equation}\label{eq:deficit}
 \Delta(U)\le |U|-r-1+\sigma .
\end{equation}
When positions are revealed in any order, a new position with at most $m$ conditional choices adds at least $1-\log_n m$ to the deficit. Every increment is nonnegative. A known neighbor gives at least $\alpha$ since $D\le n^{1-\alpha}$. Two known neighbors forming a recorded pair give at least $2\alpha$ by Lemma~\ref{lem:pairs}(1).

\section{Forced adjacencies in a record}

\begin{lemma}\label{lem:maj}
In a good graph on $2k+1$ vertices, $k\ge 1$, any independent set of size $k+1$ has a common neighbor.
\end{lemma}
\begin{proof}
For $k=1$ the two independent vertices must both be adjacent to the third. For $k>1$, request each vertex $z$ of the set in turn in separate plays. By induction there is a vertex outside the set adjacent to every member except possibly $z$. In the absence of a common neighbor it must miss $z$, so the $k+1$ choices of $z$ require distinct witnesses among only $k$ vertices.
\end{proof}

As long as $Q_0\cup\{y_1,\ldots,y_{s-1}\}$ is independent, its common neighbor in $A_{s-1}$ can only be $x_s$, since $x_l$ misses $y_l$ for $l<s$. For $s\le 7$ this uses up the two possible edges between $Q_s$ and $Q_0$, so $y_s$ misses both vertices of $Q_0$. If the $y$'s stay independent, this proves the assertion about $x_s$ through $s=8$.

\head{The first exception}
Otherwise, let $j$ be the first index at which $y_j$ is adjacent to some earlier $y$, and let $t$ be the number of such neighbors. Reveal $Q_0$, then $x_1,\ldots,x_j$, then $y_j$, then the earlier $y$'s. Each earlier $y$ sees $x_j$, and $t$ of them see both endpoints of $Q_j$. Consequently
\[
 j+\sigma\ \ge\ \Delta(R_j)\ \ge\ (2j+j-1+t)\alpha.
\]
For $j\le 7$ we have $(3j+1)\alpha>j+\sigma$. Thus $t=1$, and $y_j$ sees none of $x_1,\ldots,x_j$, since otherwise its own increment would give the same contradiction. Denote the unique earlier neighbor by $y_i$ and write
\[
 p=y_i,\quad q=y_j,\quad w=x_{j+1},\quad X=\{x_1,\ldots,x_j\},\quad
 S=Q_0\cup\{y_l:l<j,\ l\ne i\}.
\]
We have $|S|=|X|$, the only edge in $S\cup\{p,q\}$ is $pq$, $q$ misses $X$, and $x_i$ misses $p$.

\head{A forced reply at $w$}
In any good graph on $S\cup X\cup\{p,q,w\}$ satisfying these last conditions with $x_i\in X$ and $|X|\ge1$, a request at $w$ must be answered by $q$. A reply in $X$ or at $p$ leaves a majority independent set $S\cup\{q\}$ with no common neighbor. A reply in $S$ leaves $|X|=|S|+1$, with sets updated after each deletion. Now request the vertices of $X\setminus\{x_i\}$. Each answer must again be in $S$, since any other possible answer leaves $S\cup\{q\}$ as a majority independent set without a common neighbor. This would leave $x_i,p,q$ with $x_i$ isolated.

\head{Both ends of $Q_0$ see $w$}
Suppose $w$ misses an end of $Q_0$. Request $x_j$. A reply in $X$ or at $p$ or $w$ would leave the majority independent set $S\cup\{q\}$ without a common neighbor. Indeed, $w$ misses a member of $Q_0$, $p$ misses all of $S$, and $X$ misses $q$. The reply must be in $S$. Whenever the reply is $y_l$ request its partner $x_l$ next. The same argument applies while both members of $Q_0$ remain. Eventually a member of $Q_0$ is the reply. Now $S$ is nonempty and $X$ consists of $x_i$ and the partners of the surviving $y_l$ in $S$. A request at $w$ forces the reply $q$. But the remaining independent set $S\cup\{p\}$ is a majority, and each remaining $x$ misses its own partner in this set. This contradicts Lemma~\ref{lem:maj}.

\head{After the exception}
For $j<h\le 7$ we claim inductively that
\begin{equation}\label{eq:post}
 y_h\text{ has no neighbor in }A_{h-1},\qquad
 x_{h+1}\text{ sees all of }(Q_0\cup\{y_1,\ldots,y_h\})\setminus\{q\}.
\end{equation}
In $A_{h-1}$ reveal $Q_0$, all $x$'s, and the $y$'s in decreasing order. Every $x$ sees both ends of $Q_0$. Each $y_l$ sees $x_{l+1}$, and $y_i$ sees both ends of $Q_j$. Therefore
\[
 \Delta(A_{h-1})\ge (2h+h-1+1)\alpha,\qquad
 \Delta(R_h)\le h+\sigma .
\]
The increment for $y_h$ is less than $\alpha$, proving the first claim.

In $A_h$ request $w$ and then $y_{j+1},\ldots,y_h$. By the first claim and induction, these new $y$'s can only be answered by the equally numerous new vertices $x_{j+2},\ldots,x_{h+1}$. So the first reply must be in $A_j$. The graph induced by $A_j$ minus the first two deletions is good, as it is exactly what is left after the new $y$'s are exhausted. The forced reply at $w$ is thus $q$. Immediately after removing $w,q$ the set on the right of \eqref{eq:post} is a majority independent set. Its common neighbor must be $x_{h+1}$, the only neighbor of $y_h$. This proves \eqref{eq:post}.

\section{Two orders of revealing the replies}\label{sec:entropy}

Let $C=(a_0,b_0,x_1,\ldots,x_8)$, set $d=1-\alpha$, and put
\[
 e_s=d-\HH(y_s\mid C,y_{s+1},\ldots,y_7)\quad(1\le s\le7).
\]
These numbers are nonnegative since $x_{s+1}$ is a known neighbor. All eight $x$'s have both ends of $Q_0$ as neighbors. Revealing first $C$ and then the $y$'s in reverse order now gives
\begin{equation}\label{eq:budget}
 23\alpha+\sum_{s=1}^7 e_s\le\Delta(A_7)\le 8+\sigma,
 \qquad \sum_{s=1}^7e_s<0.335.
\end{equation}
If there is an exception then $e_i\ge\alpha$, since both members of $Q_j$ are known when $y_i$ is revealed. In particular $\sum_{s\ne i}e_s<0.002$.

Consider a set $J\subseteq\{1,\ldots,7\}$ such that $x_s$ sees all the earlier selected $y$'s for every $s\in J$, and all selected $y$'s have a common neighbor $z$. Let $P_s=(y_l:l\in J,\ l<s)$. Applying \eqref{eq:deficit} to the pair $Q_s$ gives $\HH(y_s\mid x_s)\ge 1-\sigma$. By conditioning and the chain rule,
\begin{align*}
 \HH(y_s\mid P_s)
 &\ge \HH(y_s\mid x_s)+\HH(P_s\mid x_s,y_s)-\HH(P_s\mid x_s)\\
 &\ge 1-\sigma-\sum_{\substack{l\in J\\l<s}}e_l.
\end{align*}
For the positive term involving $P_s$, use reverse order. Each entropy is at least $d-e_l$ because the conditioning variables form a subset of those in the definition of $e_l$. For the negative term, each entropy is at most $d$ since $x_s$ is known. Summing in forward order and giving $z$ first for the opposite bound yields
\begin{equation}\label{eq:subset}
 (\alpha-\sigma)|J|\le
 1+\sum_{l\in J}e_l\,|\{s\in J:s>l\}|.
\end{equation}

In the exceptional case omit $i,j,j+1$ from the seven indices, ignoring the last omission if $j=7$. At least four indices remain. Take $z=x_8$ if $j<7$ and $z=x_7$ if $j=7$. The omission of $j+1$ avoids any assumption about the earlier $y$-neighbors of $w$. The preceding section verifies the hypotheses of \eqref{eq:subset}. Its left side is greater than $1.32$ and its right side is less than $1+6\cdot 0.002$.

In the absence of an exception we can use \eqref{eq:subset} for every $J$, with $z=x_8$. Include $5,6,7$ and consider $4,3,2,1$ in that order. If the expected number already included is $u$, include the next index independently with probability $2/u$. Here $u$ is deterministic. Each new index has expected coefficient $2$ on the right of \eqref{eq:subset}, and the initial three have coefficients at most $2$. The update $u\mapsto u+2/u$ increases $u^2$ by $4+4/u^2$. Thus $\EE|J|\ge\sqrt{9+16+4/9}>5.04$. Equations \eqref{eq:budget} and \eqref{eq:subset} give
\[
 1.67<5.04(\alpha-\sigma)\le 1+2\sum_s e_s<1.67,
\]
a contradiction. This proves Theorem~\ref{thm:lower} subject to Lemma~\ref{lem:pairs}.

\begin{corollary}
For fixed $0<\gamma<1/2$, every $U$ with $|U|\ge (1/2+\gamma)n$ satisfies
$e(F_8(\mathcal S)[U])=\Omega_\gamma(n^{5/3}(\log n)^{1/3})$.
\end{corollary}
\begin{proof}
Request vertices outside $U$ until none remains. At least $2\gamma n$ vertices survive. Apply Theorem~\ref{thm:lower} to the continuation strategy, whose last eight rounds contribute only to the indicated induced graph.
\end{proof}

\section{A conflict graph on nonedges}\label{sec:conflict}

We now prove Lemma~\ref{lem:pairs}. Only the bounds on $|V|$ and $\Delta(H)$ are used. Write $A$ for the adjacency matrix of $H$. For a nonedge $P=\{x,y\}$ let
\[
 C_P=N_H(x)\cap N_H(y),\qquad B_P=N_H(x)\cup N_H(y).
\]
Call $P$ a candidate if
\[
 |C_P|\le L=n^{1/3}\log n,\qquad (A^3)_{xy}\le M=n(\log n)^2 .
\]
There are at most $nD^k$ walks of length $k$, so at most
$nD+nD^2/L+nD^3/M=o(n^2)$ pairs are excluded.

Form a graph $J$ whose vertices are the candidates, joining two disjoint candidates when at least three edges of $H$ run between them. We call such candidates conflicting. Every conflict gives an alternating three-edge path whose parity classes recover the two pairs. Thus $e(J)\le nD^3$. Every neighbor of $P$ in $J$ can be ordered as $(u,v)\in C_P\times B_P$. In particular, for each $z\in V$, at most $2D$ neighbors of $P$ contain $z$.

\begin{lemma}\label{lem:kfour}
The number of copies of $K_4$ in $J$ is at most $n^{29/6+o(1)}$. After discarding $o(n^2)$ candidates we may assume that each remaining candidate lies in at most $n^{2.9}$ copies.
\end{lemma}
\begin{proof}
Name one candidate $P=\{x,y\}$ and the other three $U_i=(u_i,v_i)\in C_P\times B_P$. If $v_i\sim v_j$ for some $i\ne j$, then after exchanging indices we have $v_j\sim u_i$ as well, so $v_j\in C_{U_i}$. Choose $P$, the three $u$'s, the two other $v$'s and finally $v_j$. This gives $O(n^2 L^4D^2)=n^{14/3+o(1)}$ choices as an upper bound.

Otherwise $v_1,v_2,v_3$ are independent. The conflict condition forces $u_i\sim v_j$ for $i\ne j$. Relabel so that $v_1,v_3\in N_H(x)$ and put $a=|N_H(v_1)\cap N_H(v_3)|$. If $a<\sqrt n$, choose $x$, then $v_1,v_3$, their common neighbor $u_2$, then $y\sim u_2$, and finally $u_1,u_3,v_2$. There are $O(nD^4\sqrt n\,L^2)$ possibilities.

If $a\ge\sqrt n$, choose $P,u_1,v_1$ first. Each possible $v_3$ gives at least $\sqrt n$ walks from $u_1$ to $v_1$ with first step to $v_3$. As $U_1$ is a candidate there are at most $M/\sqrt n$ choices for $v_3$. Choosing $u_2,u_3,v_2$ gives a bound of $O(n^2L^3D^2 M/\sqrt n)$. Both bounds are $n^{29/6+o(1)}$. The number of vertices of $J$ discarded in the last assertion is at most $4n^{29/6-2.9+o(1)}=o(n^2)$.
\end{proof}

\head{Weights}
Keep the notation $J$ after the deletion. Give every remaining candidate $i$ weight $w_i=1/n$. At any time the positive, unfrozen coordinates are \emph{active}. Unless specified otherwise, all graph sums below use just the active induced graph. Write
\[
 s=\sum_i w_i,\quad d_i=\sum_{j\sim_J i}w_j,\quad
 B=\sum_{ij\in E(J)}w_iw_j,\quad
 T=\sum_{\{i,j,k\}\text{ a triangle of }J} w_iw_jw_k.
\]
The last two sums count unordered subgraphs once. For sets $U,Y$ define
\[
 w(U)=\sum_{i\in U}w_i,\qquad e_w(U,Y)=\sum_{i\in U}w_iw(N_J(i)\cap Y).
\]
This counts ordered incidences when the sets overlap. The next lemma is a constant-parameter version of the weighted triangle dichotomy of Davies, Dhawan, Methuku, Nguyen and Seo \cite[Lemmas 5.1 and 5.2]{DDMNS}. We include in Section~\ref{sec:walk} a proof with the scale bound used here, following their neighborhood-walk method.

\begin{lemma}[Weighted triangles]\label{lem:weight}
For some absolute $C_*>0$, in any finite simple graph with positive vertex weights and maximum neighborhood weight at most $(\log n)^2$, either $T\le C_* B$ or there are sets $U,Y$ and an integer $1\le p\le 3t_0^2$, where $t_0=\lceil\log_2\max\{2,(\log n)^2\}\rceil$, with
\begin{equation}\label{eq:weight}
 w(U),w(Y)\le 2^p,\qquad e_w(U,Y)>24\bigl(pw(U)+2^{-p}\bigr).
\end{equation}
\end{lemma}

\section{Sampling pairs without creating conflicts}\label{sec:sample}
Start with $K$ empty. Before each update, as long as some active coordinate satisfies $w_i>q_*=n^{-1+\eps}$ or $d_i>(\log n)^2$, freeze one such coordinate, recomputing the neighborhood weights. Freezing retains the weight but removes the coordinate from active calculations. For the potential use
\[
 \Phi=B+\tfrac1{100}\mathcal E,\qquad
 \mathcal E=\sum_i w_i\log(nw_i),\qquad 0\log 0=0,
\]
where $\mathcal E$ includes frozen coordinates. An update either sets each coordinate to zero or does not decrease it. Thus every nonzero weight is at least $1/n$ and $\mathcal E\ge 0$. Initially
\[
 \Phi_0\le D^3/n=10^9c^3 n\log n .
\]
We make $R=10^8 n$ sampling attempts, counting null attempts, with additional reweightings when the triangle weight is too large.

All expectations for a single update are conditional on the preceding history. If a coordinate $w$ is set to zero with probability $r$ and to $w/(1-r)$ otherwise, its mean is preserved. Its expected contribution to the change of $\mathcal E$ and its expected absolute change are
\begin{equation}\label{eq:individual}
 -w\log(1-r),\qquad
 \EE|\Delta w|=2wr\le -2w\log(1-r),
\end{equation}
respectively. We call the set of candidates containing a fixed vertex of $H$ a \emph{row}. We verify for both updates that the sum of absolute changes in each row is at most $n^{-0.30}$ and that every new entry is at most $n^{-0.99}$.

\subsection{A sampling attempt}
When $T\le C_*B$, sample one active candidate $i$ with probability $w_i/(n+s)$, using the residual probability for a null attempt. Add the sampled pair to $K$ and set all its active neighbors in $J$ to zero. Thus a coordinate $j$ is killed with probability $r_j=d_j/(n+s)<1/2$. Multiply all surviving active coordinates by their respective $1/(1-r_j)$ even on a null attempt. If a pair was sampled, immediately freeze it after this compensation. Consequently no pair is sampled twice and no two pairs sampled are conflicting.

For an active edge $jk$ of $J$ put $r_{jk}=w(N_J(j)\cap N_J(k))/(n+s)$. Before freezing,
\[
 \EE(w'_jw'_k)-w_jw_k
 =w_jw_k\frac{r_{jk}-r_jr_k}{(1-r_j)(1-r_k)}
 \le 4w_jw_kr_{jk}.
\]
Each triangle contributes three times. Freezing can only decrease $B$, so $\EE\Delta B\le12T/(n+s)$. By \eqref{eq:individual},
$\EE\Delta\mathcal E\le 2\sum_j w_jr_j\le 4B/n$. Thus, for an absolute $C_1$,
\begin{equation}\label{eq:potential}
 \EE\Phi'\le(1+C_1/n)\Phi .
\end{equation}
Each row loses at most $2Dq_*$ by killing. Its gain by compensation is at most $2nq_*(\log n)^2/n$, and every new entry is at most $2q_*$. These bounds suffice.

\subsection{A reweighting step}
When $T>C_*B$, take $U,Y,p$ from Lemma~\ref{lem:weight}. Restrict $U$ and $Y$ to opposite sides of a bipartition retaining at least a quarter of the directed weight, which exists by averaging. First remove from the restricted $Y$ vertices with neighborhood weight in the restricted $U$ less than $2^{-2p}$. Next remove from the restricted $U$ vertices with neighborhood weight in the remaining $Y$ less than $4p$. These operations cost at most $2^{-p}$ and $4p w(U)$ respectively, where $U$ denotes the original set. The disjoint sets $U_0,Y_0$ that remain satisfy
\[
 e_w(U_0,Y_0)>5\cdot 2^{-p},\qquad w(U_0)\ge 2^{-2p}.
\]

\head{A set with little internal weight}
Put $\delta=2^{-10p}$. There is a $Z\subseteq U_0$ of weight $m\ge\delta^3 w(U_0)$ with internal edge weight $B(Z)\le\delta m^2$. Otherwise, in any subset reached below of weight $a\ge\delta^3 w(U_0)$, the vertices with internal neighborhood weight at least $\delta a$ have total weight at least $\delta a$. Indeed the opposite would imply $2B(\text{subset})<2\delta a^2$. Choose such a vertex and pass to its neighborhood within the current set, starting at $U_0$. Do this three times and then choose any fourth vertex in the remaining set. The total weights of choices at these four steps are bounded below by $w(U_0)$ times $\delta,\delta^2,\delta^3,\delta^3$, respectively. Hence the ordered four-cliques have total weight at least $\delta^9w(U_0)^4$. By Lemma~\ref{lem:kfour}, counting first vertices gives at most $6w(U_0)n^{2.9}q_*^3$. This is impossible since $2^p=n^{o(1)}$ and $2.9-3+3\eps<0$.

\head{Keeping one of two sets}
Put $k=2^{6p}/m$, so $2^{5p}\le k\le 2^{38p}$. With probability $1/k$ multiply the weights on $Z$ by $k$ and kill $Y_0$. Otherwise kill $Z$ and multiply the weights on $Y_0$ by $k/(k-1)$. Leave other weights unchanged. The edge weight between the two sets disappears and that to the exterior is unchanged in expectation. The expected internal edge weights are multiplied by $k$ and $k/(k-1)$, respectively. Therefore
\begin{align*}
 \EE\Delta B&\le -4pm+(k-1)\delta m^2+2^{2p}/(k-1)\le-3pm,\\
 \EE\Delta\mathcal E&\le m\log k+2^{p+1}/k\le 30pm .
\end{align*}
Here $2^{2p}/(k-1)\le 2^{1-4p}m$ and $\log k\le 38p\log 2$. In particular $\EE\Phi'\le\Phi$.

To bound a row on $Z$, count its weighted edges to $Y_0$. Each point has neighborhood weight at least $2^{-2p}$ there, and each point opposite sees at most $2D$ candidates of the row. For a row on $Y_0$ use the restricted $U$ \emph{before} the last pruning, for which the same lower bound holds. Both opposite sets have weight at most $2^p$. Thus each row has weight at most $2Dq_*2^{3p}$ in each of the two sets. The largest multiplier is $k=n^{o(1)}$, proving the asserted bounds on rows and entries.

\subsection{Uniform control of the cuts}
Every reweighting or separate freezing removes an active coordinate. Thus the total number of steps is at most $R+n^2$. If $r$ attempts have occurred, the discounted potential $(1+C_1/n)^{-r}\Phi$ is a supermartingale and the discount is at least $\kappa=\exp(-10^8C_1)>0$.

When a coordinate is frozen for excessive neighborhood weight, $B$ decreases by at least $w_i(\log n)^2$. Denote the sum of the weights frozen for this reason by $F_d$. Summing the discounted decreases and using \eqref{eq:potential} gives
\[
 \EE[\Phi_{\rm end}+F_d(\log n)^2]\le\kappa^{-1}\Phi_0.
\]
The weight frozen for exceeding $q_*$ is at most $\mathcal E_{\rm end}/(\eps\log n)$, and that frozen immediately after sampling is at most $2Rq_*=o(n)$. So the expected final frozen weight is $O(c^3n)+o(n)$. First choosing $c$ small enough and then $n$ large enough, with probability at least $.9$ the frozen weight never exceeds $10^{-6}n$.

\head{A fourth moment}
Place all weights, including the frozen ones, symmetrically in a $V\times V$ matrix with zeros elsewhere. Let $M_t$ be its difference from the initial matrix after $t$ steps. For an increment $X$ put $\lambda(X)=\sum_{ij}|X_{ij}|$. Freezing leaves the matrix unchanged. Equation~\eqref{eq:individual}, counting each pair twice, gives
\[
 \EE\sum_{\rm steps}\lambda(X)\le4\EE\mathcal E_{\rm end}=O(n\log n).
\]
Conditionally on the past $\EE X=0$. The absolute row sums of $X$ are at most $b_*=n^{-0.30}$, and the entries of $M_t$ and $X$ have absolute value at most $a_*=2n^{-0.99}$.

Expand $\operatorname{tr}(M_t+X)^4$. The terms linear in $X$ have conditional mean zero. In each remaining term involving $X$, select two of its occurrences and bound the other two factors entrywise by $a_*$. For adjacent occurrences in cyclic order, sum over their common index and use the free fourth index to get an upper bound
\[
 a_*^2 n\sum_j\biggl(\sum_i|X_{ij}|\biggr)^2
 \le a_*^2nb_*\lambda(X).
\]
For opposite occurrences the bound is $a_*^2\lambda(X)^2\le a_*^2nb_*\lambda(X)$. Stop at the first time $\|M_t\|_{\rm op}>10^{-6}$ or at the end, whichever comes first. Padding by zero increments after this time $\tau$, we obtain
\[
 \EE\|M_\tau\|_{\rm op}^4\le\EE\operatorname{tr}M_\tau^4
 =O(a_*^2nb_*\cdot n\log n)=O(n^{-0.28}\log n)=o(1).
\]
With probability $1-o(1)$ the norm bound therefore holds throughout.

\head{Counting successful attempts}
While both bounds hold, every large cut has active weight at least
\[
 b^2/n-o(n)-10^{-6}n-10^{-6}n>5\cdot10^{-5}n.
\]
The omitted candidates cost $o(n)$ at initial weight. The first error of size $10^{-6}n$ bounds the bilinear form of $M_t$ on the two indicators, and the second pays for all frozen weight. The all-ones vector similarly gives $s\le n$. A sampling attempt hits a specified cut with conditional probability at least $\rho=2\cdot10^{-5}$.

For each cut count the current and all later attempts as successes if either bound has already failed before an attempt. This avoids conditioning on a future event. Each modified indicator $I$ satisfies $\EE(e^{-I}\mid\text{past})\le1-(1-e^{-1})\rho$. Iterating at the attempt times and applying Markov's inequality,
\[
 \PP\biggl(\sum I<10n\biggr)
 \le\exp\bigl(10n-(1-e^{-1})\rho R\bigr)\le e^{-1000n}.
\]
Taking a union bound over at most $3^n$ cuts and using the two simultaneous controls gives probability greater than $1/2$ that every cut has at least $10n$ actual hits. Finally the conditional probability of sampling a particular pair at any attempt is at most $q_*/n$. For $r$ distinct pairs sum over assignments of their attempt times, obtaining at most $(Rq_*/n)^r$. This proves Lemma~\ref{lem:pairs}, assuming Lemma~\ref{lem:weight}.

\section{A weighted triangle estimate by neighborhood walks}\label{sec:walk}

We prove Lemma~\ref{lem:weight}. Suppose \eqref{eq:weight} fails for every $1\le p\le 3t_0^2$. We show $T=O(B)$. We may delete edges and split a vertex into copies of the same weight as the original, distributing its incident edges among the copies so that each edge is kept at most once. The absence of witnesses to \eqref{eq:weight} persists. Projecting two sets back does not increase their individual weights, and distinct directed incidences project to distinct directed incidences. Also $B$ cannot increase.

\head{One reduction}
Suppose the present maximum neighborhood weight is at most $2^t$ for a sufficiently large integer $t\le t_0$, and $T>2B$. Delete, one at a time, edges $xv$ whose current common neighborhood weight
$c_{xv}=w(N(x)\cap N(v))$ is less than $1/t$. This loses at most $B/t$ in triangle weight. Discard isolated vertices. Using $T,B$ now for the new values, we still have $T>B$, and all neighborhood weights $d_v$ are at least $1/t$.

Choose an ordered triangle $(x,v,z)$ with probability $w_xw_vw_z/(6T)$. Given $x$, the law of $v$ is proportional to $w_vc_{xv}$, and $z$ is obtained by one step from $v$ inside $N(x)$. On that neighborhood put
\[
 P_x(v,z)=\frac{w_z\ind_{\{v\sim z\}}}{c_{xv}},\qquad
 Q_x=(I+P_x)/2,\qquad K_i=P_xQ_x^i=Q_x^iP_x.
\]
The conditional law is stationary and reversible for each of these kernels by detailed balance. From the last representation $K_i(v,y)\le t w_y$.

\head{Localizing the endpoints}
For fixed $0\le i\le t$, let $\mu_v$ be the endpoint law of the corresponding walk in the whole graph, with one step proportional to neighbor weights followed by $i$ lazy steps. Each transition probability in the neighborhood is at most $t2^t$ times the corresponding probability in the whole graph. With $p=3t^2$, define
\[
 S_v=\{y:\mu_v(y)\ge 2^{-p}w_y\}.
\]
Then $w(S_v)\le 2^p$ and
\[
 K_i(v,N(x)\setminus S_v)\le(t2^t)^{t+1}2^{t-p}\le2^{-t}.
\]
Let $D_v=\{x\in N(v):w(N(x)\cap S_v)>t^{10}\}$. Applying the failure of \eqref{eq:weight} to $(N(v),S_v)$ and to $(D_v,N(v))$ gives
\begin{align*}
 t^{10} w(D_v)&\le24(pd_v+2^{-p}),\\
 e_w(D_v,N(v))&\le24(pw(D_v)+2^{-p})=O(t^{-6})d_v .
\end{align*}
Since $\sum_vw_ve_w(D_v,N(v))=6T\PP(x\in D_v)$ and $\sum_vw_vd_v=2B<2T$, it follows that $\PP(x\in D_v)=O(t^{-6})$.

\head{Bringing two endpoint laws together}
For a law $a$ let $h(a)=\sum_{y:a_y>0}a_y\log(w_y/a_y)$. Average $h(K_i(v,\cdot))$ over $(x,v)$ and call the result $H_i$. The entry bound and Jensen's inequality give $-\log t\le h\le t\log 2$. When $x\notin D_v$, separate the part inside $S_v$ from its complement. The binary entropy is at most $\log 2$, the former part has support of weight at most $t^{10}$ inside $N(x)$, and the latter has mass at most $2^{-t}$. Hence $h\le\log 2+10\log t+2^{-t}t\log 2$. The exceptional probability just bounded gives $|H_i|=O(\log t)$ uniformly.

For fixed $x$, let $a_v=K_i(v,\cdot)$ and $m_v=K_{i+1}(v,\cdot)$. Expand the entropy of the mixture $K_{i+1}=Q_x K_i$ and use stationarity to get
\[
 H_{i+1}-H_i=\tfrac12\EE\bigl[D(a_v\Vert m_v)+D(a_z\Vert m_v)\bigr],
 \qquad D(a\Vert b)=\sum_y a_y\log(a_y/b_y).
\]
For some $0\le i<t$ this difference is $O((\log t)/t)$. The inequality
$\|a-b\|_{\TV}^2\le D(a\Vert b)/2$ follows by merging coordinates according as $a_y>b_y$ or not, using the log-sum inequality and the lower bound $4$ on the second derivative of binary relative entropy in its first argument. Here total variation is half the $\ell^1$ distance. Thus
\[
 \EE\|a_v-a_z\|_{\TV}=O\bigl(\sqrt{(\log t)/t}\bigr).
\]

\head{Splitting vertices}
Fix this $i$ and the corresponding $S_v,D_v$. At each center $x$ generate a shared sequence of independent trials, each consisting of a uniform $y\in N(x)$ and an independent uniform $u\in[0,1]$. Label a neighbor $v$ by the first $y$ for which $u\le a_v(y)$. The label has law $a_v$. For $v,z$ the probability that exactly one accepts at the first trial accepted by either is $2d/(1+d)$, the ratio of the sum of absolute differences to the sum of coordinatewise maxima, where $d=\|a_v-a_z\|_{\TV}$. Thus the probability of distinct labels is at most $2d$.

For a label $y$ keep the incidence of $xv$ at $x$ only when $x\notin D_y$ and $v\in S_y$. Under the ordered triangle law and the walk, reversibility interchanges $v$ and $y$. Hence the average rejection probability is at most $O(t^{-6})+2^{-t}$. Keep an edge only if both incidences pass, and split each center according to its labels. The neighbors of a copy labeled $y$ project injectively into $N(x)\cap S_y$, so their total weight is at most $t^{10}$. For a triangle there are six incidences and three comparisons of labels. By the union bound and averaging with triangle weights, there is a choice that, including the initial pruning, loses a fraction at most $O(\sqrt{(\log t)/t})$ of the original triangle weight in this reduction.

\head{Iteration}
Start at $t_0$ and use $\lceil10\log_2 t\rceil$ as the next value. Above a sufficiently large fixed threshold each value is at most half its predecessor. Summing the bounds in reverse order, the total fraction lost can be made less than $1/2$ by fixing the threshold large enough. At termination either $T\le2B$ or the maximum neighborhood weight is bounded by an absolute constant. In the latter case $3T=\sum_{xv\in E}w_xw_vc_{xv}$ gives $T=O(B)$ as well. Since the edge weight has never increased, the original triangle weight was $O(B)$. This proves Lemma~\ref{lem:weight} and completes the lower bound.\qedmark

\beginpart{A hierarchical construction}
In this part we prove Theorem~\ref{thm:upper}. Whenever we say that a position is winning, its total order is understood to be odd. A clique is a set of vertices spanning a complete graph. It need not be maximal. All lists, partitions, and assignments used during a play are bookkeeping on a graph fixed before the play begins.

\head{Guide to the proof}
The construction starts with a tree of cliques. A level is measured upwards from the leaves. The top level $T$ determines the density scale $u^{-T}$. The exponent of the number of vertices is approximately $2T+S_0$ in base $u$. Thus the parameter to maximize is $T/(2T+S_0)$. We shall take $T=4d$ and $S_0=5d$.

The main constraint comes from removing a clique from the active set. Its vertices become potential requests against the remaining cliques. Between successive additions to this pool, as many as order $u^T$ requests may fail to find a neighbor in the pool. If we maintain the individual cliques on the same terms at all levels down to $2d$, the resulting estimate requires $S_0+2d\ge 2T$. The final transfer between two sides uses $S_0\ge T+d$. The two requirements together imply $3S_0\ge4T$. To go below that value we change the units we track.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Stage & Leading comparison & Boundary case\\
\midrule
Root, $v\ge 3d$ & $2T+v\le S_0+2v$ & $v=3d$\\
Middle, $2d<w\le 3d$ & $2T+w-d\le S_0+2w$ & lower endpoint\\
Final, $d<w\le 2d$ & $A+e\le S_0+2w+\delta$ & $g=T$, after marking\\
Transfer at height $d$ & $S_0\ge T+d$ & equality\\
\bottomrule
\end{tabular}
\end{center}

Here $w$ is the current parent height and $v=w-1$. The common height $g$ is the height of the smallest group containing both sides when they first enter the middle stage. In the final stage $e=\max(T,g+w-d)$ and the surplus $\delta$ depends on the mass left at entry. Before marking, $A=g$, and after marking $A=2d+w+\delta$. These comparisons omit constant margins. Section~\ref{u:9} supplies the margins and bounds the forced use of reserved vertices.

Sections~\ref{u:1}--\ref{u:7} give the local strategies. Section~\ref{u:8} constructs the labels and reserve lists for the reduction in \us{9}. If both sides survive, Sections~\ref{u:10}--\ref{u:12} finish the game. The one-sided exits use Sections~\ref{u:13}--\ref{u:14} at the higher levels, and Sections~\ref{u:15}--\ref{u:18} at the lower levels. Section~\ref{u:19} checks the exits and counts the edges. A \hyperref[sec:directory]{guide to the notation and the exits} appears on page~\pageref{sec:directory}.

\section{The graph and the basic response rules}\label{u:1}
\subsection{Scales and density}

Let $\ell=\log n$ and set
\[
\begin{gathered}
 \rho=\lfloor\ell^{1/5}\rfloor,\quad d=D=2\rho,\quad T=4d,\quad
 S_0=T+D,\quad R_0=10^6,\quad S=S_0+R_0,\\
 u=\lfloor n^{1/(2T+S+300)}\rfloor,\quad [a]=u^a,\quad
 J_a=[a]\lceil100\ell\rceil,\quad L=J_T,\quad
 C=\lceil\ell^{10}\rceil,\quad b=500d.
\end{gathered}
\]
We use $[a]$ and $J_a$ also for nonintegral exponents. Then $\log u\asymp\ell^{4/5}$, $n\sim[2T+S+300]$, and $C^{cb^2}=o(u)$ for any fixed $c$. We write $\Os(a)$ for $O([a]\ell^c)$ with an absolute $c$, so $\Os(a)=o([a+1])$. In this part $X\gg Y$ and $Y\ll X$ both mean $Y=o(X)$. Integer thresholds can be rounded in the required direction. All estimates are uniform for sufficiently large $n$.

Distribute the vertices as evenly as possible among the leaves of a complete $u$-ary tree of height $T$. The vertices below a node of height $a$ form a \emph{level-$a$ group}. Thus the leaves are level-zero groups. The \emph{height} of a pair is the least level of a group containing both vertices. For a group $B$ at level $a$, put $k_B(x)=a$ if $x\in B$ and otherwise let $k_B(x)$ be the height from $x$ to any vertex in $B$. We keep this convention for a nonempty part of a specified group.

Make every leaf a clique. For each pair of height $a>0$, include the edge independently with probability $1/[a]$. These edges and the clique edges are the \emph{base edges}. Independently place a second random graph of edge probability $1/[a]$ in each level-$a$ group for $a>0$, called its \emph{level-$a$ layer}. The final graph is the simple union of the base graph, all layers and the further edges specified below. Degrees $d_B(x)$, neighborhoods $N_B(X)$ and edge counts $e(X,Y)$ refer to base edges unless another layer is indicated.

\head{Probability bounds}
For a sum $X$ of independent indicators or a count of hits in a uniform sample without replacement, write $\mu=\EE X>0$. We use, for $0<\eta\le1$ and $t\ge\mu$,
\[
\begin{aligned}
 \PP(X\le(1-\eta)\mu)&\le e^{-\eta^2\mu/2},&
 \PP(X\ge(1+\eta)\mu)&\le e^{-\eta^2\mu/3},\\
 \PP(X\ge t)&\le (e\mu/t)^t .
\end{aligned}
\]
Indeed $\EE e^{sX}\le \exp(\mu(e^s-1))$. For sampling without replacement, the mean of the products of distinct sampled factors is at most the corresponding power of their arithmetic mean. To see this, maximize the elementary symmetric sum at fixed total, choosing a maximizer of minimal sum of squares. Averaging two unequal entries cannot decrease the sum and strictly reduces the sum of squares. This gives the same exponential moment bound. Apply Markov's inequality with $s=\log(t/\mu)$ to obtain $\exp(t-\mu-t\log(t/\mu))$ on the appropriate tail. Substituting $t=(1\pm\eta)\mu$ gives the displayed estimates.

\begin{lemma}[Density]\label{u-lem:density}
Simultaneously for all groups the following properties hold with probability $1-o(1)$.
\begin{enumerate}
\item[(a)] For disjoint $X,Y$ in a level-$a$ group, both of size at least $J_a$,
$e(X,Y)\ge |X||Y|/(2[a])$.
\item[(b)] For each initial leaf clique $Q$ and $x\notin Q$, $d_Q(x)\ge |Q|/(2[k_Q(x)])$.
\item[(c)] If every pair across disjoint $X,Y$ has height $a$, then
$e(X,Y)\le10|X||Y|/[a]+10(|X|+|Y|)\ell$.
\item[(d)] For arbitrary $Z,Y$, possibly overlapping, the number of ordered base edges from $Z$ to $Y$ of height exactly $a$ is at most $20|Z||Y|/[a]+20(|Z|+|Y|)\ell$.
\end{enumerate}
For a level-$a$ layer, (a) and (c) hold counting all pairs in the group at height $a$.
\end{lemma}
\begin{proof}
For fixed sets in (a) the failure probability is at most $\exp(-|X||Y|/(8[a]))$. Use $2|X||Y|\ge J_a(|X|+|Y|)$ and sum over at most $n^{|X|+|Y|}$ choices for each pair of sizes. In (b) the mean is at least $n/(2[2T])$. For (c) use the last tail bound with $t$ the specified upper bound, so that $t\ge10\mu$. In (d) count distinct unordered pairs first. Their expected count is at most $|Z||Y|/[a]$, and each contributes at most twice. At height zero the claims are immediate. All the union bounds tend to zero.
\end{proof}

Give each level-$a$ group, $a>0$, a set of $[a]$ labels. Each vertex in it independently takes $K=\lceil\ell^3\rceil$ distinct labels uniformly, and vertices sharing a label are joined. Every set of at least $[a]/(100b+100)$ labels is avoided by fewer than $J_a$ vertices, except with probability at most
\[
 2^{[a]}n^{J_a}\exp\{-KJ_a/(100b+100)\}
\]
per group. The sum is $o(1)$. In particular every $J_a$ vertices together hold more than $9[a]/10$ labels. Each such group has size at most $2n[a]/[T]$ and the probability of sharing a label is at most $K^2/[a]$. The expected edge count so far is $O(TK^2 n^2/[T])$. A further, independent label system is introduced in \us{6}.

\subsection{Pools, lists and small sets}
\head{Pools and low degrees}
Some surviving vertices are designated \emph{active}. The remaining vertices are called \emph{loose}. To \emph{retire} a vertex means to move it from the active to the loose class. It is still in play. A \emph{pool} is a specified set of loose vertices. Giving priority to a set means answering with a neighbor in it whenever possible. The first applicable reply ends the round. An unsuccessful attempt to answer from a pool is a \emph{miss}.

Inside one level-$a$ group a decreasing pool of size at least $J_a$ gives at most $J_a$ misses from that group. Otherwise the first $J_a$ unsuccessful requests and the pool at the next miss contradict (a). Counting only requests in the pool itself, there are at most $2J_a$ misses all the way to exhaustion, by also counting the last $J_a$ vertices. Intervening requests elsewhere do not affect these bounds.

Let a target $B$ only shrink. During a size interval $s\le |B|<2s$ with $s$ a power of two and $s\gg J_a$, fewer than $J_a$ distinct vertices of its group ever have $d_B(x)\le s/(8[a])$. Otherwise take the first $J_a$ such vertices, remove them from the target at their last registration and use (a). For vertices outside the target we can instead use $|B|/(4[a])$. For a fixed threshold $\lambda$ and outside vertices, it suffices that $|B|>2\lambda[a]$ and $|B|\ge J_a$ throughout. The union of their neighborhoods from first becoming low then has size less than $\lambda J_a$. When estimating separately by height we use $\sum_{k=0}^aJ_k\le2J_a$.

\emph{Low-degree priority} means that on a request in a target we first answer with a neighbor of low degree into that target. To estimate the remaining degree of a surviving $x$, trace back to the beginning or the last time it was above threshold. At most two vertices disappear on crossing the threshold. As long as $x$ stays low, a request at one of its neighbors in the target triggers this priority or an earlier rule. It therefore suffices to count such rounds and target vertices taken as replies.

\head{Private positions}
Call vertices requiring assigned neighbors \emph{sources}. If each set of sources has at least its total demand in neighbors, Hall's theorem \cite{Hall} applied to copies of the sources supplies distinct neighbors. We call the assigned vertices \emph{private positions}, each assigned set a \emph{list}, and its source the \emph{owner}. When the owner leaves play the remaining positions are released. Some later lists are allowed to overlap, in which case the multiplicity will be specified.

Suppose at most $s$ sources each need $r$ positions and all source-target pairs have height $a$. A sufficient lower bound on each degree is
\begin{equation}\label{u-eq:A}
D_0\gg rs/[a]+(r+1)\ell .
\end{equation}
For a violation with $t\le s$ sources, apply (c) to them and their fewer than $rt$ neighbors, then divide by $t$. Alternatively $D_0\ge rs$ suffices. For at least $J_a$ sources, (a) covers all but fewer than $J_a$ target vertices in the same group. When combining $c$ classes, check $c$ times the demand separately in each class and use the class of largest total demand in any mixed set.

\head{Normalized mass}
Suppose $V$ active vertices are divided into $j$ units and the pool is $\pool$. Put
\[
 X=V-|\pool|+c,\qquad \Phi(j)=\max\{2,j(j-1)\}.
\]
Deleting at least one pool vertex cannot decrease $X$. Other rounds cost at most two. Retiring $s$ vertices into the pool costs $2s$. When $|\pool|\le c$ and $j\ge3$, retiring a smallest unit is called an \emph{ordinary retirement}. Since $V\le X$, it gives
\begin{equation}\label{u-eq:B}
X'\ge(1-2/j)X,\qquad X'/\Phi(j-1)\ge X/\Phi(j).
\end{equation}
For all other losses charge the cost divided by the denominator before the operation. As long as the resulting bound is positive, a decrease of the denominator can only help. For the last unit test retirement with the old denominator. We use first-failure arguments throughout. At a putative first failure, the previous bounds justify the operation, and including its cost rules out failure. Adjustments of the active sets precede the reply and do not themselves delete vertices.

\head{The small-set condition}
For sources disjoint from $B$, positive integer demands $p_x$ and a threshold $l$, require
\[
 |N_B(E)|\ge p(E):=\sum_{x\in E}p_x\qquad (|E|\le l).
\]
A \emph{trial} checks the condition after proposed additions to the source set. A failed trial merely records a violation. In each use, sets of size between $l$ and $2l$ have strictly more than $2lp_*$ neighbors, where $p_*$ bounds all demands during the interval in question. Usually $l=J_a$ and this follows from (a) and $|B|>4lp_*$.

A set attaining equality is \emph{tight}. For tight sets $D,E$,
\[
\begin{aligned}
 p(D)+p(E)&=|N_B(D)|+|N_B(E)|\\
 &\ge |N_B(D\cup E)|+|N_B(D\cap E)|\\
 &\ge p(D\cup E)+p(D\cap E).
\end{aligned}
\]
The two ends are equal. Unions and intersections are tight, and the intersection of their neighborhoods is the neighborhood of the intersection. Thus the union of all tight sets is tight with size less than $l$. Call its neighborhood the \emph{forbidden set}. On a request in this set, answer with an adjacent source from the least tight set whose neighborhood contains the request. Every affected tight set loses that source, and every nontight set had at least one unit of slack. A vertex outside the forbidden set is \emph{safe} to delete. Recompute the forbidden set before a further deletion. When a source is requested, remove it first. Adding it back to the new union of tight sets in the old inequality shows that it has at least its demand in safe neighbors. A forced deletion of a target vertex can always be paid for by reducing each positive demand by one, dropping zero demands.

\head{Counting a history of trials}
Record any sequence of tight sets or inclusion-minimal violating sets $E_i$ encountered with decreasing target. On the target at that time, for $H\subseteq E_i$,
\begin{equation}\label{u-eq:C}
|N(E_i)\setminus N(E_i\setminus H)|\le p_i(H)\le p_*|H|.
\end{equation}
Subtract the lower bound for the proper subset from the upper bound for $E_i$, with the empty $H$ immediate. Read the records in chronological order. Keep both the union of the sources recorded so far and the union of their neighborhoods at the times of recording. When adding $E_i$, let $H$ be its sources appearing for the first time. All current neighbors of $E_i\setminus H$ are already in the second union, since the available neighborhood of each source only shrinks. Thus \ue{C} bounds the increase of the second union by $p_*|H|$.

At the first time the source union reached size $l$ it would have size at most $2l$, and the second union would have size at most $2lp_*$. It contains all the neighbors of the first union on the final target. This contradicts the large-set bound, which we require also for historical sources on that target. Hence the source union has size less than $l$. This bounds the number of tight-set replies, rejected individual additions, or deletions of violators whenever each operation removes or rejects a distinct recorded source. The roster may change. We can restart the count on separate size intervals.

Applying the same argument to the maximal tight sets bounds the union of all forbidden sets by $lp_*$. Suppose that after safely deleting the request we seek a neighbor avoiding the new forbidden set. If at least $J_a$ target vertices remain after removing all historical forbidden sets and the request, there are at most $J_a$ failures in the same level-$a$ group, by (a) on the residual target at the last failure.

\subsection{Endgames with one or two cliques}
Say that two sets have \emph{no empty $l$-by-$l$ cut} if every pair of subsets, one in each set and both of size $l$, has an edge between them.

\begin{lemma}\label{u-lem:one}
One clique suffices if every outside vertex has three private positions in it. Two cliques, each of size at least $20l$, suffice if they have no empty $l$-by-$l$ cut.
\end{lemma}
\begin{proof}
For one clique, on a request at an owner or its position delete the owner with one of its positions, including the request. Answer a free (unassigned) vertex with another free vertex. If there is just one free vertex and some owner remains, use a position of one owner. Thereafter at most one owner has only two positions. While this owner is present the number of free vertices is even by parity, so no further position need be taken in this way.

For two cliques, if a matching covers the smaller one, delete a matched pair whenever either endpoint is requested. Pair free vertices in the larger clique with each other. If the last free vertex is requested and the game is not over, take a matched vertex in its clique. The size order reverses and the remaining matching covers the new smaller clique.

To obtain such a matching, test unit demand with threshold $l$ in both directions. If both tests pass, a Hall violation of size greater than $l$ in the smaller clique would leave fewer than $l$ nonneighbors in the larger clique, more than the size of the complement of the violating set in the smaller clique. This contradicts the reverse test. While both fail, on a request delete in its own clique a member of an inclusion-minimal violating set for the outgoing direction. In every such instruction, if the request itself qualifies, choose any second vertex satisfying the other restrictions. By \ue{C} there are fewer than $l$ such rounds per direction, leaving at least $16l$ vertices in each clique.

Suppose $A\to B$ now passes. While the reverse test fails and $|A|>10l$, answer requests in $A$ internally and requests in the forbidden set of $B$ by the tight-set rule. For a safe request $x\in B$, take an inclusion-minimal reverse violation $E$ before deletion. Delete $x$. If $x\notin E$, then $E$ is not contained in the new forbidden set. Indeed a matching of the union of tight sets onto its neighborhood would then also cover $E$ in reverse. Delete a safe member of $E$. If $x\in E$, any further safe vertex will do. By \ue{C} each kind of request in $B$ occurs fewer than $l$ times. Thus $|B|\ge12l$. If $|A|\le10l$ is reached first, each subset of $A$ of size greater than $l$ has at least $|B|-l+1$ neighbors, giving the desired matching.
\end{proof}

\begin{lemma}[Loose vertices and fixed lists]\label{u-lem:fixed}
Take one or two cliques of size at least $100l$ each, with no empty $l$-by-$l$ cut between them if there are two. Each of the following assumptions on the remaining vertices suffices.
\begin{enumerate}
\item[(i)] There are fewer than $l$ loose vertices, each with at least $1000l$ neighbors in one designated clique.
\item[(ii)] There are arbitrarily many loose vertices, each with $100l$ private positions in one designated clique, and $l\ge\lceil100\ell\rceil$.
\end{enumerate}
If $l\gg\ell$, in (i) we may also have arbitrarily many additional owners, each with a private list of length $\gg l\ell$ in one designated clique.
\end{lemma}
\begin{proof}
For a single clique use private triples. In case (i) alone, on a loose request use the designated clique. On a clique request use a loose neighbor assigned there first. Otherwise choose a reply within the clique, avoiding the remaining designated neighborhoods if possible. A forced hit exhausts the vertices outside these neighborhoods. Before another forced hit a loose vertex must leave. Thus any surviving loose vertex loses at most $2l+1$ designated neighbors.

In (ii), requests at owners or positions delete the corresponding pair. Free vertices are paired within the clique when possible. For a last free vertex, take a position from a list in that clique that has suffered the fewest such charges. If $c_i$ counts charges, keep the counts of departed owners too. With $s$ lists left in the clique the potential $\sum_i2^{c_i}$ increases by a factor of at most $1+1/s$. A charge exhausts the free vertices, so a list must be released before a further charge. Each $s$ is used at most once and the potential is at most $n(n+1)$. No list is charged more than $\log_2(n(n+1))<4\ell$ times. We shall also use this estimate on separate time intervals.

If the loose vertices disappear first, use \ul{one}. If one clique reaches size at most $40l$, all surviving owners and loose vertices are assigned to the other clique. Continue their rules. On a request in the smaller clique delete a member of a minimal violation of the matching condition into the other clique. While outside vertices remain, the larger clique has at least $99l$ vertices, so any failure has a witness of size at most $l$. Fewer than $l$ such rounds occur by \ue{C}. Once the smaller clique can be covered, fix the matching and give its pairs priority. On the unmatched part of the larger clique, assign three private positions greedily in (i), or take them from the lists after removing matched positions in (ii). Apply the one-clique rule. When no outside vertices remain the matching rule finishes, since the residual singleton of the one-clique game is in the larger clique.

For the extension of (i), retain each private position independently with probability $1/2$. By the tail bounds and a union bound we can leave at least a third of every list, while keeping at least a third of each ordinary designated neighborhood outside all retained lists. Fix these latter neighborhoods without enlarging them on release. Pair owners and their positions as before. Apply the ordinary rule to the other loose vertices. When choosing within a clique use a free vertex outside all the fixed neighborhoods first, then the least-charged list, and only in the absence of lists any other vertex. Split time in each clique at departures of ordinary loose vertices. There are at most $l+1$ intervals. Within one interval, after charging a list no safe free vertex can appear before a release. Hence each list loses $O((l+1)\ell)$ positions. The fixed neighborhoods still have at least $300l$ positions, since they are hit only at ordinary departures or forced hits without lists. At size $40l$ proceed as before. After fixing the matching the two types of neighborhoods are disjoint, so each supplies private triples separately.
\end{proof}

\begin{lemma}[Surplus]\label{u-lem:surplus}
In one level-$w$ group take cliques $A,B$, a pool $W$ and two sets $I,F_0$ of loose vertices. Suppose $B,W$ lie in one level-$h$ group, $1\le h<w$, and put $l=J_w$. Assume
\[
 |B|-|W|\ge[w+h+15],\qquad |A|\gg l,\qquad |I|+|F_0|<12l .
\]
Each vertex of $I$ has degree $\gg l$ into $A$, and each vertex of $F_0$ or $W$ has degree $\gg l$ into $B$. For $W$ we may use the level-$h$ layer throughout instead of the base graph. Arbitrarily many additional owners may each have a private list of length $\gg l\ell$ in $A$, even from outside the group. Then the position is winning.
\end{lemma}
\begin{proof}
Separate the lists from fixed neighborhoods of $I$ as above. Give priority to pairing an owner and a position. Omit such pairs from the round counts, as they touch neither $B,W$ nor the fixed neighborhoods. On requests in $I,F_0$ use $A,B$ respectively, and on requests in $A,B$ give the corresponding set priority. In $B$ next give priority to neighbors in $W$ of degree at most $|B|/(4[h])$ into $B$. For all remaining requests, including those in $A$, try $W$. A missed pool request uses a neighbor in $B$, and a missed clique request is answered internally. While $|W|\ge l$ there are $O(l+J_h\ell)=O(l)$ priority rounds and misses, apart from the owner pairs. Ordinary use of the pool does not reduce the surplus, so it stays at least $[w+h+15]-O(l)$. The designated degrees of $I,F_0$ suffer only in exceptional rounds. The low-degree rule and $|B|/[h]\gg l$ preserve degree $\gg l$ from $W$ into $B$ by tracing back.

Even an arbitrary internal reply in $A$ after a miss costs only $O(l)$ list positions in total. If $|W|<l$ first, assign $W$ to $B$ and use \ul{fixed} with threshold $13l$. If $A$ reaches $3000l$ or less first, its owners and $I$ are gone since their degrees would be $\gg l$. Test demand three from $A$ into $B$ with threshold $l$ before every round. On failure, a request in $A$ now deletes a violator internally and the other rules continue. There are fewer than $l$ such replies by \ue{C}, leaving more than $2900l$ vertices of $A$. The small-pool exit remains available. On success, large sets expand by (a), so fix three private positions per vertex of $A$. Give these pairs priority and avoid their positions in voluntary choices, measuring low degrees in the whole of $B$. This adds only $O(l)$ exceptional rounds and at most $9000l$ excluded positions. When the pool becomes small assign private triples also to $W\cup F_0$ and finish in one clique.
\end{proof}

\head{Local notation}
Throughout Sections~\ref{u:2}--\ref{u:5}, let $1\le h<w\le T$. Internal vertices lie in one level-$w$ group. Those on the right lie in a common level-$h$ group, including vertices transferred from the right cliques to the pool. Right-hand degrees use the level-$h$ layer. Separately listed owners may be outside these groups and use only their assigned edges. Set
\[
 l=J_w,\quad m=J_h,\quad p=[h+100],\quad \lambda=[w+10],
 \qquad G=[w+h+300],\quad P=[w+h+3000].
\]
Section~\ref{u:6} also uses $l,m,P$ when $h>4$.

\section{Keeping two choices open with common labels}\label{u:2}

Let $A$ be a left clique and let there be at most $b$ right cliques in the same level-$w$ group. The targets in this section, namely $A$ and the right cliques still in use, have at least $[w+h+900]$ vertices each. Some right cliques may be suspended and hence no longer targets. Consider a suspended clique $Q$ that is to join the right pool $F$. The difficulty is to prepare for both possible outcomes. We may need to assign $F$ to $A$, or to transfer $A$ to the right.

\head{Testing a batch}
Use the $[w]$ labels at level $w$. In each target exclude every position previously chosen in this section, including released positions. The remaining vertices are called available. A label is eligible if it occurs on at least $[h+130]$ available vertices of every target. Give each eligible label $r=\lceil\ell^3\rceil$ formal slots. Each vertex of $Q$ can use all slots of its eligible labels. Test demand twelve from $Q$ to the slots with threshold $l$.

At most $b$ batches are formed. In a fixed target at most $br[w](1+100p)=o([w+h+900])$ positions will ever be chosen. Fewer than $[w]/(100b+100)$ labels fall below the stated threshold in that target. Otherwise these labels occur at least as many times as the number of available vertices minus $l$, exceeding $[w][h+130]$. Availability only decreases, so the count applies up to the last time that target is used. Summed over all targets ever used, fewer than $[w]/50$ labels have ever failed. Every $l$ sources therefore cover at least $0.8r[w]>24l$ slots. With the target roster fixed the eligible labels only decrease. On a failed test a request in $Q$ can delete a member of a minimal violating set internally. By \ue{C} there are fewer than $l$ such rounds per suspended clique per interval with fixed roster. Restart the count at a suspension.

\head{Deferring the assignment}
On success move the remaining $Q$ to $F$ as a batch. Maintain demand twelve separately for each batch with its own slots, using only labels eligible on its admission. Initially make no physical assignments. When the available count of one of its labels in any current target drops below $[h+130]$, assign each of the label's slots to one vertex of $A$ with that label, called its \emph{anchor}. For each anchor reserve $100p$ vertices of the same label in every right clique in use. Make this assignment only once for the batch and label. Cancel a right clique's reservations immediately upon its suspension.

One assignment may push other labels below threshold. After each actual deletion round first make a provisional disjoint assignment for \emph{all} unassigned batch-label pairs. Each pair has at least $[h+130]-2$ candidates per target, and any one vertex is a candidate for at most $bK$ pairs. Any $s$ pairs therefore have at least $s([h+130]-2)/(bK)>100prs$ candidates. Hall's theorem applies in each target. Implement just the assignments whose counts fell below threshold, including any subsequent crossings they cause, using that same provisional assignment until every remaining count is adequate. Discard the rest of the provisional assignment. Every implemented choice is permanently deducted from availability. At admission the labels are already above threshold. This also verifies the bound on the cumulative number of positions used. A right reservation may simultaneously belong to an original owner's private list. Keep the two assignments separately, so that canceling one does not release the other. The priority order is given in \us{4}.

\head{Using the slots}
A request at an anchor or one of its reserved neighbors can cancel the slot and all its reservations. If the slot is forbidden, answer with the corresponding source of a tight set. Even for a right reservation this source shares its label. Outside the forbidden set no source need be removed. When a pool request needs an anchor, remove the source first and choose an adjacent slot outside the new forbidden set. If assigned, take the anchor and cancel the slot. Otherwise answer with any available vertex of $A$ holding the label, leaving the slot intact. Check availability after the deletion as above. Across batches there are at most $br[w]$ requests incurring cancellations. We also allow low-degree priority to consume right reservations directly. If fewer than $p$ positions are lost this way, each live anchor still has more than $90p$ private neighbors in each right clique in use.

The large-set condition persists after cancellations. Each never-assigned label used by a batch retains all $r$ slots. More than $0.98[w]$ labels never fell below threshold in any target. These were eligible at the admission of every batch. Even if all assigned slots are canceled, any $l$ surviving sources of a batch cover at least $0.8r[w]$ slots. Thus the tight-set operations remain valid. The provisional Hall assignment realizes the remaining unassigned slots in $A$ whenever required.

If $|F|<l$, all batches can now obtain twelve private positions per vertex in $A$. In the opposite direction, to transfer $A$ to the right, test only its nonanchors into each right clique in use for demand $40p$ at threshold $l$, using base edges. On failure the required internal deletion in $A$ concerns a nonanchor. On success, in each set of at most $l$ vertices take the larger of its anchor and nonanchor subsets. The union of the base and label edges gives demand $20p$ for the whole set into each target. We may now release the label arrangements. The nonanchor test used the whole target and a fixed edge relation, so changing anchor status does not affect the bound on the union of minimal violations.

\section{Transferring the left clique to the right}\label{u:3}

\begin{lemma}[Rightward transfer]\label{u-lem:1}
There are at most $b$ right cliques in use, each of size at least $[w+h+900]$, with total size $V$, a right pool $U$, and a left set $A$. The proof allows arbitrary edges within $A$. Each right internal vertex has at least $\lambda/2$ right neighbors in each clique in use other than its own. The vertices of $A$ satisfy the final $20p$ condition of \us{2} in each clique in use. Allow either of the following.
\begin{itemize}
\item There are arbitrarily many owners $O$, each with at least $P=[w+h+3000]$ private positions in a specified clique in use.
\item There are no owners. There is one exceptional right clique $B$ of size at least $[w+h+900]$. The same mutual right-degree assumption includes $B$, in particular from $U$ to $B$. No neighbors from $A$ to $B$ are required.
\end{itemize}
There are no other vertices. If
\begin{equation}\label{u-eq:1}
V-|O|-|U|-|A|\ge [w+h+800],
\end{equation}
the position is winning. In the first case $O$ may be empty, and $A$ may be empty in either case.
\end{lemma}

\begin{proof}
\emph{Reducing $A\cup U$.}
Until $|A\cup U|<l$, retire a clique in use into $U$ if it falls below $2G$, dropping its conditions. If present, retire the exceptional clique at $2G$ as well, ending its low-degree checks. It contributed nothing positive to \ue{1}, so its retirement costs at most $2G$.

On a right clique request use first a right internal neighbor outside that clique with degree into it at most $\lambda/4$, then the tight-set rule if the request is forbidden for $A$, then the owner of a requested list position. On an owner request take one of its positions outside both the forbidden set and the low-degree neighborhoods. For other requests try $A\cup U$. On a miss a vertex of $A$ takes a safe position by the source rule, a vertex of $U$ takes a neighbor in a clique in use, and a right clique vertex is answered internally, deleting the request safely first and avoiding the recomputed forbidden set when applicable. In each low-degree round or miss initiated by $U$, reduce every current small-set demand by two.

Low-degree rounds and misses initiated by $U$ number $O(bm)=o(p)$ in total. For the latter use that failure to find a neighbor in $A\cup U$ entails failure in $U$, where the level-$h$ bound applies even with the exceptional clique present. Each forbidden set has size at most $20pl=o(G)$, and the low-degree neighborhoods have size at most $\lambda m/4=o(G)$. There are fewer than $l$ tight-set replies per target. For the large-set inequality on $A$, base edges suffice even though the small sets use both base and label edges. Between retirements there are at most $l$ misses while the pool is large. Apart from exits of the owners themselves, lists therefore suffer $O(bl)$ total losses. Those exits decrease $V$ and $|O|$ together. A clique with an original owner has size at least $P-O(bl)>2G$.

During a low-degree interval a right vertex can lose neighbors to requests only under low-degree priority, and to voluntary replies only in the exceptional rounds just counted. The bound $O(bl)=o(\lambda)$ leaves degree at least $\lambda/5$. Ordinary use of $A\cup U$ does not reduce the left side of \ue{1}. All other costs sum to $O(bG+bl)$, so a clique in use always exists and the pool becomes small.

\emph{Fixed lists.}
Give each surviving vertex of $A$ a private list of $4p$ positions in every clique in use. Preserve $P/4$ private positions for each original owner in its specified clique. Check twice each demand separately and combine by Hall's theorem. Call the vertices from $A$ new owners. If the exceptional clique is still present, include it among the active cliques, but give the new owners no list there. The other loose right vertices form $U$.

Retire cliques below $G$ early, canceling their lists. Wait for all original owners to leave before making ordinary retirements. Thereafter, when $|U|<2l$ and there are at least three cliques, retire a smallest clique by \ue{B}. Stop with one or two cliques and $|U|<2l$ once the original owners are gone. There is one exception to early retirement. With two cliques, if the other one is the exceptional clique and a new owner remains, keep the small clique below $G$ under the special rule below.

Call all cliques other than this specially retained small one regular. On a request in a regular clique first use an outside right neighbor of degree at most $\lambda/10$ into it, then service a requested list position. An owner uses a position in any of its designated cliques, avoiding low-degree neighborhoods in the case of an original owner. For the rest try the pool. On a miss a pool vertex takes a neighbor in a regular clique. A clique vertex uses a second free vertex in its clique, preferably outside the low-degree neighborhoods. If there is no second free vertex charge a list by the least-charge rule. Where original owners remain, refine this order as described below. In the specially retained small clique stop protecting degrees into it, keep the new owners' lists and do not use it as a fallback for pool requests. Service positions and owners as usual. On other requests try the pool and then a free vertex or the least-charged list. Retire this clique when the new owners are gone.

\emph{Checking the losses.}
Low-degree rounds and pool-initiated misses again number $O(bm)$. In a clique without original owners, each list has only $O(\ell)$ further charges since a normal charge exhausts the free vertices and a release must precede the next one. Count separately in each clique, restarting once if the special rule is adopted.

New owners make fewer than $l$ requests. Original owners always have positions outside the low-degree neighborhoods. When internal choice is needed in a regular clique the request itself is free and outside those neighborhoods. Without original owners, after a forced choice touching a low-degree neighborhood, no safe free vertex remains. Before a repeat some list is released or a low-degree vertex exits. This causes only $O(l+m)$ hits in the clique.

Where original owners remain, choose first a safe free vertex, then a safe position of an original owner, and only thereafter another free vertex or a new owner's position. The second option is available whenever needed, since each original list is longer than the union of low-degree neighborhoods. Split the count of charges to original lists at entries and exits of low-degree vertices and at exits of new owners. Within each interval a charge exhausts the safe free vertices, so another requires a release of an original list. Compare charges only among original lists, each of which has safe positions. The cost per such list is $O((1+m+l)\ell)=o(P)$. When the last original owner in a clique exits, resume the ordinary rule there.

These estimates leave more than $2p$ positions in each required new list and more than $P/8$ in each original list. Voluntary damage to a low degree, together with priority losses, totals $O(bl)=o(\lambda)$, preserving at least $\lambda/12$ neighbors. These arguments apply up to the first possible breach of any bound and exclude it. An original owner cannot lose its clique. New owners always have a designated clique as long as at least two cliques remain, and the special rule prevents the exceptional clique from being the sole survivor while there are new owners.

\emph{Mass and termination.}
If there were original owners in the fixed-list phase, at the last such departure the corresponding clique still has at least $P/9$ vertices and $|U|\le l+2(b+1)G$. Otherwise use the remaining margin from \ue{1}. From then on use the total active size minus $|U|$ plus $2l$ as the mass. Ordinary retirements satisfy \ue{B}. Other retirements cost $O(bG)$, misses while the pool is large cost $O(bl)$, and low-degree rounds and exits of new owners cost $O(bm+l)$. Even after division by $\max(2,(b+1)^2)$ the starting mass dominates these costs. Thus the regular cliques cannot all disappear, and the specially retained clique, if needed, has more than $2p>100m$ vertices.

At termination assign $U$ to any regular clique and each new owner to one clique where it still has a list. For subsets of $U$ of size at most $m$, property (c) for the right layer and \ue{A} give demand $3000m$ since $\lambda\gg m^2/[h]+m\ell$. For larger subsets use (a) and $lm=o(G)$. Combine with the new owners by checking double demand $1000m$ in each class separately. Apply \ul{fixed} with threshold $m$.
\end{proof}

\section{One left clique and a bounded number of right cliques}\label{u:4}
\begin{lemma}\label{u-lem:2}
Let a clique $A$ on the left and between one and $b$ cliques on the right lie in a common level-$w$ group, with the right cliques in a common level-$h$ group. Each clique has at least $[w+h+4000]$ vertices. Every vertex in a right clique has at least $4\lambda$ right neighbors in every other right clique. There may be arbitrarily many owners $O$, each with $2P$ private positions in one right clique. Then the position is winning.
\end{lemma}
\begin{proof}
Put
\[
 M=[w+h+2000],\quad R=C^{100(b+1)},\quad M_i=\lfloor M/R^i\rfloor
 \quad(0\le i\le b+1).
\]
Then $M_{b+1}\ge[w+h+1999]$. A right clique can be in use, suspended, or transferred to the pool. Initially all are in use. Let $V,D_*$ be the total sizes in the first two classes, and $F$ the surviving vertices in the pool. Let $s$ count all suspensions to date, including cliques since transferred. As soon as a clique in use has size less than $M_s$, suspend it, increment $s$ and stop using it as a target. Cancel all its reservations from \us{2}. After each deletion round finish the deferred assignments of \us{2} before processing suspensions and other adjustments. Adjust one clique at a time, rechecking after each adjustment. The $(i+1)$st suspended clique has size between $M_i-2$ and $M_i$ on suspension.

Test each suspended clique by \us{2}, with targets $A$ and all right cliques in use. A successful clique may be transferred to $F$ as one batch with its own formal slots. Perform the following exit checks after processing suspensions and before each transfer. Put
\[
\begin{aligned}
 X&=V-|O|-|F|-D_*,\\
 Z&=\max\bigl(\{M_s\}\cup\{M_i:\text{clique suspended in place $i+1$ is still suspended}\}\bigr).
\end{aligned}
\]
The value $Z$ is nonincreasing. If any clique is suspended, denote the earliest one still suspended by $B$. We will verify
\begin{equation}\label{u-eq:2}
Z-O(C^2l)\le |B|\le Z,\qquad D_*-|B|\le 2Z/R.
\end{equation}
If there is no such clique put $|B|=0$.

\begin{enumerate}
\item If $|F|<l$ and $B$ exists with $|B|-V\ge Z/\sqrt R$, take the surplus exit below. If no clique is suspended or in use, give each pool vertex twelve positions in $A$ and finish. There are no remaining owners in this last case.
\item When $|F|<l$ and $|A|\le Z/C^3$, run the nonanchor test of \us{2}. On success use \ul{1}. If there are no original owners and $B$ exists, keep $B$ as the unique exceptional clique and put the other suspended cliques and $F$ into $U$. In all other cases put all suspended cliques and $F$ into $U$.
\item When $|F|\ge l$, run the same test only if $X\ge C^2|A|$. On success use \ul{1}, putting all suspended cliques and $F$ into $U$.
\end{enumerate}
If there is no exit and a suspended clique passes its own test against the actual targets, transfer one such clique to $F$ and recompute all tests. Otherwise use the following priorities.
\begin{enumerate}
\item For a request in a right clique in use, answer first with an outside right internal neighbor whose degree into this clique is at most $\lambda$. Only this rule can consume a right reservation without canceling its slot. Then process any requested anchor or reservation by \us{2}. If a tight set requires a reply, give it immediately. Otherwise cancel just that slot and its reservations and continue.
\item For a request at an original owner or its live private position delete the corresponding pair. When the owner is requested avoid low-degree neighborhoods and live reservations. For a request in a suspended clique delete a member of a minimal violation for its test internally. While a nonanchor test is being run and fails, a request in $A$ must delete a nonanchor violator internally. If this is the request, take another nonanchor. Cancellation of an anchor does not invalidate the recorded violation.
\item For other requests use $F$ first if $|F|\ge l$. If this fails or the pool is small, a vertex in $F$ uses the safe slot procedure in \us{2}, a vertex in $A$ takes a nonanchor internally, and a right clique in use takes a free vertex in its clique outside the low-degree neighborhoods and reservations. If no such vertex exists, take a safe unreserved position from an original list by the least-charge rule within this clique.
\end{enumerate}
Here free means outside the original lists. Update the roster after canceling a reservation at the request. In particular, if it belongs to an original list, service that list before the last rule.

\emph{Losses.}
Stop at the first possible failure, assuming provisionally that $|A|\ge[w+h+1000]$. Each right target has at least $M_{b+1}-2$ vertices. In total $O(bm)=o(p)$ low-degree replies occur, and each target has at most $m\lambda$ vertices in the union of low-degree neighborhoods. A suspended clique loses vertices only to its own violation rounds and to low-degree priority. The roster of targets changes at most $b$ times. During a fixed roster, new assignments only remove available vertices, and no released position becomes available for assignment again. Thus eligibility only decreases. The failure counts of \us{2} sum to $O(b^2l)$, which together with the geometric sequence of suspension sizes proves \ue{2}. After suspension the further loss of degree into the clique is also $O(b^2l)$. While in use, internal choices respect low-degree neighborhoods. During a low interval any requested neighbor triggers low-degree priority. Thus all outside right internal vertices have degree at least $\lambda-O(b^2l)\ge\lambda/2$ into each clique in use or suspended.

There are at most $br[w]$ live anchors, $r=\lceil\ell^3\rceil$, and at most $100pbr[w]$ associated reservations per right clique. These quantities and the low-degree neighborhoods are $o(M_{b+1})$ and $o(P)$. Hence a surviving original list with at least $P$ positions has a safe choice. Split the charges at entries and departures of low-degree vertices and changes of reservation status. There are $O(1+bm+br[w]+b)$ intervals per clique, counting each assignment and cancellation once and allowing a restart at suspension. Within an interval a normal charge exhausts all free safe unreserved vertices. Before the next charge a list must be released. Each list thus loses $O(\ell)$ per interval. Tight-set priority can intercept requests on original lists at most $br[w]$ times. Including low-degree rounds, the loss is $o(P)$. This leaves more than $P$ positions per surviving list, so no clique supporting an original owner is suspended. These bounds justify the internal fallback choices.

The nonanchor test costs fewer than $l$ violation rounds per target. Restart the miss count whenever a batch enters $F$, for a total of $O(bl)$ misses. Between admissions, once $|F|<l$ it only decreases, so requests in a small $F$ also total $O(bl)$. Apart from ordinary internal replies in $A$ and requests in $A$ answered successfully from $F$, the losses of $A$ are $O(C^2l)$ over the entire play, including anchor cancellations requiring a tight-set reply.

\emph{The surplus exit.}
Here $V<Z$ and there are no original owners since $P\gg M$. Put all right vertices except $B$ into a pool $W$. By \ue{2},
\[
 |B|-|W|\ge Z/(2\sqrt R)\gg G .
\]
Each pool vertex has right degree at least $\lambda/2\gg l$ into $B$. Use \ul{surplus} with $I=F_0=\varnothing$, measuring degrees from $W$ in the level-$h$ layer.

\emph{Checking the tests.}
When $|F|<l$ and the surplus exit is unavailable,
\begin{equation}\label{u-eq:3}
X\ge -3Z/\sqrt R.
\end{equation}
With original owners use $V\ge P|O|$ and $D_*\le2M$. Without them use \ue{2} and the surplus check, or simply $V\ge0$ if no clique is suspended. Success under check 2 implies \ue{1}. With owners this follows from $P\gg M$. Without owners but with $B$, the other suspended cliques cost at most $2Z/R$ and $V\ge Z-O(C^2l)-Z/\sqrt R$. Without $B$ at least one clique in use has size at least $Z=M_s$. All three margins dominate $[w+h+800]$. Check 3 gives the necessary surplus directly from $X\ge C^2|A|$.

\emph{A lower bound on the left clique.}
A large-pool interval starts when $|F|$ crosses from below $l$ to at least $l$ and ends on dropping below $l$ again. There are at most $b$ intervals. Just before entry to the $i$th one let $z$ be the value of $Z$. We claim inductively that on entry
\[
 |A|\ge L_i=z/C^{5i}.
\]
For the first interval use the initial bound on $|A|$, check 2 and the $O(C^2l)$ exceptional losses. During a small-pool period ordinary internal replies in $A$ cannot continue below the current $Z/C^3$. Since $Z$ only decreases, this observation applies also between successive large-pool intervals.

The transfer starting the interval leaves $X$ unchanged. Subsequent suspensions cost twice the suspended sizes, whose sum is at most $2z/R$ since at least one suspension has already occurred. Original owner pairs leave $X$ unchanged. Internal replies in suspended cliques or $A$ and ordinary pool use do not lower it. Each request in $A$ using the pool normally adds one. With $t$ such requests so far in the interval, all other losses are covered by the low-degree and miss counts. Hence by \ue{3},
\begin{equation}\label{u-eq:4}
X\ge t-3z/\sqrt R-4z/R-O(C^2l)\ge t-o(L_i).
\end{equation}
Apart from misses, $A$ has no ordinary internal replies in this interval. If $|A|$ reaches $L_i/C^3$, then $t\ge L_i/2$. By \ue{4} we thereafter have $X\ge L_i/3>C^2|A|$. Check 3 stays active and $A$ can lose only $O(C^2l)$ more vertices. Throughout the interval $|A|\ge L_i/(2C^3)$. For the next entry with $z'\le z$ the intervening small-pool period leaves at least
\[
 \min\{L_i/(2C^3),z'/C^3\}-O(C^2l)>z'/C^{5(i+1)} .
\]
Even after the last interval the same argument gives $|A|\ge M_{b+1}/C^{5b+5}\gg[w+h+1000]$, ruling out the proposed failure. A right clique is suspended at most once and transferred at most once. Since every actual round deletes two vertices, maintaining this lower bound indefinitely is impossible. Thus an exit is reached.
\end{proof}

\section{Reducing one side to a single clique}\label{u:5}

\begin{lemma}\label{u-lem:3}
Let $L_{\rm in},R_{\rm in}$ lie in distinct level-$h$ groups inside one level-$w$ group. Each is partitioned into at most $b$ cliques. Suppose
\[
 2w+2h\le S_0,\qquad |L_{\rm in}|,|R_{\rm in}|\ge[S+170].
\]
Every vertex of the two sets has base degree into each set at least its size divided by $[w+13]$. Each additional owner has $[w+h+9800]$ private positions in each set. Then the position is winning.
\end{lemma}

\begin{proof}
Assume $|L_{\rm in}|\le |R_{\rm in}|$. Keep a largest clique $A$ in the left partition, initially of size at least $|L_{\rm in}|/b$. Keep only the right lists of the original owners. Reclassify as owners all vertices of right cliques smaller than $[w+h+4500]$. Repeatedly reclassify a remaining right vertex if its right degree into another remaining clique is at most the target size divided by $4[h]$. Before any target halves, each can cause fewer than $m$ such removals by (a) on its last set. Thus none halves. At most $[w+h+4501]$ owners have been added.

\head{An allocation estimate}
Suppose the new vertices come from the two level-$h$ groups, the right set has size at least $[S_0+19000]$, each new vertex has base degree into it at least its size divided by $[w+20]$, and at most $[w+h+4600]$ vertices need to be added. We can provide $[w+h+8000]$ positions per new vertex. For up to $J_h$ sources from the right group, use individual degrees and $S_0\ge 2w+2h$. For more, use (a) and the bound $[2w+2h+12600]$ on total demand. The left group has a uniform height $k\le w$ to the right group. For up to $J_k$ such vertices use \ue{A} and for more use (a). These estimates still work after deducting all new owners from the targets and testing constant multiples of the demands. The original lists supply constant multiples of the shorter demands as well. Combine the classes by Hall's theorem. In particular after the initial removals everyone can retain $[w+h+7900]$ positions on the right.

Write $L',R'$ for the surviving internal sets and $O$ for the owners. Put
\[
 \delta=|R'|-|L'|-|O|,\qquad H=[S_0+20000].
\]
Initially take $L'\setminus A$ as the pool. If $\delta\ge H$, switch permanently to the whole of $L'$. Stop when the current pool has size less than $l$, checking whether to switch before checking the stopping condition.

\head{Priorities}
For a right request, use first a left or right internal neighbor of base degree at most $|R'|/[w+15]$ into the right set. Next use an outside right neighbor of right degree at most $8\lambda$ into the request's clique, only when that clique has size at least $[w+h+4100]$. Then pair owners with requested positions and conversely. On an owner request avoid all the currently protected low-degree neighborhoods in individual cliques. Otherwise try the pool. On a miss use any right base neighbor.

The priority rounds and misses number $O((b+\ell)l)$, by the dyadic count for the whole right set, the fixed thresholds for individual cliques and the single switch. List losses are $o([w+h+7900])$. From a time at which $|R'|=v$, at most $2v/[w+h+7900]$ owners can take positions on their own requests. For the whole right set the remaining voluntary damage is due to priority rounds and misses. As long as $|R'|\ge H/2$, the inequality $2w+2h\le S_0$ bounds all these losses by $o(v/[w+15])$. Tracing back preserves degree at least $|R'|/[w+20]$. The low-degree neighborhoods for individual cliques have union of size at most $8bm\lambda$, permitting the instructed avoidance. Each clique still above its size threshold thus gives every other right vertex at least $4\lambda$ neighbors.

\head{The size check}
Before the switch, ordinary use of the pool cannot reduce $\delta$, and a request in $A$ answered from the pool increases it by two. After the switch, ordinary use also cannot reduce $\delta$. Each owner pair is neutral. Initially $\delta\ge-|O|-[w+h+4501]$ and there were at most $|L_{\rm in}|/[w+h+9800]$ original owners. Consequently before switching $A$ loses at most
\[
 O(H+|L_{\rm in}|/[w+h+9800])=o(|A_{\rm in}|).
\]
During this time $|R'|\ge |A|+\delta$, and after switching $\delta\ge H-o(H)$. This proves the size bound used above.

At the stop turn the remaining pool and the right cliques below $[w+h+4100]$ into owners. Their total size is $O(b[w+h+4100]+l)$. Deduct them from the lists and degree bounds, and apply the allocation estimate again. Each owner gets $[w+h+7000]$ right positions, hence at least $2P$ in a single right clique. Without a switch use \ul{2}. After a switch use \ul{1} with $A=U=\varnothing$.
\end{proof}

\section{Repartitioning a surviving set into cliques}\label{u:6}

\begin{lemma}\label{u-lem:4}
Suppose $0\le h<w\le T$ and $2w+2h\le S_0$. There are one or two sets $U_i$, each in a level-$h$ group, in distinct such groups if there are two, and all in a single level-$w$ group. Assume $|U_i|\ge[S+240+2h]$. Every internal vertex, meaning one in these sets, has base degree at least $|U_i|/[w+8]$ into each $U_i$. Each remaining vertex is an owner with $[w+2h+10000]$ private neighbors in each $U_i$. Edges can be added before play so that all such positions are winning. The total number of edges needed through this section is $O(T[8]n^2/[T])$.
\end{lemma}

\begin{proof}
Complete all groups of height at most four, at cost $O([4]n^2/[T])$. For $h\le4$ use the one- or two-clique list results directly. In each group with $h>4$ take a fresh set of $a=[h]$ labels, independently of the first system. Each vertex independently holds a uniform $t=[4]$-subset. Join vertices sharing a label. Put $\eta=[-3]$. For each set of $\eta a$ labels, all but at most $a$ vertices hold between $\eta t/2$ and $2\eta t$ labels in the set. Indeed, the failure probability is at most
\[
 2^a n^a (2e^{-u/12})^a
\]
per group by the hypergeometric tail bounds. Sum over the groups. The probability of a shared label is at most $t^2/a$, so the total expected edge count is $O(T[8]n^2/[T])$. Markov's inequality and the simultaneous high-probability properties give a choice within a constant times this bound.

\head{Finding batches after play has begun}
For each $U_i$ use as test sets $S'$ the set $U_i$ itself, every list in it and every $N_{U_i}(x)$ with $x$ internal on either side. There are at most $3n$ such sets per $U_i$. Each has size at least $a^2t^3$. Indeed, the neighborhood bound is at least $[S+232+2h-w]$ and the list length is $[w+2h+10000]$, both greater than $[2h+12]$. For any $\eta a$ labels the total number of occurrences in $S'$ lies between $(|S'|-a)\eta t/2$ and $2\eta t|S'|+at$. Consequently fewer than $\eta a$ labels occur fewer than $t|S'|/(4a)$ times, and fewer than $\eta a$ occur more than $4t|S'|/a$ times. Disable those occurring too often on the whole of $U_i$. Enlarge the set of disabled labels to $\eta a$ for the estimate. At most $a$ vertices hold fewer than $t/2$ usable labels. Set these vertices aside.

Permute the labels uniformly and divide the permutation as evenly as possible into $\lfloor a/(20d)\rfloor$ segments, of lengths $20d$ or $20d+1$. For a fixed segment and test set the probability of no usable label with at least $t|S'|/(4a)$ occurrences in $S'$ is at most $(2\eta)^{20d}$. Since $\log_u n\le14d+O(1)$, we have $3na(2\eta)^{20d}=o(1)$. Fix a permutation in which every segment hits every test set in this sense.

Each vertex not set aside independently retains one of its usable labels uniformly. For a label witnessing a hit the expected number of retentions in the corresponding set is at least $(t|S'|/(4a)-a)/t\ge |S'|/(5a)$. For any usable label the expectation in all of $U_i$ is at most $(4t|U_i|/a)(2/t)=8|U_i|/a$. Since $|S'|/a\ge t^3$, the tail bounds and a union bound give simultaneous choices for which each segment yields a batch $B$ of at most $20d+1$ cliques with
\[
 |B|\le16(20d+1)|U_i|/a,\qquad |B\cap S'|\ge |S'|/(10a).
\]
This partition is chosen for the actual sets in play, which may depend on the graph. Only the label property had to be fixed uniformly in advance.

Since $160(20d+1)<u$, each owner has $p_0=[w+h+9900]$ private positions per batch, and every internal vertex, including those set aside, has base degree at least $|B|/[w+10]$ into each batch. Put the vertices set aside into the internal pool. Temporarily write $p=p_0$.

\head{Retiring batches}
Write $U$ for this pool, $j$ for the batch count, $V$ for the active total, $O$ for the owners and
$X=V-|U|-|O|+2J_w$. Retire batches below $M=[S+180]$ into the pool, canceling the corresponding lists. When $|U|<J_w$ and $j\ge3$, retire a smallest batch. Stop with a small pool and one or two batches. Otherwise use these rules.
\begin{enumerate}
\item On a batch request first use an internal neighbor of base degree at most $|B|/[w+12]$ into the batch.
\item Then pair a requested position with its owner. On an owner request use any surviving position of that owner.
\item For other requests try the pool. On failure use a base neighbor in any surviving batch.
\end{enumerate}

In a dyadic range $z\le j<2z$ there are $O(zJ_w\ell)$ priority rounds and misses, by the low-degree count per batch and size interval, allowing vertices of the batch itself, and the miss count between retirements. Each remaining list thus suffers $O([h]J_w\ell)=o(p)$ losses besides its owner's exit. For an internal vertex trace back into a batch from size $\beta$. During the low interval, a request at one of its base neighbors in the batch triggers priority. At most $2\beta/p$ positions there can be taken on owner requests since every owner present at that time still has at least $p/2$ positions there. The loss is bounded by
\[
 O(1+[h]J_w\ell+\beta/p)=o(\beta/[w+12])
\]
using $\beta\ge M-2$ and $2w+2h\le S_0$. Thus each degree stays at least $|B|/[w+13]$, which also justifies the fallback.

At an ordinary retirement $|O|\le 2V/p$ gives $V/X\le1+4/p$. Relative to \ue{B} the extra factor in $X/\Phi(j)$ is bounded below by $1-O(1/(p(j-2)))$. Their product is $1-o(1)$. Ordinary use of the pool and owner pairs do not reduce $X$. Charge early retirements and exceptional rounds using the denominator before each operation. This costs $O((M+J_w\ell)/z)$ per dyadic range. Initially $j\le2[h]$, at most $[h]$ vertices per side are set aside, and the owner count is bounded by either initial size divided by $[w+2h+10000]$. It follows that $X/\Phi(j)\ge[S+230]$ throughout. At a putative first breach the same estimates apply including the last operation, so all batches cannot disappear.

\head{The final partition}
For two surviving batches in distinct groups turn the fewer than $l$ pool vertices into owners. Allocate $[w+h+9800]$ positions in each batch per old or new owner. Use individual degrees for at most $m$ new sources on the same side, \ue{A} up to the threshold at the common height for the other side, and (a) for larger sets. Each batch has size at least $[S+180]$ and $2w+2h\le S_0$, so constant multiples can be tested separately and combined. Apply \ul{3}.

For one batch or two in the same group we have at most $2(20d+1)\le b$ cliques. Each old owner chooses a list in one batch. Remove small cliques and then low-degree vertices as at the beginning of \ul{3}, making these vertices and the pool new owners. Before removals, base degree bounds to the batches add. The removals total at most $[w+h+4501]$, so the allocation estimate there still applies. Keep $2P$ positions per owner in a single specified clique and use \ul{1} with no left clique.
\end{proof}

\section{A three-clique endgame}\label{u:7}

\begin{lemma}\label{u-lem:5}
Let $2d<g\le T$ and $l=J_g$. In a level-$g$ group take a left clique $A$, right cliques $B,C'$ in a common level-$a$ group, $1\le a\le d$, and loose sets $I=Z\sqcup I_0$ and $F$ of combined size less than $12l$. Additional owners anywhere may each have a private list of at least $[g+d+R_0+245]$ positions in $A$. Put
\[
\begin{gathered}
 m=J_a,\qquad \lambda=[g+5],\qquad G=[g+a+15],\qquad
 \Delta=|C'|-|B|,\\
 H=[g+a+R_0+180],\qquad K_1=[g+a+R_0+220].
\end{gathered}
\]
Suppose $|A|\gg H$, $|B|,|C'|\gg K_1$, and the minimum degree in both directions between the right cliques is at least $2\lambda$. Assume the following.
\begin{enumerate}
\item Each vertex of $I$ has degree $\gg l$ into $A$, and those of $Z$ have degree $\gg H$ there. Into each right clique $I_0$ satisfies the small-set condition at threshold $l$ with demand $1000m$.
\item Each vertex of $F$ has degree $\gg K_1$ into at least one right clique, called a strong direction. If the other direction is not strong, its height is $a$ and its degree at least $2\lambda$.
\end{enumerate}
Then the position is winning.
\end{lemma}

\begin{proof}
Whenever $|\Delta|\ge G$ and the size of $A$, degrees from $I$ to $A$ and degrees from $F$ and the smaller right clique to the larger one are all $\gg l$, use the smaller right clique as the pool in \ul{surplus}, with $w=g,\ h=a$. First separate the owners' lists from fixed neighborhoods of $I$ as in \ul{fixed}, losing only constant factors. The surplus exit retains the current lists. In the two arguments below owner pairs do not affect $\Delta$ or the fixed neighborhoods. While any owner remains and immediately after the last one leaves we have $|A|\gg H$ by the list bounds verified below.

\emph{A balanced position with $F$ empty.}
We first give the argument needed with $|\Delta|<G$, $K_0=[g+a+30]$, all three cliques of size $\gg K_0$, degrees from $I$ into $A$ of order $\gg l$ and mutual right degrees at least $\lambda/2$. Try adding the vertices of $B\cup C'$ one at a time to a demand-nine condition into $A$ at threshold $l$. Mark the rejected vertices and maintain the condition for all accepted vertices. There are fewer than $l$ rejections by \ue{C}. While marks remain take the surplus exit at $|\Delta|\ge G$. Once the marks are gone use $2G$ instead. Otherwise stop at $|C'|\le K_0$.

Requests in the forbidden set of $A$ use tight sets first. Then service owners and positions, avoiding the forbidden set of size at most $9l$ on owner requests. Requests in $I$ use a safe neighbor of $A$, and other requests in $A$ first use $I$. Right requests first use a neighbor in the other right clique low into the requested clique at threshold $\lambda$. If the requested clique has a mark, delete a marked vertex internally. For remaining requests choose a preferred clique as follows. While there are marks, right requests prefer their own clique and $A$ requests prefer a right clique without marks, preferring $B$ if both have marks. Once there are no marks all requests prefer $B$. In the preferred clique avoid neighborhoods of vertices in the opposite right clique low into it at threshold $\lambda$. On failure answer internally in the request's own clique. A request in $A$ must first be deleted safely, with the fallback avoiding the recomputed forbidden set.

Both right cliques have at least $K_0-2G-2>2\lambda[a]$ vertices. In each direction fewer than $m$ vertices ever become low and the union of all excluded positions has size at most $\lambda m=o(G)$. At the last failure for a preferred clique remove the historical exclusions and the request from that clique. By (a) there have been at most $l$ failures for it. Counting priorities too gives $O(l)$ exceptions apart from ordinary owner pairs. In particular $I$ retains enough neighbors to avoid the $9l$ forbidden positions. The low-degree estimate leaves mutual degrees at least $\lambda/2-O(l)$, sufficient for the surplus exit.

While both right cliques have marks, $C'$ loses vertices only in exceptional rounds. When just one has marks the same is true of that clique. In each period the difference bound limits losses of the other clique to $O(G)$. Every round except owner pairs and $O(l)$ exceptions removes a right vertex. Thus there are $O(G)$ nonowner rounds before the marks disappear. Thereafter successful ordinary requests from $B,C',A$ respectively increase $\Delta$ by $2,0,1$. This bounds all losses of $A$ other than owner pairs by $O(G)$. Each surviving list loses at most that many positions. The list length while owners remain, and the same bound immediately after the last owner leaves, now give $|A|\gg K_0$ throughout, also when there were no owners initially. At the stop there are only $O(K_0)=o(|A|)$ right vertices. By (a) demand nine extends to arbitrary subsets. Individual degrees give demand nine for $I$ as well, and each owner can use nine positions. Combine the three classes for demand three and use \ul{one}.

\emph{Reaching the balanced position or transferring $A$.}
Return to the initial hypotheses. Check the surplus first in every round. If the smaller right clique reaches $K_1$, we shall see that $F$ is empty and the preceding argument applies. Otherwise, when $|A|\le H$, test $A\cup I_0$ into both right cliques at threshold $l$ and demand $500m$. Until both tests pass maintain only the condition on $I_0$, with the decrements below.
\begin{itemize}
\item Service owners and positions first. Answer $I$ from $A$. On a request in $A$ use $I$ first, then answer internally, deleting a vertex of $A$ in a minimal violating set when a test fails. Before the tests begin use the avoidance rule in \ul{fixed} for the fixed neighborhoods of $I$. Each list loses at most $O(l\ell)$ positions. Consequently the owners are gone before testing starts.
\item Answer $F$ in a strong direction outside the forbidden set. Right requests give priority in order to tight sets, $F$, then a neighbor in the opposite clique low into the requested clique at threshold $\lambda$. For the last type reduce demands in both directions by one. Otherwise delete the request safely and choose internally outside the new forbidden set, the neighborhoods of low opposite vertices and the neighborhoods of low vertices of $F$ for which this is the weak direction. Subject to these restrictions avoid all neighborhoods of $F$ if possible.
\end{itemize}
In either direction the low vertices together number fewer than $m$, so fewer than $2m$ units of demand are lost. A failed test must therefore have a witness containing a vertex of $A$. The union of the positions that must be avoided in either clique has size at most $1000ml+\lambda m=o(G)$. Following a forced hit on an $F$-neighborhood, all remaining vertices not adjacent to $F$ are among the current exclusions. If $F$ does not decrease before the next forced hit, its request must be among the historical exclusions. Since requests are distinct, a strong direction loses only $o(G)+O(l)$ neighbors. If the smaller right clique has reached $K_1$ without a surplus exit, both have size at most $K_1+G$, forcing $F$ to be empty. Weak and interclique degrees are at least $\lambda-O(l)$ by tracing back. Here a requested weak neighbor already gives priority to $F$ unless a tight set intervenes.

On the left, avoidance for loose vertices and fewer than $l$ violation replies per target damage the designated neighborhoods of $I$ only $O(l)$ times. Thus $Z$ is gone by the crossing of $H$ and thereafter $|A|\ge H-O(l)$ as long as trials fail.

\emph{If both tests pass.}
Use $A\cup I_0\cup F$ as the pool. On sets of at most $l$ sources, individual degrees in strong directions and \ue{A} in weak directions each give demand $1000m$, since $ml/[a]+m\ell=O(l\ell)$. Combining the two types gives $500m$ for $F$, and then combining with $A\cup I_0$ gives $250m$ for the pool in each direction. Use tight sets for forbidden requests. Otherwise try the pool. On a miss a pool vertex takes a safe neighbor in a right clique and a clique vertex answers safely in its clique. There are at most $l$ misses while the pool has size at least $l$, so this takes $O(H+l)=o(K_1)$ rounds. With the small pool assign each remaining vertex $100m$ private positions in one right clique and use \ul{fixed}.
\end{proof}

\section{Labels and reserve rows}\label{u:8}
\subsection{The additional edges}

Later we keep blocks on each of two sides, each block coming from a level-$d$ group. When a vertex $x$ risks losing too many neighbors in a block on the opposite side, we set aside some neighbors $y$ as positions. Such a $y$ may itself have to answer requests from the side of $x$. We give $y$ a reserve row into each relevant block there. The neighbors supplied by the row also see $x$. Thus on a request at such a neighbor we can give priority to $x$ and keep $y$. A further difficulty is that one label may not supply enough positions for a transfer. A state shared by several labels will allow us to put the resulting positions together in a single clique.

Construct a separate system for each $3d<\tau\le T$, used only inside a common level-$\tau$ group. Fix one such system and write
\[
 H=\tau-2d,\qquad r=500,\qquad R=[r],\qquad
 l_a=\lfloor(a-d)/2\rfloor,\qquad \Lambda_a=[l_a+1000].
\]
All heights are integers. Type 1 uses $2d<k\le3d$, and activation or intended use of a row has height $d<a,v\le H$. For each index $i$ in the table take a separate output alphabet $\mathcal C_i$ of size $[m_i]$, with $m_i=p_i+r$. A separate ordinary alphabet $\mathcal C$ has size $[m]$ where $m=\tau+r$. Each vertex independently chooses $[10]$ incoming labels in each alphabet and $R$ outgoing labels in $\mathcal C$, the latter forming its \emph{ordinary row}. Write $I(y)$ for the incoming labels of $y$, always restricted to the indicated alphabet. All uniform subsets in the construction are sampled without replacement. Samples are independent except for the stated dependencies.
\[
\begin{array}{cclccc}
 i &\text{input}&p_i&t_i^0&s_i&\text{intended height}\\ \hline
 A^1_k &\mathcal C&T&T-k&k&\text{any}\\
 B^1_{k,a} &\mathcal C&k+d+a&d+a&k&a\\
 B^2_v &\mathcal C\ \text{or a state at }v&3d+v&d+v&2d&d<a\le v
\end{array}
\]
Let $t_i=t_i^0+10000$. Thus $p_i=s_i+t_i^0$. For each permissible input $\alpha$ take a uniform $[t_i]$-subset $D_i(\alpha)$ of $\mathcal C_i$. For $A^1_k$, given these sets, each $y$ takes a personal reserve row of $R$ outputs uniformly from $D_i(\alpha)$ for each input.

\head{The two kinds of $B$-rows}
For each permissible $(i,a)$ of type $B^1$ or $B^2$, take a state space $\mathcal W_{i,a}$ of size $[t_i]$. Its elements are states of height $a$. Each vertex samples $R$ states in each space as its \emph{personal state row}. The same personal state row is used for \emph{all} inputs in this family. Partition each of $\mathcal W_{i,a}$ and $\mathcal C_i$ evenly into $[d]$ colors. The coloring of $\mathcal C_i$ is independent of the intended height $a$ in the sense that it stays fixed as $a$ varies.
\begin{itemize}
\item For $B^1$, independently for each incidence $(z,\gamma)$ of a vertex with an incoming label in $\mathcal C_i$, choose $\Lambda_a$ states of the same color as $\gamma$. They are compatible with $(z,\gamma)$.
\item For $B^2$, choose $\Lambda_a$ states of the color of each $\gamma\in\mathcal C_i$ once per label, shared by all vertices carrying it. Make separate choices for different $a$.
\end{itemize}
When a state $\eta$ is selected at height $a$, a position $z$ must have an incoming $\gamma\in D_i(\alpha)$ compatible with $\eta$. Then $z$ can use $\eta$ as input to $B^2_a$. The per-incidence tables for $B^1$ control the total number of exceptions at the next row change. The shared tables for $B^2$ allow records at different heights to use the same positions.

\head{Edge rules}
Use undirected edges throughout, ignoring loops.
\begin{enumerate}
\item Within a level-$\tau$ group join vertices when the ordinary row of one meets the incoming labels of the other. For type 1 the available inputs to $y$ are its ordinary incoming labels. For $B^2_v$ allow also the height-$v$ states compatible with its incoming incidences in the preceding family. Given an available input $\alpha$, join $y$ to $z$ for $A^1$ when the reserve row meets $I(z)$. For either $B$ type join them if some $\gamma\in I(z)\cap D_i(\alpha)$ is compatible at $z$ with a state in the appropriate personal row of $y$.
\item In a level-$s_i$ group join $x$ to $z$ if some $\alpha$ in the ordinary row of $x$ has $D_i(\alpha)\cap I(z)\ne\varnothing$. For $B^2_v$ also allow as $\alpha$ any \emph{personal} height-$v$ state of $x$ in the preceding family. The number of available inputs to $x$ does not enter this edge cost.
\item In a level-$d$ group join vertices having incoming labels of the same color in one output alphabet. This includes equality of labels. Partition the ordinary and $A^1$ alphabets into $[d]$ colors as well and apply the same rule. In addition give each vertex an independent uniform free color from $[d]$ colors, joining vertices of equal free color in the group.
\end{enumerate}

For the first rule the ordinary and $A^1$ pair probabilities are at most $[25-\tau]$ each. For a $B$-row, a state has on average $\Lambda_a$ compatible outputs in $D_i(\alpha)$, with compatibility tested at the relevant incidence for $B^1$. Equivalently we can fix the other vertex's incoming label and average over the random state. The pair probability per $B^1$ index is at most $2[20+l_a+1000-p_i]$. For $B^2$ allow an additional factor at most $[l_v+1020]$ for inputs. One can first reveal personal states, compatibility tables and available inputs, and then use independence of $D_i$. In particular personal states are independent of compatibility tables even when the same index is used again. The required inequalities are
\[
 k+d+a-l_a\ge4d,\qquad 3d+v-l_v-l_a\ge4d .
\]
The second rule costs probability at most $2[10020-s_i]$ per index and the third at most $[30-d]$ in total. By the group sizes in \us{1}, the total expected edge cost here is $O([10040]n^2/[T])$.

\subsection{Simultaneous estimates}\label{sec:label-est}
The following properties can be imposed simultaneously for all indices and all sets of the indicated kinds. Each statement uses just the specified family and index. Occurrences of a label in a set count vertices holding it as an incoming label.
\begin{enumerate}
\item In an initial leaf clique every label occurs at least the clique size divided by $[m_i]$ times. In any set $B$ of at least $[6d+520]$ vertices, all but fewer than $[m_i-6]$ labels occur at least $|B|/[m_i]$ times. The same holds for ordinary labels with $m$ replacing $m_i$.
\item For any at most $[m-6]$ ordinary labels, fewer than $[\tau+3]$ vertices have at least half their outgoing labels there. For any $E\subseteq\mathcal C_i$ of size at most $[m_i-6]$, fewer than $[m_i-t_i+6]$ inputs satisfy $|D_i(\alpha)\cap E|\ge[t_i-2]$.
\item In the universe of the ordinary rows or of the personal state rows, every set of at most $[q]$ elements is hit at least $[r-50]$ times by fewer than $[q+2]$ rows. Here $1\le q\le\tau-10$ in the ordinary case and $1\le q\le t_i-100$ in the state case. For any set of at least $[t_i]/200$ personal states, fewer than $[t_i-r+12]$ vertices have fewer than $R/500$ hits. The last assertion holds also inside $D_i(\alpha)$ for $A^1$, using its personal reserve rows.
\item In $D_i(\alpha)$ of either $B$ type each color occurs $(1\pm u^{-150})[t_i-d]$ times. For $B^2$ each state has $(1\pm u^{-150})\Lambda_a$ compatible outputs in that set. For any subset of at least a quarter of the set, all but fewer than $[t_i-r+12]$ vertices have at least $R\Lambda_a/8$ compatible pairs between their personal states and these outputs.
\item For $B^1$ fix an output $\gamma$ and a set $Y$ of at least $[2d+100]$ vertices carrying it. Except for a fraction less than $u^{-6}$ of the states of that color, each state is compatible with at least $|Y|\Lambda_a/(2[t_i-d])$ of these vertices. For any set $Y'$ of incidences $(z,\gamma)$ and any set $U$ of states with at most
\[
 C_a=[t_i-d-l_a-1500]
\]
per color, the number of compatible pairs between $Y'$ and $U$ is at most $100\ell(|Y'|+|U|)$.
\end{enumerate}
\begin{proof}
In property 1 the initial mean exceeds the required count by a factor $[10]$. For a fixed $[m_i-6]$ labels the mean hits per vertex are $[4]$. A union bound for $[m_i]$ vertices with less than half this mean gives
\[
 2^{[m_i]}n^{[m_i]}\exp(-[m_i+4]/8)=o(1).
\]
Thus the total occurrences of those labels in $B$ exceed $|B|/[6]$, since $p_i\le6d$. This contradicts having so many deficient labels.

For property 2 the individual tail bounds are at most $\exp(-[r])$ and $\exp(-[t_i-2])$, respectively. Raised to the stated numbers of independent samples they cover the choices of subsets and vertices or inputs. For the first assertion of property 3 the mean is at most $[r-60]$, so the tail probability is at most $\exp(-[r-50])$, with at most $n^{[q]+3[q+2]}$ choices of the set and the rows. In the other two assertions the individual failure probability is $\exp(-\Omega(R))$, which after taking the product covers also the $2^{[t_i]}$ subsets.

The first two assertions of property 4 follow from the uniform-subset tail bounds. For the last, given the table and $D_i(\alpha)$ satisfying the preceding estimates, sample $R$ states. The weights counting compatible outputs in the chosen subset are at most $(1+u^{-150})\Lambda_a$ and their population mean is at least $\Lambda_a/4$, by counting from the outputs. Divide by the upper bound and use the exponential moment argument in \us{1} with $e^{sx}\le1+x(e^s-1)$ for $0\le x\le1$. This gives the same exponentially small lower tail as in property 3.

If property 5 fails for a fraction $u^{-6}$ of a color, specify this many states. Their total number of compatibilities with $Y$ is less than half its mean, which is at least $|Y|[l_a+993]$. This pays for $n^{|Y|}2^{[t_i-d]}$ choices since $t_i-d=a+10000$, $|Y|\ge[2d+100]$ and $a-l_a\le 3d/2+1$. For the last assertion, sample independently per incidence. The total mean is at most $|Y'|/[500]$, and the upper tail pays for at most $n^{3|Y'|+2|U|}$ choices. Summing the failure bounds over the indices gives $o(1)$.
\end{proof}

\subsection{Expansion of rows and online assignment}
Use each family separately. Fix $k$ for $A^1$, $(k,a)$ for $B^1$, or $(v,a)$ for $B^2$. The ordinary rows form one further family. For $A^1,B^2$ a row is indexed by a vertex and an input. For $B^1$ use the personal state row indexed by the vertex alone. The size scale $M$ is $R$ for ordinary, $A^1$ and $B^1$ rows. For $B^2$ it is $R\Lambda_a$, and the elements of the row are the distinct output labels in compatible pairs for the specified input.

The \emph{rank} of a collection of rows is the number of distinct elements in their union. For $B^1$ cap the number of distinct elements in each color at $C_a$ before adding. We use the following limits on the number of rows.
\[
\begin{array}{c|cccc}
 &\text{ordinary}& A^1&B^1&B^2\\ \hline
 \text{limit}&[2d-400000]&[d+100]&[2d-400000]&[2d-400000]
\end{array}
\]
Every $j$ distinct rows within the appropriate limit have rank at least $jM(1-u^{-120})$. In addition, for $B^1$ the uncapped conclusion holds up to $j=[d+l_a+100]$.

\begin{proof}
For the first three families expose the rows successively. Ordinary and personal state rows are uniform samples. For $A^1$ they are independent conditional on the sets $D_i(\alpha)$. The probability per draw of hitting an old element is at most $2jR$ divided by the size of the relevant sampling space. For capped $B^1$ count also hits in the at most $jR/C_a$ saturated colors. Since $a-l_a\ge d$, each conditional failure probability is below $u^{-1000}$. For fixed rows the probability of at least $jRu^{-120}$ failures is at most
\[
 (e u^{-880})^{jRu^{-120}}.
\]
This follows by multiplying conditional bounds for specified failure times and summing over those times. It allows the union over at most $n^{4j}$ choices of rows and over $j$.

For $B^2$ first group rows with the same input. Given tables and sets satisfying property 4, expose the personal states successively within this group of rows. Each of the at most $2jR\Lambda_a$ old outputs in that $D_i(\alpha)$ is compatible with $\Lambda_a$ states. Thus the probability that a new state overlaps the old outputs at least $u^{-145}\Lambda_a$ times is at most
\[
 4jR\Lambda_a[145-t_i]<u^{-1000},
\]
since $t_i=d+v+10000$ and $l_a\le(v-d)/2$. The preceding argument, applied to each group of rows of equal input, makes the fraction of such states less than $u^{-140}$. Discard them entirely. By property 4 the total shortfall, including repeated outputs within one input, is less than $u^{-130}$ times that group's total size scale.

For distinct inputs, fix the $j$ rows and reveal the personal states and compatibility tables first. Expose the independent $D_i(\alpha)$ one input at a time, counting hits in the union of outputs of earlier inputs. Truncate this union to $2jR\Lambda_a$ arbitrarily before exposure if necessary. Truncation is never needed on the event of property 4. The sum of conditional mean bounds over at most $j$ exposures is at most
\[
 2j^2R\Lambda_a[9500-2d].
\]
By iterating the exponential moment estimate, the probability of a total exceeding $jR\Lambda_a u^{-130}$ is at most $\exp(-jR\Lambda_a u^{-130})$. This second estimate is unconditional on property 4. A union bound gives both estimates at once, even when a vertex reuses its state row with different inputs. Their sum gives the rank bound.
\end{proof}

\begin{lemma}[Online assignment]\label{u-lem:online}
In any sequence presenting at most one third of the indicated limit of distinct rows, each presented row can keep at least $M(1-3u^{-80})$ elements permanently for its exclusive use. For $B^1$ the retained elements also obey the cap per color. A batch known in advance can use the rank bound directly.
\end{lemma}
\begin{proof}
For $B^1$ impose the rank estimate also with cap $\lfloor C_a/2\rfloor$. In the proof above this costs at most a factor three in the one-step probability estimate. We allow processing a row before it is presented. Call all elements appearing in any processed row old. In $B^1$ also call every element of a color old as soon as that color has $\lfloor C_a/2\rfloor$ distinct elements in the processed union.

When a row not yet processed is presented, start a batch with it. Update the old elements, then add any unprocessed row meeting the old elements in at least $Mu^{-80}$ elements, updating again. Continue until none qualifies. Each additional row increases the rank by at most $M(1+u^{-150}-u^{-80})$. Comparing the rank lower bound with the single-row upper bound $M(1+u^{-150})$ shows that additional rows form less than a $2u^{-40}$ fraction of all processed rows. Applying this argument up to the first possible crossing of the limit excludes that crossing.

For any $j$ rows in the new batch, removing the elements old before the batch loses at most $Mu^{-80}$ per row by the preceding stopping rule. In $B^1$ each remaining color has actual unused capacity at least $\lfloor C_a/2\rfloor$. Thus the union rank with residual capacities is at least $jM(1-2u^{-80})$. The other three families use the same argument without color caps.

Assign elements by integral flow. Connect the source to each row with capacity its rounded demand, each row to its elements with capacity exceeding the total demand, each element to its color with capacity one, and each color to the sink with its residual capacity. Without caps use a single unrestricted color. If augmentation stops short of the demand, the rows reachable from the source in the residual network have total demand larger than their union size capped by the available capacities of the colors. This contradicts the rank bound. On later presentations of a processed row reuse its assignment.
\end{proof}

\subsection{Quantities protected during play}\label{sec:scores}
Associate to each target $B$ a nonincreasing denominator $\mu_B$ with $|B|/\ell^2\le\mu_B\le |B|$. It may be reset at a merger or change of level. Usually $4\le c\le u$. Type 1 will use a separate fixed coefficient. If $n_\gamma$ occurrences of incoming label $\gamma$ count in the target, put
\[
 z_\gamma(B)=\min\{1,c[m_i]n_\gamma/\mu_B\},\qquad
 F(O,B)=R^{-1}\sum_{\gamma\in O} z_\gamma(B).
\]
Only ordinary rows $O$ use $F$, with $m$ in place of $m_i$. For an ordinary or personal state row $O$ and a target group $H'$ set
\[
 G_i(O,H')=\frac1R\sum_{\alpha\in O}\min_{B\subset H'}
                 \frac1{[t_i]}\sum_{\gamma\in D_i(\alpha)}z_\gamma(B).
\]
Use only inputs allowed in the table. The entire target group is within the row owner's level-$s_i$ group. For an ordinary row the target group has height $H$. For a personal state row intended for use at height $v$, check only $B^2_v$, taking a level-$v$ group in the owner's level-$2d$ group. The minimum ranges over current targets only, with empty minimum one.

For both type 1 outputs use as target the active part of an entire level-$d$ group, with denominator its active size and $c=[2000]$. The numerator counts also the vertices set aside in \us{9} for this purpose. For $B^2$ use the targets of the current level. Count active vertices in general, deducting used positions as specified in \us{9} when making reservations.

On a request touching a term in the sums, the row owner is an available reply by the edge rules. A requested owner needs no further protection. Deleting one target vertex costs at most $[\tau+11]/\mu_B$ in $F$ and $[m_i-t_i+2011]/\mu_B$ in $G_i$. Indeed there are $[10]$ incoming labels per alphabet, even if a label occurs in every $D_i(\alpha)$. If targets merge into $B'$ with $c'/\mu_{B'}\ge c/\sum_B\mu_B$, each new $z_\gamma$ is at least the $\mu_B$-weighted average of the old ones by concavity of truncation. Thus $F$ is at least the old minimum and $G_i$ does not decrease. Removing an entire target cannot lower $G_i$ either.

\head{Counting low scores}
Fix a level and a group $H'$ with at most $[j]$ historical targets. In each target the active portion counted only shrinks, has at least nine tenths of the active size, and has at least $[6d+520]$ vertices. In a dyadic size interval for a target, fewer than $[\tau+3]$ ordinary rows ever have $F<1/4$. Indeed use the last counted set of the interval. The exceptional set in property 1 of Section~\ref{sec:label-est} contains every label with $z_\gamma<1$ at any time in the interval, since $c\ge4$. Now use property 2. Extra vertices set aside for type 1 may be ignored.

If the inner value for an input of $G_i$ ever falls below $1-u^{-2}$, its $D_i(\alpha)$ meets one of the exceptional sets in at least $[t_i-2]$ positions. By property 2 and a sum over size intervals, the union of such inputs has size at most
\[
 [q_i],\qquad q_i=m_i-t_i+8+j .
\]
For ordinary rows in type 1 we have $j\le H-d$ and $k+H-d\le\tau$. For $B^2$ on ordinary rows, $j\le H$ and $2d+H=\tau$. Thus $q_i\le\tau-9000$. For personal rows after activation the targets are blocks, $j\le v-d$ and $q_i\le d+v-9000$. If $G_i<1-2u^{-2}$ at least $[r-2]$ inputs belong to that historical union. Property 3 gives fewer than $[q_i+2]$ such rows per group. Summing over the $[w-v]$ possible groups in one level-$w$ parent gives fewer than $[d+w-8000]$ personal rows. At any one time the same estimate holds including rows not yet activated.

\subsection{Exceptions at a change of row}\label{sec:change}
When a $B$-row provides a new position, the vertex at that position may need to start a $B^2$-row whose input is the selected state. The same personal state row is reused across inputs. We need a bound that allows this dependence.

Fix $i=B^2_v$ and one of its intended heights $a\le v$. Write $t=d+v$, $p=3d+v$. Let $E\subseteq\mathcal C_i$ have size at most $[m_i-6]$. Consider only inputs with $|D_i(\alpha)\cap E|\le[t_i-2]$. Call $(\alpha,y)$ bad if the $R$ personal states of $y$ have at least $R\Lambda_a/8$ compatible pairs with $D_i(\alpha)\cap E$. Count a pair only when $\alpha$ is actually an available state of an incoming label of $y$ in the preceding family. Simultaneously for all choices we may impose
\begin{equation}\label{u-eq:L}
\begin{array}{c|c}
 \text{family supplying the input}&\text{upper bound on bad pairs}\\ \hline
 B^1_{k,v}&[p+16000]\\
 B^2_{v_0}\text{ at height }v &[p+l_v+2000].
\end{array}
\end{equation}

\begin{proof}
First ignore availability. Fix the sets $D_i$, the $B^2$ compatibility table and $E$, using the degree bound in property 4. A uniform personal state has at most $2\Lambda_a$ bad outputs and their mean is at most $u^{-2}\Lambda_a$. Hence the failure probability for a vertex at a given input is at most $\exp(-[r-4])$. Sum over inputs for that vertex and then multiply over distinct vertices. We may require fewer than $[p+20]$ vertices with any failure. Indeed the resulting failure bound still tends to zero after allowing $2^{[m_i]}n^{4[p+20]}$ choices. For inputs from $B^2$ a vertex has at most $[10]\Lambda_v$ available states per supplying family. This proves the second line.

For inputs from $B^1$ we need a finer count. At fixed input fewer than $[t_i-r+12]$ vertices fail, by the previous estimate using only the $2^{[t_i]}$ subsets of $D_i(\alpha)$. Condition on all $B^2$ rows. For each vertex $y$ and color $c'$ let $P_{y,c'}$ be the set of inputs of that color giving a bad pair with $y$, still ignoring availability. If
\[
 |P_{y,c'}|\ge[t_i-d-l_v+1000],
\]
the number of such vertex-color pairs is at most $[d+l_v+t_i-r+12-1000]$. This follows by multiplying $[t_i]$ possible inputs from the $B^1_{k,v}$ state space by the per-input failure bound and dividing by the threshold. Charge at most $[10]\Lambda_v$ actual inputs per pair. Since $2l_v\le d$, the total is less than $[p+11000]$.

For smaller sets, sample compatible states independently per $B^1$ incoming incidence. The mean hits on its $P_{y,c'}$ are less than $[2000]$. Samples with at most $[3000]$ hits contribute altogether less than $[p+3100]$ by the bound on the number of vertices with any failure. For the other samples the total may be bounded by $[p+5000]$ simultaneously. Indeed specify the samples and their hit counts. If the sum is $b'$, the probability is at most $e^{-b'}$ by independence and the upper tails, and the number of choices is at most $n^{5b'/[3000]}$. Sum and multiply by $2^{[m_i]}$. This still tends to zero. The $B^1$ incidence choices were independent of the conditioned $B^2$ tables and personal state rows. This proves \ue{L}. There are only polynomially many families, so all the probability bounds can be summed. The edge count may be imposed by Markov's inequality together with the other random constructions.
\end{proof}

\head{An additional eligibility test}
Consider a personal state row intended for use at height $v$ and one level-$v$ group on its side. Fix $i=B^2_v$. Set $\lambda=3d$ for a row of $B^1$ and $\lambda=3d+l_v$ for one of $B^2$. For each current block $B$ let $E_B=\{\gamma\in\mathcal C_i:z_\gamma(B)<1\}$. Call an input state $\alpha$ eligible when both tests hold.
\begin{enumerate}
\item In each block $|D_i(\alpha)\cap E_B|\le[t_i-2]$.
\item For each $d<a\le v$, fewer than $[\lambda+30000]$ vertices $y$ able to use $\alpha$ form a bad pair in \ue{L} for any of the $E_B$, counting the union over blocks.
\end{enumerate}
Fewer than $[d+v-9000]$ states ever fail at this level. For each block and each size interval use the exceptional set on the last target. If enlarging $E_B$ this way makes the input fail the first test, count it under the first test and do not use \ue{L} for it. For remaining inputs \ue{L} applies after enlargement and no old bad pair is lost. For the first test use the bound on $q_i$, including the margin $m_i-t_i=2d-9500$. For the remaining inputs multiply the total in \ue{L} by $[v-d]$ and the numbers of size intervals and intended heights, then divide by $[\lambda+30000]$. Use $p+v-d-3d=2v-d\le d+v$.

When a personal row has at least $[r-1]$ ineligible states, include it in the low-$G_i$ priority rule. On a target request whose incoming label lies in $D_i$ of any state of that row, the row owner can answer. Protect the whole row, including currently eligible states, until the number of ineligible states falls below the threshold. Property 3 gives the same order of magnitude for the number of low rows as before. Require fewer than $[r-2]$ ineligible states per group at activation. At any fixed time the number of rows failing this stronger test, summed over the groups as above, is less than $[d+w-8000]$.

\head{Using an earlier eligibility test}
In the marking stage of \us{9} the current height is $w'\ge v$. For a target block of size $\beta$ the denominator is at least $\beta/\ell^2$. The number of actual exceptional deletions while the block is checked is bounded at each level by
\[
 2+\beta/[2d+w'+950000].
\]
Trace back to the last time with fewer than $[r-1]$ ineligible states, or to activation. Throughout a subsequent low interval, requests that could damage the relevant incoming positions belong to exceptional rounds, with at most two extra losses for the crossing. Follow the same level-$v$ group across levels. In a given block and level the number of relevant output labels for which physical deletions cost at least $u^{-5}$ in $z_\gamma$ is less than
\[
 [p-2d-w'+5000]+1\le[d+5001].
\]
Use the smallest denominator of the interval, at most $[10]$ incoming labels per deletion, and $\beta\ge[6d+w'+R_0+280]$. Other losses due to setting positions aside and assigning them are checked in \us{9}.

For an input eligible at the reference time and a fixed intended height $a$, at most $[d+5022]$ states have at least $\Lambda_a u^{-20}$ compatible outputs among these damaged labels. Indeed each output has exactly $\Lambda_a$ compatible states. By property 3, fewer than $[3d]$ vertices hit this set at least $[r-50]$ times even after summing over blocks and levels. Other vertices lose only $o(1)$ beyond their original bad fraction of at most $1/8$. Thus, excluding at most $2[\lambda+30000]$ vertices, each vertex able to use this input has at least $R\Lambda_a/2$ compatible incidences with $z_\gamma\ge1/2$ in every block at each intended height, subject to the further losses checked in \us{9}. If there was no persistent low interval use the current test directly. We need discard only the fewer than $[r-1]$ states ineligible at the reference time. All bad-pair counts used the full input availability relations of the graph and therefore cover candidates chosen after the tests.

\section{Reducing the active graph}\label{u:9}
\subsection{The stages, the priority rules and the root}

In one step of the descent we go from height $w$ to $v=w-1$. We refer to the whole time spent on this step as a \emph{level}. At the start, one or two level-$w$ groups, the parents, contain the active set. Its nonempty parts in their level-$v$ children are the units, numbering $j\le 2u$. All vertices start active. The active set only shrinks and its size is $V$. A clique $Q$ in this section means the active part of a leaf. Apart from the active vertices, we have a pool $\pool$ and three sets of vertices kept separately, the standby set $Z$, the frozen set $Z_f$ and a temporary set $Z_p$. Retirement normally moves vertices to $\pool$. Before any adjustments at the beginning of each level, put the current pool on a roster for that level. The roster only shrinks.

\begin{itemize}
\item From the root to height $3d$ the pool threshold is $L$. If only one unit remains on reaching $3d$, take the one-sided exit at $w=3d$. Otherwise the two surviving units have least common group of height $g>3d$. The two level-$(g-1)$ groups containing them are the \emph{sides}. Write $E$ for the surviving vertices outside these sides.
\item In the middle stage, from $3d$ to $2d$, and in the final stage, from $2d$ to $d$, the threshold is $2L$. If just one side remains active at the end of a level, take the one-sided exit using the height $w$ of its parent at the \emph{start} of the level. Otherwise each side has one surviving unit. If both reach $d$, go to \us{10}.
\end{itemize}
Reaching $v$ means finishing the step down to $v$. Before replying, finish the adjustments. When the pool falls below threshold after the root stage and just one side is active, end the level. In all other cases below threshold, retire a smallest unit if $j\ge3$ and check again, and otherwise end the level. When a reply is due, use priorities first and then try the pool. On a miss, take an active neighbor, subject to the special fallback rules below. A priority reply or a miss makes the round \emph{exceptional}. With an ordinary pool reply only the requested vertex can be lost from the active set.

At the root stage each clique is a block $B$, with $\mu_B=|B|$. Thereafter blocks are the active parts of level-$d$ groups. They undergo no further splitting or merging. Write
\[
 c=4(100\ell^4)^{T-w},\qquad a_w=10^{-4}(100\ell^4)^{w-T}.
\]
Then $c\le[1]$ and $u^{-1}=o(a_w)$. In the root stage monitor all the systems of \us{8}, checking $F$ only for targets in the same level-$\tau$ group. Afterwards use only $\tau=g$ and put $H=g-2d$. The net mass on reaching $2d$ determines an integer $\delta\ge0$. In the final stage defer marking while $w\ge H-\delta$ and mark when $w<H-\delta$. We write $G_2$ collectively for the scores corresponding to the $B^2$ outputs.

\head{What the reduction must deliver}
The net mass $W$ defined below accounts for the loose vertices and for losses charged in advance. First check whether both sides remain active. The three possible conclusions are as follows.
\begin{enumerate}
\item[(i)] Both sides reach $d$. There are large cliques in two distinct level-$d$ groups. After putting the active vertices of all small cliques and the separately held vertices into the pool, $V-|\pool|\ge[S+298+2d]$. Fewer than $2L$ survivors are outside the two parents. The degree guarantees for vertices on the same side and the absolute guarantees for earlier vertices and vertices outside the sides are given in \ue{17} and Section~\ref{sec:split-degrees}. These are the hypotheses used in \us{10}.
\item[(ii)] One side survives before marking. After releasing the separate classes as in \us{19}, the active vertices lie in blocks of size at least $[S+w+d+278]$ in one level-$w$ parent. The active size minus the number of loose vertices is at least $[S+2w+294]$. Fewer than $2L$ survivors are outside the parent. In the root and middle stages there is a relative base-degree bound into each block. During deferral in the final stage we need this only for vertices of the common level-$g$ group. The others have absolute degree bounds into large cliques.
\item[(iii)] One side survives after marking begins. The size, net mass and outside count are as in (ii). All vertices in the parent have the relative base-degree bound into every block. For each outside vertex \us{19} uses an absolute degree bound, a frozen list, a live reservation or a row still under protection to supply $[P(w)+610000]$ neighbors of one color in each block, with multiplicity at most $[3d+5000]$. Here $P(w)=\max(3d,w+3d/2)$.
\end{enumerate}
We first prove the estimates leading to \ue{18}. Section~\ref{u:19} checks the final release of the separate classes at the one-sided exit.

\head{Priorities}
On a request at an active, standby, temporary or frozen vertex, give priority to a neighbor on the roster. This includes requests at positions also carrying records. Two rules below for live frozen positions and marked vertices precede the roster rule. All three give exceptional rounds. Next use any applicable rule in the following list, subject to the refinements at freezing and marking.
\begin{enumerate}
\item For a vertex outside a clique $Q$, monitor its base degree with low threshold $|Q|/(4[k])$, where $k$ is its actual height to $Q$. Check all cliques in the root stage, and thereafter only large cliques in the vertex's own parent.
\item After the root stage monitor base degrees into each block, with low threshold $a_w\mu_B/[k]$, taking $k=d$ for vertices of the block's group. The range is reduced in parts of the final stage.
\item For ordinary rows check $F$ into each block with low threshold $a_w$, and $G_i$ into each applicable target group with low threshold $1-u^{-1}$. Type 1 is checked only until the corresponding batch of records is made. We specify the other final-stage checks below.
\end{enumerate}
While a vertex is low, every request that could damage the corresponding quantity triggers this or an earlier priority. A requested vertex itself no longer needs protection. Use base edges for base degrees and the edges of \us{8} for positions and score tests.

\head{Standby vertices}
During the root and middle stages denote a level-$d$ group with active vertices by $U$ and its active size by $b_U$. In each dyadic interval of the root stage, start a counter $R_U$ at zero for the actual number of active and standby vertices deleted in $U$ in exceptional rounds. Retire the entire group early if
\[
 b_U<[S+d+v+260]\quad\text{or}\quad R_U>b_U/[T+60].
\]
The middle stage replaces these tests by the block rules below. The active part of $U$ is a union of blocks in one unit. Always test a counter once more before resetting it.

For type 1, in each system still monitored, allow standby vertices for each incoming label $\gamma\in\mathcal C_i$. Count the active and the designated standby occurrences together in $z_\gamma$ with denominator $b_U$, so the cutoff for value one is
$\lceil b_U/[m_i+2000]\rceil$.
When retirement of a clique or block, or a selection from old small cliques, takes away part of $U$, keep the minimum necessary number of departing occurrences of each label to retain at least the smaller of its old count and its new cutoff. These vertices go on standby, so $z_\gamma$ does not drop. Whenever $b_U$ halves from the last adjustment, and at the start of each level, trim the standby sets to the same requirement. Keep a vertex separately as long as at least one label or other record needs it. It counts towards neither $V$ nor the pool. It is unavailable for ordinary pool replies and as a fallback except where specified in the marking case. It retains all protection as a vertex, and requests at it follow the stated priorities.

On full retirement of $U$ all its standby vertices enter the pool. Other batch releases occur only at the halvings, level changes, retirements and selections just described. The number held solely for the cutoffs in $U$ is at most
\[
 \sum_i[m_i]\bigl(2b_U/[m_i+2000]+2\bigr)\le b_U/u^{1000},
\]
including all systems in the sum. We bound the additional vertices kept for records separately. A standby vertex selected for a record is registered independently in each role and need not continue counting for a label.

\head{Root stage}
Use intervals $z\le j<2z$ for powers of two $z$. Within each interval count, from zero, actual exceptional deletions $R_Q$ in each clique $Q$. Retire the clique early if
\[
 |Q|<[S+290+v]\quad\text{or}\quad R_Q>|Q|/[T+60].
\]
Check the old counters before changing intervals. On a miss any clique supplies a base neighbor, using completeness in the requested vertex's own clique.

Initially in the interval there are at most $2z[v]$ cliques, bounding the number of nonempty retirements. Count base-degree and $F$ priorities by clique and size interval. For each $G_i$, after fixing a level-$H$ group and a system of indices, fewer than $[T]$ vertices ever become low during a level by Section~\ref{sec:scores}. The number of relevant nonempty groups is at most the number of cliques. Count pool misses between successive additions and add the roster priorities. The number of exceptional rounds is
$\Os(T+v+\log_u z+3)$.
Early retirements of cliques cost in vertices at most
\[
 2z[S+290+2v]+[T+60]\sum_Q R_Q .
\]
For $X=V-|\pool|-|Z|+L$, after division by $\Phi(j)$ the interval loss from these retirements and exceptional rounds is $O([S+290+2v]/z)$, since $2T+v\le S_0+2v$. For early retirement of groups $U$, there are initially at most $2z[v-d]$ such groups. The size threshold costs at most $2z[S+260+2v]$ and the counter term is treated in the same way. The $O(z[v-d]\ell)$ additional batches of standby releases do not change the exceptional-round bound. The small correction for $|Z|\le V/u^{100}$ in ordinary retirements is included in the mass calculation below.

Trace the base degree from the start or the last time above threshold, at clique size $t$. While low it loses at most $2+t/[T+60]$ per interval. By (b) at the start, each surviving clique still gives each outside vertex at least $|Q|/(60[k])$ neighbors. For $F$ use the last time at or above threshold and the final clique size of the interval as a lower bound on the denominator. Section~\ref{sec:scores} gives a loss $O(u^{-49})$ per interval plus the effect of at most two crossing deletions. For $G_i$ fix the level-$H$ group and sum over the targets in it. For type 2 we have $m_i-t_i+H\le T-9000$ and use the clique counters. For type 1 use $m_i-t_i+2011+H-d\le T-7000$ and the $U$ counters. Both losses are $o(u^{-40})$ per interval. All initial scores are one by the initial label counts. Consequently
\begin{equation}\label{u-eq:16}
F\ge a_w/2,\qquad G_i\ge1-2u^{-1}.
\end{equation}
The $G_i$ scores are carried across levels. The total of the small losses still suffices.

\subsection{Clique and block bounds and the net mass}

\head{Tests after the root stage}
Call the cliques surviving the root stage \emph{large}, and let $t_Q$ be the size of $Q$ at that time, retained as a fixed weight. A clique declared small remains small. Write $I$ for the active vertices in cliques that became small at earlier levels and $J$ for those in cliques becoming small during this level. At the start of each level reset counters $R_Q,R_B$ to zero. Count actual exceptional deletions in each clique and in each block, counting standby, frozen and temporary vertices of the block as well in $R_B$. Put
\[
 \begin{gathered}
 M=[S+w+280],\quad B_0=M[d],\quad \beta=|B|,\quad i=|B\cap I|,\\
 \mu_B=\max(i,B_0,\beta/\ell^2),\qquad K_w=2d+w .
 \end{gathered}
\]
In the middle stage take $A=T$. While marking is deferred take $A=g$, monitoring base degrees into blocks only for vertices of the common level-$g$ group. During marking take $A=K_w+\delta$ and monitor only vertices of height at most $w+d$ to the block. Make the following checks at every step.
\begin{enumerate}
\item A large clique becomes small if $|Q|<M$. In the middle stage it also becomes small if
\[
 R_Q>\min\{t_Q/[T+60],\ |Q|/[3d+60]\}.
\]
In the final stage replace this test by $R_Q>|Q|/[w+60]$.
\item Retire the whole block if $\beta<B_0$, $R_B>\beta/[A+950000]$, no large clique remains in it, or $|B\cap J|>\beta/\ell^2$. Further early retirements will be specified below.
\item Put $t=\lceil\max(B_0,\beta/\ell)\rceil$. If $i>2t$, retain a sample of $t$ of the $i$ vertices and move the others to the pool. Recheck all conditions. There are $O(\ell)$ such selections per block and level.
\end{enumerate}
On reaching any middle-stage height $v$, require the total size of large cliques in each surviving block to be at least $[S+d+v+260]$. Retire it early otherwise. This test can be imposed throughout the level. Complete all adjustments that add to the pool before ending a level, resuming play if the pool reaches threshold again. Count a nonempty full retirement of a block only once.

\head{Preservation of degrees and scores}
For every vertex still being monitored into a large clique or a block respectively we have, with the appropriate height $k$,
\begin{equation}\label{u-eq:17}
d_Q(x)\ge |Q|/(100[k]),\qquad
 d_B(x)\ge a_w\mu_B/(2[k])\ge \beta/[k+2].
\end{equation}
The monitored $G_i$ scores and, before the final stage, the $F$ scores satisfy \ue{16}. For cliques argue as in the root stage, using parent height at most $3d$ in the middle stage and $w$ in the final stage. Start the block bound after the root stage by adding the clique bounds, using completeness within a clique. At a level change merge $J$ into $I$. A surviving new denominator is at most $\ell^2$ times the sum of the old ones since each is at least the corresponding size divided by $\ell^2$. The height to the new block is at least that to any old clique in it. The decrease of $a_w$, increase of $c$ and merger property in Section~\ref{sec:scores} carry the estimates over. Before selecting a sample, retire blocks below the new size threshold. No restart is needed on a discarded block.

At a selection the denominator drops from $i$ to $t$. Each neighborhood retains in expectation at least a fraction $t/i$ of its size. Even with up to $t/u^{60}$ positions required to stay, sampling the remainder uniformly costs only a factor $1-O(u^{-60})$. We can retain simultaneously at least a fraction $(1-2u^{-20})t/i$ of each protected base neighborhood and the same fraction of occurrences of each relevant incoming label with an additional allowed error $u^{-50}t/[m_i]$ for the latter. Indeed only base degrees at least half the low threshold need be checked. A required incoming count below the error is automatic. The other expectations are much larger than $u^{100}$. Apply the deviation bound to the random part, using the deterministic part alone if the random expectation is below the allowed error. The union bound applies. In normalized terms the $z_\gamma$ values lose at most $2u^{-20}$ relatively and $u^{-49}$ additively.

Between selections trace back using the last denominator $\mu$. During a continuous low interval at most $2+\beta_{\rm end}/[A+950000]$ neighbors are damaged, taking the last size while the block is retained and allowing two more vertices at a crossing. Relative to the low threshold this costs $O(\ell^2/(a_w u^{60}))$ plus the crossing error. For $F$ before marking, use $A\ge g$ and the root-stage argument. For type 1 in the middle stage use the block counters. Standby vertices replace the occurrences cut off by selections, leaving only physical deletions to count. Each level-$H$ group has at most $[d]$ targets. For $G_2$ in the final stage there are also at most $[d]$ blocks per such group, so $m_i-t_i$ plus the exponent of their number is at most $3d-9000$, below $A$.

For $G_i$, the selection errors must be estimated \emph{before} summing over blocks. At each level apply the relative and additive bounds to each label in each block. A block has $O(\ell)$ selections, giving a relative loss $O(\ell u^{-20})$. The minimum over blocks loses at most this same proportion. The analogous statement holds for additive losses. Thus all levels together cost $o(u^{-10})$ from selections. Other damage while low is summed over blocks from the last time at or above threshold. This gives \ue{16} and \ue{17}. Middle-stage misses can be answered in any active block by \ue{17}. We discuss final-stage misses at the end of the section and account separately for a few sparse samples taken during the middle stage.

\head{Net mass}\label{sec:net-mass}
Define
\[
 W=V-|\pool|-2|I|-2|J|-|Z|-|Z_f|-|Z_p|,\qquad X=W+2L .
\]
Set $e=T+w-d$ in the middle stage and $e=\max(T,g+w-d)$ in the final stage. There are at most $2[w-d]$ blocks in a level. Retirements, selections, releases and the additional whole-group operations below number $\Os(w-d)$ in total. Count block priorities for low degrees and ordinary rows by target and size interval. Clique priorities total $\Os(2w)$. For each $G_i$ in the middle stage count by level-$H$ groups using $j\le H-d$ in Section~\ref{sec:scores}, giving at most $\Os(3d+w-d)$ priorities per family. In the final stage $G_2$ for ordinary rows gives at most $\Os(d+w)$ priorities. When $H>w$, use the actual bound $2[w-d]$ on the number of blocks in the group. Personal state rows are counted separately with the same bound.

Vertices outside the common level-$g$ group lie in $E$ and participate altogether in fewer than $L$ rounds, as verified below. The pool while replies are due contains more than $J_g$ vertices of the common group. Thus the number of misses from within the group between two additions to the pool is at most $J_g$. Base-degree priorities at height greater than $g$ concern only outside vertices. Including the initial roster, freezing and the additional priorities below, each level has at most $[e+20]$ exceptional rounds. The maximum defining $e$ allows for the entire roster even if $g+w-d<T$.

The number of vertices becoming small in this level is at most
\[
 B_1=2[w]M+[T+60]\sum_Q R_Q
\]
in the middle stage. Indeed $t_Q\ge |Q|$, so either counter test pays for the current size. Replace $T$ by $w$ in the final stage. These vertices have already been charged twice, so their retirement or selection incurs no further loss. The number of previously uncharged vertices in blocks retired early under the tests above is at most
\[
 2[w-d]\bigl(B_0+[S+d+v+260]\bigr)
       +[A+950000]\sum_B R_B+2\ell^2 B_1 .
\]
The last term covers blocks with too many newly small vertices. The comparisons needed are
\[
 \begin{aligned}
 A+e&=2T+w-d\le S_0+2w &&\text{in the middle stage},\\
 A+e&\le S_0+2w+\delta &&\text{in the final stage}.
 \end{aligned}
\]
Indeed $e\le3d+w$ and $g\le2d+w+\delta$ while marking is deferred. The exponent multiplying the clique counters in the final stage is only $w+60$.

\head{Forced use of positions}
In each marking level start a further counter $D_B$ at zero for each block. Count only replies using a live reserved position for a low degree into a large clique or block, or for a low $G_2$ score. Charge the block of the reply, without counting the request. The integer $\delta$ is the fixed extra mass exponent available for the final stage. Retire the block early if
\[
 D_B>\beta/[S_0+\delta+900000].
\]
Since the block-degree tests extend only to height $w+d$, the three counts are respectively at most $\Os(2w)$, $\Os(2w)$ and $\Os(w+d)$, the last by the length condition on the $B$-rows below. All are $\Os(2w)$ as $w>d$. Multiplying the actual counts by the displayed denominator pays for these retirements. Ordinary counters still count every exceptional deletion.

\head{The recurrence}
The normal allowance for nonordinary losses and the corrections specified below in a middle or final level is
\[
 B_*=[S+2w+292].
\]
In a final level allow a further $[S_0+2w+\delta+950050]$ solely for the two block counter costs. The extra errors for larger rosters and batch freezing in the middle stage will be paid out of extra net mass at the start of the level. Use the previous normalized estimates at the root.

Just before an ordinary retirement, $|I|\le2V/\ell+O([w-d]B_0)$, $|J|\le B_1$ and $|Z|\le V/u^{100}$. We will have $|Z_f|+|Z_p|\le V/\ell+O(B_*)$, allowing $B_*$ here and below to include the extra errors where applicable. Hence
\[
 \begin{aligned}
 V&\le (X+O(B_*))/(1-7/\ell),\\
 \frac{X'}{\Phi(j-1)}
 &\ge\left(1-O\left(\frac{1}{(j-2)\ell}\right)\right)
         \frac{X}{\Phi(j)}-O(B_*).
 \end{aligned}
\]
This follows by substituting $X'\ge X-2V/j$ in \ue{B}. Each $j\ge3$ occurs at most once in such a retirement. The product is at least $1/2$ since $\log u=o(\ell)$, and the total additive loss is $O(uB_*)$. If $W\ge c_0[S+2w]$ initially on this level, then initially $X/\Phi(j)\ge(c_0/4)[S+2v]$. Dividing $c_0$ by $100$ per level suffices, with $c_0\ge[298]$ in the ordinary case. At the root use $I=J=Z_f=Z_p=\varnothing$ and replace $2L$ by $L$ in $X$. Starting from $c_0=[299]$, since $100^{2T+1}<u$, we obtain at every level end
\begin{equation}\label{u-eq:18}
W\ge[S+298+2v].
\end{equation}
Where we restart with extra net mass, we check the errors against the corresponding initial ratio. All counts are stopped at the first possible failure, including at most two vertices at a crossing. Positivity rules out the disappearance of all units. Since each actual round deletes two vertices, the process reaches an exit.

\subsection{Separation and deferred freezing of the old roster}

\head{Degrees at separation}\label{sec:split-degrees}
A vertex already in the pool on reaching some height has roster priority at every subsequent level. A request at any of its base neighbors in a surviving large clique therefore gives an exceptional round. From separation onwards charge only actual exceptional losses by interval or level and the sparse freezing described below. There are at most $2T$ freezing batches, each taking at most a $2u^{-6}$ fraction of each relevant neighborhood.

At height $g-1$ the ancestors of the two sides already occupied both units, so the vertices of $E$ were then in the pool and $|E|<L$ ever since. For $x\in E$ and a surviving large clique $Q$ put $k=k_Q(x)$. By the size and relative degree bounds at that height and the root-stage clique counters, at height $3d$ the degree is still at least
\[
 \max(t_Q,[S+g+289])/(200[k]).
\]
In each middle level the loss is at most $2+t_Q/[T+60]$ plus the sparse loss. In the final stage there are at most $[e+20]$ exceptional rounds per level with $e\le g+d$. Thus until the exit
\[
 d_Q(x)\ge[S+g+285-k].
\]
For a vertex in its side but already outside its current parent, let $k$ be its height to that parent. On reaching $k-1$ it was in the pool. From then on it has at least $[S+276]$ neighbors in every surviving large clique on its side. For separation in the root stage use the previous argument with $k$ in place of $g$. In the middle stage start at size $s\ge[S+k+280]$ and charge at most $2+s/[3d+60]$ per later middle level and the sparse losses. In the final stage use the same starting size and fewer than $[5d+30]$ exceptional rounds in total. These bounds still hold at the last step before a clique becomes small, allowing for two crossing deletions.

\head{Batches by height}\label{sec:batches}
At $3d$ the surviving vertices of the sides outside their respective level-$3d$ units form the \emph{old roster}. On each side split them into batches by height $3d<k<g$ to that unit. Their total is less than $L$ and each batch only shrinks. A side has a \emph{large roster} while it has a batch of size at least $J_k$. For $2d<k\le3d$, if both sides reach $k-1$, let $X_k$ consist of the surviving vertices in a side's level-$3d$ group of height $k$ to its surviving unit. These too are in the pool. A batch index always includes the side.

We impose two sets of group checks. To check a level-$t$ group on reaching $a$ means that if it has active blocks, its large cliques must have total size at least
\[
 [S+a+t+260].
\]
Retire the entire group early otherwise, repeating the checks before the level formally ends. Every group checked is contained in a unit. A new check involves at most $2[a+1-t]$ groups, so even at the last root level the extra loss is $O(T[S+2a+261])$.
\begin{enumerate}
\item On reaching $3d$ check all $2d\le t\le3d$. While the side has a large roster continue these checks down to $2d$, dividing each threshold by four at each level and using only $t\le w-1$.
\item For each $X_k$, on reaching $a=k-1$ check all $2d\le t\le a$. Continue as in the first rule while this batch has more than $[3d+10]$ vertices.
\end{enumerate}
An initial check can be run in both directions during the level, without knowing which units will remain. Stop a continuing check as soon as its population condition fails.

During continuation there are fewer than $J_T$ ordinary requests from active vertices on that side per level. Indeed take a witnessing batch still above threshold at the last such request. Its members had roster priority throughout. The requests contradict (a) with that batch, since the second population threshold exceeds $J_k$ as well. Thus direct deletions and sparse freezing cannot alone reduce a group to its new threshold. A group retired by continuation had at least four times that threshold in large cliques at the start. The loss through changes to small cliques and other early retirements, after allowing for direct deletions and freezing, pays for the additional loss. Charge in increasing order of height and at a fixed height use just the strongest check. Each height multiplies the cost by at most two, for a factor below $2^{2T}=o(u)$.

\head{Reference sizes in surviving blocks}
For a block $B$ put
\[
 t_B=\sum_{Q\subset B}t_Q\ge[S+4d+260],
\]
summing over cliques present at $3d$. Keep this reference size unchanged even when cliques become small. Trace only blocks still active. Ordinary and whole-group retirements cannot split such a block, so its loss of large-clique weight since $3d$ comes only from cliques becoming small.

Fix a nonempty old batch with $N$ vertices still in play, and write $\nu=\log_u N$. We may use just these vertices at earlier times. For a large clique $Q$ on their side put $j_0=k$, and on the other side put $j_0=g$. At height $k-1$ the batch had already separated from both units. By the root-stage estimates and the first middle-stage clique counter test, each of these vertices has degree into $Q$ at least
\[
 \frac{\max(t_Q,[S+k+280])}{1000[j_0]}
\]
throughout the middle stage. Use the relative degree at $3d$ for large $t_Q$ and the size threshold at $k-1$ for small $t_Q$. Apply (c) to the batch and $Q$ and absorb $10N\ell$ on the left. We get
\begin{equation}\label{u-eq:19a}
|Q|\ge\frac{\max(t_Q,[S+k+280])}{10^5\ell}\min(1,N/[j_0]).
\end{equation}
This remains true at the first test for becoming small.

If $\nu>3d+10$, the size test cannot make a clique on this side small in the middle stage. If also $\nu+k>7d+10$, this holds on the opposite side as well. In the unsaturated cases the respective size exponents are at least $S+\nu+279$ and $S+\nu+k-g+279$. In the saturated case use $S+k+279$ and $10^5\ell=o(u)$. On either applicable side $t_Q\le[d+2]|Q|$. Thus a clique becoming small by either counter test loses weight at most $[T+63]R_Q$. In a surviving block each level has $R_B\le 2+t_B/[T+950000]$. Summing over levels gives loss of weight less than $t_B/100$. Consequently on the applicable side
\begin{equation}\label{u-eq:19}
\sum_{\substack{Q\subset B\\Q\ {\rm still\ large}}}t_Q\ge0.99t_B,
 \qquad \beta\ge[S+4d+250]\min(1,N/[j_0]).
\end{equation}
When the opposite side qualifies, each surviving batch member still has at least $[S+4d+250-g]$ base neighbors in the large cliques of that block. These are separate estimates for surviving blocks, independent of how many others have retired.

If the population assumptions persist into the final stage, the size conclusion of \ue{19} persists. To see this without any additional assumption on individual opposite degrees, adjoin to each current large clique $Q$ the vertices of $Q$ lost in exceptional rounds so far in the final stage. Each remaining roster member has degree into this union at least its lower bound at $2d$, since a request at its neighbor triggers priority. There is no new freezing sample during the final stage. Applying (c) to the union gives \ue{19a} with a subtraction of at most $[5d+30]$, far too small to trigger the size test. The final clique counter test cannot fire either since $M/[w+60]=[S+220]$. This preserves the required block weight.

\head{Deferred freezing}
To \emph{freeze} a batch of the old roster is to give each member private positions on the opposite side. Do this once per batch. Freeze immediately on reaching $3d$ if
\[
 N\le [7d-k+30].
\]
Otherwise freeze on first dropping to this threshold, and freeze all outstanding batches on reaching $2d$. If one side has no active block and the middle-stage exit is available, no further freezing is required. In a middle level first update the population after the two deletions, check early retirements, then freeze the batches still due. Repeat the adjustments after freezing. Simultaneously qualifying batches may be handled successively.

For immediate freezing at $3d$ the required degrees and block weight hold initially. In other cases, just before the first crossing the population was above threshold and a round removes at most two. Hence $\nu+k>7d+10$ and $\nu>3d+10$. Both hold also if the threshold has not been crossed by $2d$. By \ue{19} and \ue{17}, writing $\beta_*$ for the active size of an opposite block just before freezing, every owner has at least
\[
 \max\{[S+4d+250-g],\,\beta_*/[g+2]\}
\]
base neighbors there. Assign each owner
\[
 P_*=\max\{P_0,\lfloor\beta_*/[T+60]\rfloor\},
 \qquad P_0=[5d+R_0+100]
\]
private positions in the block.

First sample independently with probability $u^{-6}$. We can retain at least a fraction $u^{-6}/2$ of each owner's neighborhood and at most $2u^{-6}$ of each active block, large clique, large-clique set used in a group check, and protected base neighborhood. For every incoming label occurrence set and each existing record require the same upper bound with additive error $[50]$. For means below $[40]$ use the upper tail, and otherwise use relative error and a union bound. All relative incoming cutoffs still in use are much larger than $[100]$. Since $N\le2L$,
\[
 P_*N/[g]+(P_*+1)\ell
 =o\left(u^{-6}\max\{[S+4d+250-g],\,\beta_*/[g+2]\}\right).
\]
Apply \ue{A} in the sample. Move only the assigned vertices to $Z_f$, deducting them from the active set and existing records. Their total is at most $V/u^{40}$. Indeed the term $N\lfloor\beta_*/[T+60]\rfloor$ is immediate. For $N\le[g]$, summing \ue{19a} gives $\beta_*\ge N[S+4d+250-g]$, and for $N>[g]$ use $\beta_*\ge[S+4d+250]$. For immediate freezing at $3d$ use the initial size. Thus $NP_0\le\beta_*/u^{100}$. Freezing itself does not count as a physical deletion. All sparse losses in normalized quantities total $O(Tu^{-6})$, preserving \ue{16}, \ue{17} and the degree estimates above.

Frozen vertices retain all individual protection and cannot be used for ordinary pool replies or for misses. On a request at a live frozen position give its owner priority. This gives fewer than $2L$ replies over all levels. If another priority uses a position whose owner survives, count the actual deletion in $R_B$. A position has only one owner. On retirement of the block return the positions to the pool.

\head{Truncation by the number of blocks on the owner's side}
Let $b'$ count the active blocks on the owner's side. In the middle stage use the following cap on each list, where $\beta$ is the active size of the block containing the positions.
\begin{equation}\label{u-eq:19b}
\max\left\{\left\lfloor\frac{\beta}{[T+60]}\right\rfloor,\
 [9d/2+R_0+100],\ \min\{P_0,b'[T+R_0+100]\}\right\}.
\end{equation}
Process lists at each level start and whenever the active size of this block or the number of blocks on the owner's side has at least halved since the last processing. Shorten only lists above the cap and put excess positions into the pool. Clear ownerless positions also when the batch population halves or reaches zero. These operations add $O(T\ell)$ pool additions per block and level. Up to constant factors the occupancy in a given batch and block can be estimated using the current population, block count and size. If the owner's side runs out of blocks in the middle stage, return all positions of the batch to the pool. Since the last actual truncation or freezing, the counters give total physical losses at most
\[
 T(2+\beta_{\rm then}/[T+950000]),
\]
where $\beta_{\rm then}$ may be the size just before that operation. Thus more than nine tenths of the required list length remains at the end of the middle stage.

We need the middle-stage occupancy bound only before ordinary retirement and at formal level changes. The proportional terms sum to less than $V/u^{50}$. When there is a large roster the remaining terms for all these batches total at most
\[
 O(TL[w-d]P_0)\le[S+3d+w+102].
\]
The first group check gave the side with the large roster at least $[S+3d+w+259]$ vertices in large cliques at the level start. This pays for the extra term even if the large roster disappears during the level. We may now suppose the owner's side has no large roster, so $N<J_k$.

Consider the last term of \ue{19b}. If $\nu\le d+w+100$, the total is at most
\[
 O(N[w-d]P_0)\le[S+2w+201].
\]
Otherwise $\nu>3d+100$. The batch has already been frozen and we have yet to reach $2d$, so
\[
 d+w+100<\nu\le7d-k+30,\qquad k+w<6d-70.
\]
Each block on the owner's side has size at least $N[S+4d+248-k]$ by \ue{19}. The amount required is only $O(Nb'[w-d][T+R_0+100])<V/u^{100}$. This is where deferral is used. Freezing every batch at $3d$ would give no such constraint on $k+w$ from its current size.

For the fixed middle term, when $\nu\le7d/2+100$ the total is at most $[S+2w+201]$ since $w\ge2d$. Otherwise $k>7d/2+98$, and \ue{19} applies on the opposite side. Each opposite block has size at least $N[S+4d+248-g]$, paying for its own term with total cost $o(V/u^{100})$. On reaching $2d$ we no longer use the freezing threshold inequality. Without a large roster, $N<J_k$, the absolute degrees to surviving large cliques on the owner's side and (c) give at least $N[S+274]$ active vertices per block on that side. As the opposite side has at most $[d]$ blocks, this also pays for the term capped using $b'$.

\head{Extra mass and the order of batch operations}
When a group check gives a level-start lower bound $G$ on the large-clique total, first pay for the preceding level's ordinary retirements and other losses under its own rules. Before the formal level change clear ownerless positions due for release, continuing play if the pool is replenished to threshold. Truncations and cancellations specific to a change of level take place after fixing the new roster. While the check continues, if $G$ exceeds the ordinary errors by a sufficient factor, the initial net mass is at least $G/2$. Indeed the preceding pool ended small, the number of old small-clique vertices is at most $2V/\ell+O([w+1-d]B_{0,{\rm prev}})$, and the newly small vertices are covered by the preceding $B_1$. The additive errors total $O([S+2w+285])$. The standby set is $o(V)$ and the frozen set has the bounds just proved. For the temporary set treated below we use the second group check in parallel for the larger batches. Take the largest extra lower bound when several apply. All corresponding extra costs remain smaller even after multiplication by $u^5$. If $G$ is below the ordinary requirement use \ue{18} directly.

This also gives $V\le2W$ at the start of every middle level. Even freezing with a large pool costs in total less than $W_{\rm start}/u^{38}$ by using the initial $V$ as an upper bound. This is negligible in the recurrence. For immediate freezing at $3d$ the pool is small and the same estimate holds. If a large roster persists to $2d$, we get the further bound $W\ge[S+5d+257]$. If a batch $X_k$ still exceeds $[3d+10]$, we get $W\ge[S+k-1+2d+257]$. Here the repeated divisions by four cost less than $4^T<u$. Use these bounds only while the respective conditions hold.

\subsection{Entry to the final stage and the remaining frozen lists}

At height $2d$ denote the net mass by $W_*$ and set
\[
 \delta=\lfloor\log_u W_*\rfloor-S-4d-240 .
\]
By \ue{18} this is a nonnegative integer, and $V\le2W_*$. If final batches are frozen at $2d$, first fix the new roster and handle them as above. Truncation and release leave the net mass unchanged. Use the values of $W_*$ and $\delta$ after charging freezing. Restarting with $W_*$ gives, in addition to \ue{18}, the bound
\[
 W\ge[S+2(w-1)+\delta+239]
\]
at each final level end. Indeed the ordinary costs are still covered as for \ue{18}. The two extra counter costs have exponent at most $S_0+2w+\delta+950050$, covered by the restart. Use the larger of the two initial bounds and divide by $100$ per level, since $100^{2T+1}<u$.

If $\delta\ge H-d$, marking is never needed and we can drop all freezing, records and label checks. Otherwise $\delta<d$ and no large roster remains. During deferral keep the ordinary rows, $G_2$ for $B^2$, and the records below. The type 1 scores $G_i$ are needed only until $2d$. For each type 1 batch with $k>2d+\delta$, call a block \emph{large for the batch} if its active size at this point exceeds $[11d-k+\delta+R_0+500]$, and small for it otherwise. Keep this classification fixed. Since $V\le2W_*$, on the two sides together fewer than
\[
 [k-2d-250]
\]
blocks are large for this batch. Its population is now at most $[3d+10]$, since otherwise the second group check would imply $\delta\ge k-2d$.

\head{Keeping frozen positions}
Recall $P(w)=\max(3d,w+3d/2)$. If frozen lists are still needed, after fixing each new roster replace \ue{19b} by
\[
 \max\{[P(w)+d+R_0+70],\ b'[T+R_0+70]\}.
\]
Process the lists again when the block count halves. Use only the first term for $b'=0$. The cap at the end of the middle stage exceeds the new one by a factor of at least $u^{29}$, since each side has at most $[d]$ blocks at $2d$. Count losses from the last actual truncation.

Before an ordinary retirement the term involving $b'$ is covered by the lower bound $N[S+274]$ for each block on the owner's side and $w-d\le d$. For $w\le3d/2$ this term includes the first, since $b'\ge1$ whenever ordinary retirement is still possible. For $w>3d/2$ and $N\le[7d/2+100]$ we have $N[P(w)+d+R_0+70]\le[S+d+w+170]$ per block. Otherwise use the opposite-side conclusion of \ue{19}. If just one side remains active, there are no more ordinary retirements in this level. Continue replying by the same rules until the pool is small.

On a request at a live frozen position first use the owner. A frozen vertex cannot be newly designated as a position. During deferral, while $b_1\le b'<2b_1$, priorities for low block degrees and low ordinary rows towards the owner's side total $O(b_1[T+5])$. Low block degrees of frozen vertices towards their own side give at most $\Os(2d+w-d)$ replies, since they started in that side's level-$2d$ parent whenever they still belong to a surviving block. Low degrees into large cliques and low $G_2$ scores give $\Os(2w)$ replies, also far below the first term. During marking, towards the other side only low ordinary rows count, and on the same side the block-degree tests stop at height $w+d$. The same bounds apply. Once the owner's side has no blocks there are no low-degree or low-score priorities towards it. Roster priority itself cannot take a frozen position and misses do not use one. Summing from an actual truncation, even across levels, using the then current $b'$ and height, all forced losses total less than one percent of the length then assigned. Thus a live list always has more than half the current required length.

\subsection{Two kinds of records for type 1}

Call the batches $X_k$ \emph{type 1}. After reaching $2d$ the vertices in the two level-$2d$ parents are \emph{type 2}, including frozen, standby and pool vertices there. These types partition the survivors in the two original level-$3d$ groups. A record of the first kind keeps positions on the same side for reserve rows that may be activated later. A record of the second kind is in the opposite block for use by certain type 1 vertices themselves. In this section only, write
\[
 b=\lfloor\log_u\beta\rfloor-R_0,\qquad D(q)=[q+R_0-200000].
\]
Here $b$ is a block size exponent and $D(q)$ is a number of positions, distinct from the label set $D_i(\alpha)$.

\head{When to create candidates}
Index a record of the first kind by $i=A^1_k$ or $B^1_{k,a}$. Write $t=t_i^0$, so $p_i=k+t$. Activation at height $v_0$ requires $A^1$ and all $B^1$ with $d<a\le v_0$. In each block choose, with $b$ evaluated at activation,
\begin{equation}\label{u-eq:19c}
\begin{aligned}
 q(i)&=\min\left(C_i,\max\left(b-p_i,\min\left(b-2d-t,
     \left\lfloor\frac{b+6d-k-2t}{2}\right\rfloor\right)\right)\right),\\
 C_A&=5d,\qquad C_B=4d .
 \end{aligned}
\end{equation}
Denote the resulting values by $q_A,q_a$. In advance enumerate every integer $\lfloor5d/2\rfloor-2\le q\le5d$. Put
\[
 h_0=\min\{k,\max(2d,p_i+q-6d)\}.
\]
Create the candidate on reaching $\min(k-1,h_0)$. From creation to activation require at least one of
\begin{equation}\label{u-eq:19d}
\begin{array}{ll}
 {\rm (i)}&p_i+q\le b,\\
 {\rm (ii)}&p_i+q\le6d+h_0,\qquad h_0+t+q\le b .
 \end{array}
\end{equation}
Cancel permanently if both fail. In particular $\beta\ge[p_i+q+R_0]$ at creation, by the size test at the corresponding height in case (ii). Omit candidates with $t+q<3d+h_0-2$.

We check that \ue{19c} always selects a surviving candidate. The conditions on $b$ are monotone, so test at activation. If (i) fails then $q\le b-2d-t$ and $2q\le b+6d-k-2t$. Also $p_i+q\le6d+k$, since otherwise the latter inequality gives $p_i+q<b$. For $h_0=2d$ use the former inequality, and otherwise the latter, to obtain (ii). If $h_0>2d$ then $3d+h_0\le t+q$ since $k\le3d$. In the remaining case use $b\ge6d+v_0$. Adding $t$ to the two inner terms gives $b-2d$ and $\lfloor(b+6d-k)/2\rfloor$, both at least $5d$, and the caps suffice as well. In addition
\begin{equation}\label{u-eq:19e}
q_A\ge K_{v_0},\qquad q_a\ge5d/2-1,\qquad q_a+l_a\ge3d-1 .
\end{equation}
For $A^1$ the two inner terms are at least $k+v_0$ and $\lfloor(4d+v_0+k)/2\rfloor$. For $B^1$ they are at least $3d$ and $\lfloor(7d-a)/2\rfloor$. This proves the claims.

\head{Creating records of the first kind}
Fix $x\in X_k$. At each creation date record eligible inputs separately for each level-$H$ group in the current unit on the same side. Require a label $\alpha$ of the ordinary row of $x$ to satisfy, for every surviving block $B$ of that group,
\[
 [-t_i]\sum_{\gamma\in D_i(\alpha)}z_\gamma(B)\ge3/4 .
\]
By \ue{16} exclude at most $8u^{-1}R$ labels per group and date. At activation $v_0\le H$, so use only the level-$H$ group containing the then current parent on this side. Intersect over indices and dates. In all, $O(T^4u^{-1}R)$ labels are excluded. Impose a condition on a side only while it has targets. Monitor the type 1 scores $G_i$ up to the last corresponding creation date.

For each eligible input at least $[t_i]/2$ outputs $\gamma$ have $z_\gamma(B)\ge1/2$. Each has at least $\beta/[m_i+2001]$ positions including the relevant standby vertices, so take $D(q)$ of them. Make a single shared record for the same batch, block, index, length and output label. At activation take a copy as it stands then. Delete lost positions from records and copies without replacing them.

In selections from old small cliques, retain every active vertex still in such a record. Continue holding separately those already on standby. Cancel the block's records at full retirement. At level changes and whenever the batch size or block size at least halves since the last cleanup, clear redundant records together and release their standby vertices. Activated copies are counted separately. Only $\Os(w-d)$ pool additions are introduced per level. At a level change make the release after fixing the roster.

\head{Size of the first kind of record}
Under \ue{19d}(i), all shared records for the parameters in question total at most $[m_i]D(q)\le\beta/u^{190000}$. Under (ii), if $x_0=|X_k|\le[h_0+10]$, the estimate $x_0R[t_i]D(q)$ is at most $\beta/u^{180000}$.

Suppose (ii) holds and $x_0>[h_0+10]$. Let $s_B$ and $s_Q$ be the large-clique total in the block and the sizes of its large cliques at creation. The checks then give
\[
 s_B\ge[6d+h_0+R_0+259],\qquad \beta_{\rm then}\le[30]s_B .
\]
Indeed on the level just finished the old small-clique count was at most $2B_0+2\beta_{\rm then}/\ell+2$, the newly small count at most $\beta_{\rm then}/\ell^2$, and $B_0\le[6d+h_0+R_0+281]$.

At separation each such clique had size at least $s_Q$ and the $x_0$ vertices have had roster priority since then. Each has retained at least $s_Q/(1000[k])$ neighbors and also the absolute lower bound $[S+277]$ from separation. By (c), up to the test for becoming small,
\[
 |Q|\ge\frac{\max\{s_Q,[S+k+277]\}}{10^5\ell}\min(1,x_0/[k]).
\]
For the size test use the original size at separation, at least $[S+k+280]$, divided by $1000[k]$ as the individual degree bound. The later heights are at most $\min(k-1,h_0)$ and $x_0>[h_0+10]$, so none of these cliques can become small by size. For the losses in these degrees use the second clique counter test in the middle stage and the total exceptional count in the final stage. Also $s_Q\le t_Q$ and $s_Q\le[d+2]|Q|$. Hence in the middle stage the weight $s_Q$ lost at a counter test is at most $[T+63]R_Q$. The block has survived throughout. Summing with $\beta_{\rm then}\le[30]s_B$ and the bound on $R_B$ gives loss below $s_B/100$. The final-stage clique counter cannot fire. Summing yields
\[
 \beta\ge[6d+h_0+R_0+250]\min(1,x_0/[k]).
\]
For $x_0\ge[k]$ use the shared-record estimate. Otherwise use $x_0R[t_i]D(q)$ with $k+t+q\le6d+h_0$. Thus all records awaiting activation together occupy $o(\beta/u^{100})$ positions.

\head{Losses before activation}
As long as $x$ survives, on a request at a position for an eligible input, $x$ can answer by edge rule 2 of \us{8}. Both vertices lie in the same level-$k$ group. As $x$ has roster priority, every physical deletion still being tracked is exceptional. A vertex has only $[10]$ incoming labels per alphabet. From creation onwards all actual damage across the outputs in question totals at most $[3d+h_0+40]$, since $e=3d+w$ in the middle stage and $e\le5d$ in the final stage. By $t+q\ge3d+h_0-2$ the damage is $o([t_i]D(q))$. Batch freezing and the sparse designations checked below each cost an $o(1)$ fraction. Thus until activation at least $[t_i]/3$ outputs each have at least $D(q)/2$ available positions.

\head{Records of the second kind and temporary vertices}
For each $X_k$ on reaching $k-1$, make records in each surviving opposite block $C$. Use its exponent $b$ and put
\[
 P_k=2d+k,\qquad q_0=\max(P_k,b-g).
\]
For each label $\alpha$ of the ordinary row of $x$ with enough incoming occurrences, record $D(q_0)$ positions in the active part of $C$. Share a record for a given batch, block and label. At $k-1$ we have $b\ge6d+k+259$, hence $b-g\ge P_k$. By \ue{16}, $\mu_C\ge\beta/\ell^2$ and $c\le u$, at least $a_kR/4$ labels qualify. In the middle stage and during deferral truncate to the new value whenever $b$ decreases. Shorten only overlong records and never replace actual losses.

Positions that would cease to be active at a selection go into $Z_p$ as temporary vertices. They count in neither $V$ nor the pool and cannot be ordinary pool replies or fallbacks on a miss. They retain individual protection. Keep a position active if required by a record of the first kind, and charge it only once to net mass if already on standby. At level changes, truncations and halvings of the batch size release redundant positions together. On block retirement return the remainder to the pool. This gives $O(T\ell)$ additional pool additions per block and level. After determining $\delta$, if marking is unnecessary or $k\le2d+\delta$, release these records for the batch after fixing the new roster. Otherwise use in the final stage
\[
 P_{k,w}=\min(P_k,3d+w)=T+\min(k-2d,w-d).
\]
During deferral take $q_0=\max(P_{k,w},b-g)$. Once marking starts, truncate at each level according to $P_{k,w}$, preferring positions never designated. This does not reduce the number already designated.

For the length term $b-g$ use shared records, costing at most $[m]D(b-g)\le\beta/u^{190000}$. When the batch has at most $[3d+10]$ vertices, the fixed term in the middle stage costs at most $[3d+10]R D(P_k)<[8d+R_0-190000]$. In the final stage it costs at most $[3d+10]R D(P_{k,w})<[6d+w+R_0-190000]$. Larger batches matter only in the middle stage. Across all blocks the cost is at most
\[
 2LR\cdot2[w-d]D(P_k)\le[S+k-1+w-190000].
\]
At the level start the second group check gave at least $[S+k-1+w+259]$ vertices in large cliques. For initial creation one can use \ue{18} directly. This supplies the extra allowance in the net mass recurrence. If the population drops during a level, use the higher initial bound through that level. At the end clear by the current population. Above threshold the check continues, and below it the small proportional bound applies. The factors of two from cleanup are absorbed by the constant margins.

For a surviving $x$ before marking, a request at a position still recorded gives an exceptional round. Since the last actual truncation or creation, each level costs at most $2+\beta_{\rm then}/[g+950000]$ in the block apart from the sparse freezing loss. Hence on entering marking each recorded label still has at least $D(P_{k,w})/2$ positions.

\subsection{Marking and the accounting of damage}

\head{Rows during marking}
Assume $w<H-\delta$ and take $A=K_w+\delta$. Each vertex of type 1 or 2 uses a row or family of rows separately towards each opposite block. Initially use ordinary rows, except that type 1 vertices with $k>2d+\delta$ use the second kind of record on their ordinary labels, with length exponent $P_{k,w}$. When a current row for a vertex and block becomes too low, \emph{mark} that pair once, designating reserved positions in the block for the vertex. A vertex ever designated is called \emph{used} permanently. A vertex ever marked is called a \emph{marked vertex} and cannot become a new position.

Suppose $x$ is marked towards an opposite block $C$ at height $v_0$, an input $\alpha$ is chosen, and a batch of vertices $y$ is designated. Each $y$ is of type 2. They activate the following reserve rows towards each surviving block $B$ on the side of $x$.
\begin{enumerate}
\item If $x\in X_k$ is of type 1, use $A^1_k$ as an auxiliary row, and a $B$-row for each $B^1_{k,a}$ with $d<a\le v_0$. The input $\alpha$ is an ordinary label. For each block use the copy of the first record specified by \ue{19c} at this time, shared by the whole batch. Keep $q_a$ unchanged for $B^1$, and cap $q_A$ at $3d+w$ at each level start. If $k>2d+\delta$ and $B$ is large for the batch, use just the ordinary row without records instead.
\item If $x$ is of type 2, the input $\alpha$ is an ordinary label or a state of height $v_0$. Use $B^2_{v_0}$ at every intended height $d<a\le v_0$. For each $\gamma\in D_i(\alpha)$ with $z_\gamma(B)\ge1/4$, take as a record $D(q)$ unused active vertices of the block carrying $\gamma$, where
\begin{equation}\label{u-eq:19f}
q=\min(4d,\max(3d,b-5d)).
\end{equation}
Here $b\ge6d+v_0$, so $3d+v_0+q\le b$. Thus the definition of $z_\gamma$ supplies enough vertices. Share this record across all new positions and intended heights. As $b$ drops truncate by \ue{19f} without replacing physical losses.
\end{enumerate}
Prefer unused positions in truncations. At each level start drop rows with $a>w$. Monitor all retained $B$-rows towards the opposite side. For designation or exit use only the one with $a=w$. On its own side each personal state row is also checked for $G_2$ of $B^2_a$ and the additional eligibility condition of Section~\ref{sec:change}, separately towards each level-$a$ subgroup. This subgroup specifies only the range of the same-side protection. The records used across the sides remain unchanged.

\head{Scores for records}
Use $F$ of Section~\ref{sec:scores} for ordinary rows without records. Keep the same-side $G_2$ tests of ordinary rows throughout, even after a row change or a mark towards an opposite block. Count only unused active vertices for ordinary $F$ and $G_2$. For ordinary rows with records and for $A^1$, let $n_\gamma$ count surviving unused positions in the record, zero for an absent record, and set
\[
 F^*=\frac1R\sum_{\gamma\in O}\min(1,2n_\gamma/D(q)),
\]
with the current length exponent $q$. For $B^2$, writing $O$ for the personal state row and $\gamma\sim\eta$ for compatibility, take
\[
 F^*=\frac{1}{R\Lambda_a}
    \sum_{\eta\in O}\sum_{\substack{\gamma\in D_i(\alpha)\\\gamma\sim\eta}}
             \min(1,2n_\gamma/D(q)).
\]
For $B^1$ let $n_\eta$ count unused occurrences $(z,\gamma)$ in the records compatible with state $\eta$, over $\gamma\in D_i(\alpha)$. Take
\[
 F^*=\frac1R\sum_{\eta\in O}
       \min\{1,n_\eta/(D(q_a)[l_a+900])\}.
\]
Compute separate scores for different target blocks when a row uses different records. In truncating retain surviving unused positions first up to the new length. Count designated positions separately from the remaining record capacity. Thus truncation neither lowers a monitored score nor reduces the number already designated. Individual $B^1$ records are never truncated.

\head{Low scores and registration}
If any such score falls below $a_w$, give the row owner priority on requests damaging its numerator. If the score of an ordinary row with or without a record or of any retained $B$-row falls below $a_w/2$ towards a block, immediately register a mark for the vertex and block. Stop monitoring these rows towards that block. Even if the crossing is for a future height, use the current height for designation. When $A^1$ falls below $a_w/2$, separately register an \emph{auxiliary shortfall} and stop checking that auxiliary row. The auxiliary row and the mark are independent. Registrations persist across levels. If several crossings occur at once, record all names before processing them successively. No action is needed for a block already retired. Register before the next selection or request, including crossings from adjustments themselves.

When $x$ leaves play or $C$ retires, the reservations of the batch lapse. Used vertices remain used. At that time and each later level start check their ordinary rows towards each unmarked opposite block. If $F\ge1/32$, revert permanently to that ordinary row, cancelling reserve rows and shortfalls towards that block. Otherwise keep the existing rows. Process crossings from this step before any such restorations. A marked block retains its existing arrangements, including auxiliary rows still required.

\head{How many positions to designate}
At the first processing of a mark, the row used for designation satisfies
\begin{equation}\label{u-eq:20}
F\ge a_w/3\quad\text{or}\quad F^*\ge a_w/3 .
\end{equation}
Indeed one round directly deletes at most two vertices. A selection and the sparse losses in one adjustment cost $o(a_w)$ as proved below, and $a_w$ decreases at level changes. Ordinary rows start from \ue{16} or the restoration threshold. The second kind of record starts from $a_k/4$ at creation. We check new reserve rows separately.

For an ordinary row without records use $\kappa=K_w$, for the second kind of record $\kappa=P_{k,w}$, and for a $B$-row
\[
 \kappa=\min(K_w,q+l_w),
\]
where $q$ is the current single-label length exponent of the row used. Apply \ul{online} and choose an ordinary label or a state among the exclusive elements as the next input $\alpha$. For $B^2$ choose a state with sufficiently many exclusive output labels and use only these compatible exclusive labels. Give the marked vertex $[\kappa+630000]$ distinct unused positions, none ever marked. For $F$ take only active vertices, and for $F^*$ take active, standby or temporary vertices in the relevant record. All positions are in the same block and share an incoming label color. Keep their active or separate status and retain them in selections. A live reserved position cannot enter the pool or be an ordinary fallback. For uniform accounting keep the positions in their original block even after the reservation lapses, until full retirement or the end of this stage.

Require all new rows for each position towards each applicable block to start with scores at least $1/1000$, with $1/32$ required for an ordinary row without records. New personal state rows must start with each $G_2\ge1-2u^{-2}$ and satisfy the activation test of Section~\ref{sec:change}. Ordinary $G_2$ protection continues. We prove availability below.

\head{Order of replies}
On a request at a live frozen position first use its owner. Next, whenever a marked vertex can answer, use one. Then follow the basic priority rules. Suppose $y$ is a live position for $x$ and could answer a request at $z$ by low cross-side score of a reserve row. Then $z$ has an incoming label in the relevant $D_i(\alpha)$ and $x$ has $\alpha$ in an ordinary or personal state row. If $x$ has type 1 then $x,z$ share a level-$k$ group, and for type 2 a level-$2d$ group. Thus if $x\ne z$ the marked-vertex rule takes precedence, and if $x=z$ the reservation lapses in this round. Such a low score cannot force use of a position whose reservation is still needed. The ordinary rows activated by type 1 in the exceptional case above require separate accounting. A request at a live position itself also triggers marked-vertex priority. If a marked vertex is itself a position for another reservation, charge its use once as damage due to a marked reply.

\head{Stopping the counts}
For a mark let $q'$ be the counting exponent for the row triggering the crossing. For ordinary rows with or without records take their own $\kappa$. For a $B$-row of intended height $a$ take $q'=\min(K_w,q+l_a)$ with its current exponent $q$. This may be smaller than $\kappa$ for the actual designation. For a shortfall take the current length exponent of $A^1$. Split into polynomially many classes in $T$ by level, row type, activation and intended heights, indices, the two lengths and the counting exponent. For each class count all events, including lapsed ones, up to the first step attaining
\begin{equation}\label{u-eq:21}
N^*(q')=[e-q'-R_0+300000].
\end{equation}
If this is below one, stop at the first event. For simultaneous events use only the subset needed to reach the stopping value in the counting argument, postponing designation until the stopping value is ruled out.

By \ue{19e} and \ue{19f}, $q'\ge3d-1$ for every mark. Marks of type 1 vertices themselves and auxiliary shortfalls have $q'\ge K_w$. Since $e\le3d+w$, up to these stopping values each level has at most $[w-R_0+300010]$ marks and at most $[d-R_0+300010]$ each of type 1 marks and shortfalls. This permits \ul{online} in each block separately. Use the actual row for designation. An independent assignment for counting may use the triggering row. Each operates within one block and a fixed row family. Carry the actual assignment for a block and family across levels without resetting it. The counting assignment need never be realized by positions. Each vertex is marked just once towards a block, so the rows that must be separated are distinct.

For all classes except the second kind of record we have $\kappa\le4d$. For that record $\kappa=q'$ and we may multiply by \ue{21} directly. Thus fewer than $[6d-60000]$ vertices have ever been designated, far fewer than the size of any surviving large clique. Use these bounds first for classes with $N^*\ge1$. In the others make no designation until a first event has been excluded.

\head{Sparse designation}
Choose the required number uniformly from the at least $[\kappa+R_0-202000]$ candidates supplied below. Let $Y$ be the unused part of any relevant incoming occurrence set, record, set of vertices in a record compatible with a specified $B^1$ state, or base neighborhood of a survivor in a large clique. For the current candidate set $U$ we can make the number selected from each $Y$ at most
\[
 u^{-100000}|Y\cap U|+[1000].
\]
The inclusion probability is below $u^{-160000}$. Apply the upper tail in \us{1} to at most a fixed power of $n$ sets.

In one block follow any such decreasing unused set with initial set $Y_0$. For ordinary rows, the second kind of record and $B^2$ the assignments use exclusive output labels within each family. Each vertex can be a candidate in at most $[11]$ of these selections. For $B^1$ use exclusive states with at most $C_a$ per color. Take the labeled occurrences in $Y_0$ for $Y'$ in property 5 of Section~\ref{sec:label-est}. The sum of the intersection sizes over the selections of this index is at most
\[
 100\ell([10]|Y_0|+[2d-400000]).
\]
Summing gives a bound on all designation losses since the starting time,
\begin{equation}\label{u-eq:21a}
u^{-99980}|Y_0|+[2d+1010].
\end{equation}
For $B^1$ counted in occurrences both terms may be multiplied by $[10]$. Start a record at creation or at the last actual truncation. For $B^1$ we may start when the corresponding state portion first comes under observation. For $F^*$, if a term greatly exceeds its cutoff, start when it first falls to at most twice the cutoff, since one sample cannot cross both twice the cutoff and the cutoff itself. For $F,G_2$ apply the same argument per output in dyadic size intervals of a block, with denominators within a factor $2\ell^2$. The current $p_i$ are at most $5d$ and the smallest normalized count cutoff is much larger than $[2d+1100]$. A uniform error suffices for the minimum over blocks. The total drop from this source throughout play is $o(u^{-30})$. For records of the first kind before activation, apply \ue{21a} per output from creation, again losing an $o(u^{-30})$ fraction of the initial size.

During marking use neighborhoods in the \emph{unused} vertices for low base degrees into large cliques, still using the full clique size as denominator. Used vertices occupy less than a fraction $u^{-100}$ of each surviving large clique. The low-degree count of \us{1} persists by deleting used vertices from the target at the end of a dyadic interval and applying (a), with low threshold $|Q|/(5[k])$. From the last unused neighborhood at or above threshold, charge designations by \ue{21a} and the remaining losses by exceptional rounds. This preserves the clique bound in \ue{17}. For earlier roster members and $E$ start with the unused neighborhood at entry to marking or at separation. Every request at a neighbor triggers priority. The margins in the absolute degree bounds with exponents $S+g+285-k$ and $S+276$ absorb \ue{21a}, so these bounds too hold for unused neighbors. Block tests for low base degrees may still use all active vertices.

\head{Total exceptional rounds}
Replies for low ordinary scores without records towards a fixed target number at most $\Os(g+3)$ per level. A live position is protected against direct use for a low cross-side reserve score. After a reservation lapses, a vertex used for such a low score without already being taken by marked-vertex priority must have had ordinary $F<1/32$ towards that block in this level. Otherwise it would have reverted to an ordinary row at the lapse or level start. There are at most $\Os(g+3)$ such vertices per block. Vertices using records of the second kind are on the initial roster and total fewer than $2L$. Count marked priorities by \ue{21}. By \us{8}, summing over intended heights, personal state rows account for at most $[d+w+5]$ priorities for $G_2$ and additional eligibility. Other priorities and misses were counted earlier. This proves the bound $[e+20]$ on exceptional rounds in a level up to the stopping point.

\head{Counting events}
Let $W_B$ be the set of vertices actually deleted from $B$ in exceptional rounds this level, including standby, temporary and frozen vertices. Keep the count at full retirement. For a crossing trace the triggering score back within the level to the last time it was at least $a_w$. Newly activated and restored rows start above that threshold. Rows carried over without registration are above it at entry by the large drop of $a_w$. Throughout a low interval, requests damaging the relevant positions trigger priority. Allow two extra vertices for a crossing.

Put
\begin{equation}\label{u-eq:22}
J'=[q'+R_0-210000].
\end{equation}
At an event for an ordinary row with or without records or for $A^1$, at least $[r-20]$ labels each occur at least $J'$ times in $W_B$. Indeed a label losing fewer occurrences drops in its contribution before averaging in $F$ by at most
\[
 o(u^{-10})+(2+J')[m+1]\ell^2/(B_0-2)=o(u^{-10}),
\]
using $q'=K_w$ for the ordinary row without records. For $F^*$ the corresponding physical loss is at most $2(2+J')/D(q')$. Truncation cannot lower the score, so use the current shortest length throughout. Each other term can drop by at most one, proving the claim by averaging.

At a $B^1$ event at least $[r-20]$ states each lose at least $J'$ compatible occurrences. The argument uses denominator $D(q_a)[l_a+900]$ and crossing error $2[10]$ in occurrences. For $B^2$ at least $[r-20]\Lambda_a$ compatible pairs have labels occurring at least $D(q)u^{-10000}$ times each in $W_B$. Use the single-label exponent $q$ for physical damage and average on the scale $R\Lambda_a$. Taking $q'$ smaller than $q+l_a$ only weakens the required total.

In a fixed block and class use the exclusive assignment of \us{8} on the triggering rows. In each lower bound we may replace $[r-20]$ by $[r-22]$ and use only exclusive elements. Internal repetitions in $B^2$ are bounded by the difference between the single-row size bound and the number of exclusive elements obtained. A deleted vertex carries at most $[10]$ incoming labels per alphabet. For $B^1$ apply property 5 to the exclusive states and incoming occurrences in $W_B$. There are at most $100\ell([10]|W_B|+NR)$ compatible pairs, where $N$ is the number of events in this block and class. The term in $NR$ is absorbed using \ue{22}. Thus in every class
\[
 N[r-25][q'+R_0-210000]\le[12]|W_B|.
\]
Since $\sum_B|W_B|\le2[e+20]$, the total in each class is at most $[e-q'-R_0+211000]$. This excludes the stopping value \ue{21}. For simultaneous crossings use only damage before registration, including the error \ue{21a} for designations already made in the same adjustment.

\head{Two length bounds}
For a mark with block exponent $b$ at the time of reservation we have
\begin{equation}\label{u-eq:22a}
q',\,\kappa\ge\min\{2w,\ b-5d-\delta\}-1000.
\end{equation}
This is immediate for ordinary rows with or without records, and follows from \ue{19f} for $B^2$. For $B^1$ the exponent $b_0$ at activation satisfies $b_0\ge b$, and $a\le w$. After adding $l_a$ the cap and the first inner term of \ue{19c} are at least $4d$ and $b-5d$, respectively. The second inner term after adding $l_a$ is at least
\[
 (b+3d-k-a)/2-2 .
\]
For $k>2d+\delta$ such a row is used only in a block small for the batch, hence $b\le11d-k+\delta+500$. This gives \ue{22a}. For $k\le2d+\delta$ use $b\le9d+\delta+242$ and $a\le2d$. The argument includes $a=w$.

Within a block subdivide each class by $b$ at the event. Up to the last event of this subclass the block counter gives
\[
 |W_B|\le2+[b+1+R_0-K_w-\delta-950000].
\]
Combining with the level estimate bounds the number of marks in the subclass by $[3d-w-600000]$. For the $2w$ alternative of \ue{22a} use $e-2w\le3d-w$. Otherwise use $b-K_w-\delta-(b-5d-\delta)=3d-w$. The additive two is absorbed by the damage required for one event. Summing polynomially many classes, each block has fewer than
\begin{equation}\label{u-eq:22b}
[3d-w-500000]
\end{equation}
marks per level.

\subsection{Space for copies, existence of designations and completion}

\head{Space for copies}
One mark uses a single input and a common copy for all newly designated vertices. Each $A^1$ or $B^1$ row uses at most $[t_i]D(q)$ vertices. There have been fewer than $[d]$ marks by type 1 vertices. Use $t_i^0\le2d$ and cap $3d+w$ for $A^1$, and $t_i^0=d+a\le d+w$ and cap $4d$ for $B^1$. Their total occupancy in a current block is at most $[6d+w+R_0-180000]$.

A single $B^2$ input uses $[d+v_0+10000]D(q)$ vertices. If $q>3d$ then $q\le b-5d$ and we can multiply by all at most $[2d]$ marks. For $q=3d$ first count inputs with reservations still live. The blocks $C$ where the corresponding designations were made are still in the current opposite level-$w$ group. There are at most $[w-d]$ of them. Split by height $v_0$ at designation. By \ue{22b} each of these blocks has at most $[3d-v_0-500000]$ such marks. The leading exponent is therefore
\[
 (d+v_0)+3d+(w-d)+(3d-v_0)=6d+w .
\]
Only live reservations enter this calculation.

After a reservation lapses, a vertex already marked towards the current block needs no $B^2$ record there. For an unmarked vertex that does not revert to an ordinary row, keep only the label records involved in its own rows. Such vertices have had $F<1/32$ towards this block in the level and number fewer than $[4d+5]$. Each needs only $2R\Lambda_a$ single-label records per intended height. The total fits since
\[
 4d+q+l_a\le b .
\]
For $q=3d$ use $l_a\le w-d$, and otherwise $q\le b-5d$. Cancelling a record merely cancels protection. Its active vertices remain active, so these $B^2$ cancellations do not add to the pool.

All these occupancies total $o(\beta/u^{100})$. Together with records awaiting activation, all past designations and the other requirements below, they force retention of fewer than a fraction $u^{-60}$ of any selection. When a selection would cross a truncation threshold, first truncate or cancel according to the proposed size. The actual selection does not reduce any copy that must be kept. Release standby and temporary vertices only in the previously specified batches. Cancellation under \ue{19d} immediately ends compulsory retention of active positions. Until the next cleanup, standby positions are bounded with the factor two from the previous cleanup.

\head{Availability of candidates}
First use \ue{20}. For ordinary rows with or without a record there are at least $[r-12]$ labels each with at least $[\kappa+R_0-201000]$ available positions. A label below this count contributes less than $u^{-30}/R$ to the average. For $B^1$ there are as many personal states each with at least this many available occurrences multiplied by $[10]$, giving the desired number of distinct positions. For $B^2$ remove unassigned output pairs and average by state. At least $[r-12]$ states each have at least $\Lambda_w u^{-15}$ distinct exclusive compatible outputs, each with at least $[q+R_0-201000]$ available positions. Each vertex counts at most $[10]$ times, giving enough positions. In these arguments we may start with $[r-10]$ in place of $[r-12]$ before removing unassigned elements, by \ul{online}.

For type 1 choose an input eligible at the successive creations of records of the first kind. For type 2 require the mean of $z_\gamma$ over the new $D_i(\alpha)$ for $B^2$ to be at least $1/2$ in each block of the relevant side. By \ue{16} and the intersection bound at creation, these tests exclude only $O(T^4u^{-1}R)$ inputs. For a $B$-row also discard fewer than $[r-1]$ states by tracing eligibility back as in Section~\ref{sec:change}. In fact the counts of usable inputs obtained above from \ue{20} are all $\Omega(a_w R)$. For $B^2$ first keep the states contributing at least $a_w/10$ before averaging over states. Since $T^4u^{-1}=o(a_w)$, enough inputs remain. Fix one.

Suppose $x$ has type 1. For $A^1$ in each target at least $[t_i]/3$ outputs have half a record each. By property 3 of Section~\ref{sec:label-est} all but fewer than $[t_i-r+12]$ vertices have adequate initial $A^1$ scores. For $B^1$ at least $[t_i]/3$ outputs in the corresponding $D_i(\alpha)$ have the same property. By the color estimate in property 4 at least a tenth of the colors each have $[t_i-d]/10$ such outputs. For one such color apply property 5 to each output and at least half its single-label record. Apart from a fraction at most $2u^{-6}$ of states, every state gets the required number of compatible vertices on at least half the listed outputs. This follows by summing the failed output-state pairs and dividing by half the number of listed outputs. Each remaining state therefore has at least
\[
 D(q_a)\Lambda_a/80
\]
compatible occurrences, well above the cutoff for $B^1$. Property 3 again gives adequate initial scores except for at most $[t_i-r+12]$ vertices. Summing over intended heights and $[w-d]$ blocks excludes fewer than $[2w+10000]$. For the ordinary-row exception on blocks large for the batch, the low-score count of Section~\ref{sec:scores} excludes at most a further
\[
 [g+\min(k-2d,w-d)+5]\le[P_{k,w}+5]
\]
vertices. In this case $x$ uses the second kind of record with $\kappa=P_{k,w}$. For other type 1 designations $\kappa\ge K_w\ge2w$.

If $x$ has type 2 and uses an ordinary row, the new $D_i(\alpha)$ has at least a third of its outputs with $z_\gamma\ge1/4$ in each block. Property 4 gives sufficient initial scores after excluding fewer than $[2w+10000]$ vertices in total over blocks and intended heights. Here $\kappa=K_w$. If $x$ uses a $B$-row, the final estimate of Section~\ref{sec:change} excludes at most $2[\lambda+30000]$ vertices for each intended height. All others have enough compatible pairs with $z_\gamma\ge1/2$ in each block. Here $\kappa\ge3d-1$ for $B^1$ and $\kappa\ge3d+l_w$ for $B^2$, so $\kappa\ge\lambda-1$.

For all these designations the initial $G_2$ scores of the new personal state rows and additional eligibility tests exclude at most a further $[d+w+10]$ vertices. This fits since $d+w\le3d$. Finally discard all marked vertices, including those just registered. At least $[\kappa+R_0-202000]$ candidates remain, as required for sparse designation. The $o(u^{-30})$ loss of \ue{21a} in initial scores is absorbed by the constant margins. For $G_2$ and additional eligibility we make explicit how to test for the effect of the designation itself.

\head{Testing before designation}
The new reserve rows of $y$ point towards the side of $x$, so the present selection on the other side does not touch the new records. But the $G_2$ and eligibility tests on personal state rows concern the side of $y$. Before selecting, enlarge the exceptional sets for activation to the labels whose value \emph{before truncation at one} is below $3/2$. For each block at this instant the enlarged set is still within the exceptional set of property 1, since $c\ge4$ and the unused fraction tends to one. Apply \ue{L} and property 3 with this larger set, without increasing the exclusion bounds. For the initial $G_2$ test score outputs outside this set as one and inside it as zero. Property 2 and the low-score count still apply. By sparse designation every output outside the enlarged set still has $z_\gamma=1$ after this sample. Thus the selected vertices meet the activation requirements. Treat later designations in the same adjustment by the usual tracing argument. The same test works for ordinary initial scores on blocks large for a batch.

\head{Preservation of reservations}
Suppose a reservation is made at height $v'$. A request at a position triggers marked-vertex priority. Low cross-side reserve scores give no direct damage. In the exceptional case of ordinary rows activated by type 1, replies across all blocks large for that batch number at most $O(T[g+\min(k-2d,v'-d)+5])$ after designation. Only reservations with $\kappa=P_{k,v'}$ can be affected, and the count is $o(u^{-100})$ times the designated size. Other marked priorities total fewer than $[2d]$. Ordinary pool replies and the fallback below do not touch others' live reservations.

All remaining forced uses count in $D_B$ for the block containing the positions. The total per level is at most $[2w+10]$, enough if $\kappa\ge2v'-1000$. Otherwise use \ue{22a} with block exponent $b$ at designation. The loss per level is also at most
\[
 2+[b+1+R_0-5d-\delta-900000].
\]
This too is $o([\kappa+630000]/T)$. Thus at least nine tenths of the original positions remain in every live reservation.

\head{When the auxiliary row is needed}
At a one-sided exit suppose a vertex uses a $B^1$ row towards a block or obtained a reservation there from such a row. If the corresponding length exponent is below $P(w)-2$, the vertex has an $A^1$ row towards this block which has never registered a shortfall. To prove this, let $b_0$ be the block exponent at activation and $v'\ge w$ the height at which the $B^1$ length is used, taking $v'=w$ for an unmarked pair. By \ue{19e} and $K_{v'}\ge P(w)$ the only possibility is
\[
 w>3d/2,\qquad q_{v'}+l_{v'}<w+3d/2-2 .
\]
In \ue{19c} the first inner term plus $l_{v'}$ is at least $3d+l_{v'}\ge w+3d/2-1$, so the second inner term must be responsible. Hence
\[
 b_0<k+v'+2w,\qquad k+w\ge4d,\qquad b_0\le k+2d+2w ,
\]
using $b_0\ge6d+v'$ for the middle inequality. The original $A^1$ length exponent is at least
\[
 \min\{5d,b_0+k-6d,\lfloor(b_0-2d+k)/2\rfloor\}
 \ge b_0-2d-w-1 .
\]
Capping at $3d+w$ preserves this lower bound. A shortfall at height $w'\ge w$, with block exponent $b'\le b_0$ then, would imply by \ue{22} and the block counter
\[
 [q_A+R_0-210000]\le 2+[b'+1+R_0-2d-w'-\delta-950000],
\]
a contradiction. Cancellation on restoration is possible only if the pair was never marked and now uses an ordinary row, outside the case under consideration. No auxiliary row is needed for $B^2$ since $3d+l_{v'}\ge P(w)-1$.

\head{Fallbacks and order of induction}
In the middle stage use \ue{17} directly on a miss. In the final stage, for a request in $E$ take an unused base neighbor in any large clique. Within the common level-$g$ group use \ue{17} during deferral. During marking, if the requested vertex's side still has a block, take an unused base neighbor in any large clique there. Use the relative clique degree or completeness inside the current parent and the absolute bound after separation. If only the opposite side has blocks, an old roster member uses a frozen position. A vertex of type 1 or 2 uses its live reservation in a block if marked towards it, and its current row otherwise. The score is then at least $a_w/2$ and recorded standby and temporary vertices are allowed. Apart from the requested vertex's own frozen positions and live reservations, take only unused vertices. This leaves the other reservations intact.

Stop throughout at the first possible failure. First account for the completed reply in all counters and priorities. Cancel all arrangements for any fully retired block. When new designations are due, use only records already established and sets used thus far. Exclude \ue{21} with the old counts before bounding occupancy and candidate numbers with the new events included. Follow the same order for a crossing after a selection. A selection or freezing costs $o(a_w)$ in low scores and records still required are retained. Each registration ends a test for a vertex-block pair, so the adjustment terminates. Include all designations already made by \ue{21a}. This proves the estimates by simultaneous induction. When both sides reach $d$, cancel freezing, records and marks. All vertices still held separately are in the two surviving parents. Moving them to the pool does not decrease the net mass.

\section{Continuing the descent on two sides}\label{u:10}
Sections~\ref{u:10}--\ref{u:12} treat the exit in which both sides reach $d$. The two parents have least common group of height $g>2d$. Their two level-$(g-1)$ ancestors are the sides. By \us{9} the set $E$ of survivors outside these sides has size less than $L$.

Move the active vertices of all small cliques to the pool. The advance charge ensures that this does not decrease net mass. Loose vertices in a side but outside its current parent are \emph{old} vertices of that side. Those inside the parent, both clique vertices and loose vertices, are \emph{ordinary}. The old vertices and $E$ together number fewer than $2L$, since all positions released at the end were ordinary. Each active clique has at least $[S+280+d+1]$ vertices and $V-|\pool|\ge[S+298+2d]$. An ordinary vertex has degree at least $|Q|/(100[k])$ into any clique $Q$ on its side not containing it, with $k$ its actual height. Use completeness for loose vertices of the same leaf, with $k=0$. By Section~\ref{sec:split-degrees} each old vertex has at least $[S+276]$ neighbors in each clique on its side, and
\begin{equation}\label{u-eq:8}
d_Q(x)\ge[S+g+285-k]\qquad(x\in E).
\end{equation}

\head{Fixed positions for external vertices}
Put $P_E=[g+D+R_0+275]$. Give each vertex in $E$ this many private positions in each active clique. Group by height $k\ge g$ to the clique and use \ue{8} and \ue{A}, since
\[
 P_E L/[k]+(P_E+1)\ell=o([S+g+285-k]/T).
\]
Keep the lists for each clique separately. Cancel a clique's lists on full retirement unless it is held back as described below. We call all vertices other than $E$ \emph{internal}. They are in the common level-$g$ group.

\head{Further levels}
For $v$ descending from $d-1$ to zero, take as units the nonempty active level-$v$ groups in the two current level-$(v+1)$ parents, so $j\le2u$. As a parent shrinks, ordinary loose vertices separated from it become old. When the full pool $\pool$ has fewer than $12L$ vertices, make an ordinary retirement if $j\ge3$ and otherwise end the level. Always retire cliques of size below
\[
 M_v=[S+270+v]
\]
first. Whenever a retirement would empty one side, hold back one clique $A$ there and retire the rest. Charge as if all had retired. Call this the left side and go immediately to \us{11}. The retained clique has at least $M_v-2$ vertices, since earlier thresholds were larger and a round deletes only two.

While the pool is large, first deal with requests at $E$ or its surviving positions by deleting the corresponding pair. For a clique request next use an internal neighbor from the initial pool of this level, listing only old vertices at the first level. Next use an ordinary neighbor outside the clique in the same parent whose degree into the clique is low at $|Q|/(4[k])$. Otherwise try the internal pool and on a miss use an active clique on the same side.

There are at most $2[v+1]$ cliques per level, bounding nonempty retirements. Priorities and misses total $\Os(T+v+1)$ rounds. Trace an ordinary low degree from clique size $s$. Then $s/([k]\ell^{50})$ dominates the exceptional count of this and all later levels since $k\le v+1\le d$ and $S_0=T+D$. Thus the remaining degree fraction is at least $1/([k]\ell^{50})$. Newly separated old vertices at the end of that level have at least $[S+268]$ neighbors in each clique on their side and thereafter get initial-roster priority. The original old vertices lose only $\Os(T+d)$ neighbors in total.

For the lists of $E$, ordinary pool use deletes a clique vertex only if requested, and a request at a live position was already handled by the first rule. Between retirements while replies are due, at least $12L$ vertices are in the pool, more than $J_g$ even after removing $E$. There are at most $J_g$ misses per such interval and $\Os(2d)$ low-degree rounds in total. Initial-roster replies delete only the requested clique vertex from the cliques. Hence each surviving owner's list loses $\Os(g+d)=o(P_E)$ positions throughout. Rounds where $E$ preempts the initial roster number fewer than $L$ and are included in the ordinary degree losses above.

Put $X=V-|\pool|+12L$. Early retirements in a level cost at most $2[v+1]M_v$ vertices. If the initial net mass is at least $c_0[S+2v+2]$, then \ue{B} gives
\[
 \frac X{\Phi(j)}\ge(c_0/4)[S+2v]-O([S+271+2v])-\Os(T+v+1).
\]
Start with $c_0=[298]$ and divide by $100$ per level. Thus $X/\Phi(j)\ge[S+295+2v]$ throughout the level. If no clique is held back, at height zero assign each internal loose vertex to the clique on its side, retain a list of choice for each member of $E$, and apply the cleanup rule below.

Otherwise put $w=v+1$ at the moment of holding back $A$. Write $V_R$ for the right active size and $j$ for the number of remaining right units. The actual pool $\pool$ excludes $A$. The bound charging full retirement gives
\begin{equation}\label{u-eq:9}
V_R-|\pool|-|A|\ge\Phi(j)[S+294+2v].
\end{equation}
Write $Y$ for the left ordinary loose vertices and $H_0,R_*$ for the left and right old vertices. The old vertices number at most $17L$ in total and have degree at least $[S+266]$ into each clique on their side. The count follows from the small pool at the level start and the two-sided entry bound for the first level. New retirees lie within the current parents.

\head{Cleanup with one or two cliques}\label{sec:cleanup}
Suppose one or two cliques have sizes $\gg L$, fewer than $12L$ internal loose vertices have degree $\gg L$ in their designated cliques, and each member of $E$ has a private list of length $\gg J_g\ell$ in a designated clique. First reduce the internal loose count below $J_g$. Handle $E$ and its positions first, then try the internal loose set. On a miss, an internal loose vertex uses its designated clique and a clique request is answered internally in that clique. There are fewer than $J_g+1$ misses. Thus $O(L)$ clique vertices are lost overall and only $O(J_g)$ positions per surviving owner's list. Apply \ul{fixed} with threshold $2J_g$.

\section{Play with a retained left clique}\label{u:11}
Fix the two level-$w$ parents at the time $A$ was held back, where $1\le w\le d$. The division into ordinary and old vertices now stays fixed. On the right descend from $v=w-1$ to zero, using the nonempty active level-$v$ groups as both units and targets. The first level continues from \ue{9}. Every later level starts with at most two units of the preceding level, so there are at most $2u$ targets and $2[v+1]$ cliques per level. Put
\begin{equation}\label{u-eq:10}
\begin{gathered}
 r=w+v,\qquad p=w+2v,\\
 p\le3d,\quad p\le D+2v,\quad p-r=v,\quad p+v\le4d .
 \end{gathered}
\end{equation}
We maintain a small-set condition into each right clique, then test whether we can add all of $A$ into each target. The tests have different target sizes and demands.

\head{Admission to individual cliques}
At the time of retention, admit $R_*,E$ into each right clique $Q$ and try adding $Y$ one by one. Test sets of sources with both of the following restrictions, at most $J_g$ from $Y\cup R_*$ and at most $L$ from $E$. The baseline demands per vertex, rounded down, are
\begin{equation}\label{u-eq:11}
\begin{aligned}
 b_Y(Q)&=\min\{[3d+R_0+255],\,|Q|/(1000J_g)\},\\
 b_R(Q)&=\min\{[D+w+R_0+255],\,|Q|/(1000J_g)\},\\
 b_E(Q)&=\min\{[3d+R_0+255],\,|Q|/(1000L)\}.
 \end{aligned}
\end{equation}
The heights from $R_*$ to the clique satisfy $k>w$. Use \ue{A} by height, noting $D+w+g-k\le T+D$. For $E$ use the surviving lists from \us{10} and $3d\le g+D$. For the tested subsets we can check $4(T+1)$ times the demands separately and then combine.

The historical bound \ue{C} works with both thresholds at once. In a clique size interval, when the union of the recorded sets first reaches either threshold, each count is at most twice its own threshold. By \ue{11} the total neighborhood size is at most $8/1000$ of the last clique size, whereas the class reaching its threshold covers almost all the clique by (a). The union and intersection arguments, forbidden set and safe deletion rules apply as before.

Let $Y_0$ be the intersection of the admitted subsets of $Y$ and put $Z=(Y\setminus Y_0)\cup H_0$. Each right clique rejects fewer than $J_g$ vertices. Thus
\begin{equation}\label{u-eq:12}
|Z|\le17L+2[w]J_g,\qquad d_A(z)\ge[S+266]\quad(z\in Z).
\end{equation}
For ordinary vertices the degree follows from $|A|\ge M_{w-1}-2$ and the relative bound. Now cancel the right-hand fixed lists of $E$, keeping just the per-clique conditions for $Y_0,R_*,E$. Retain the fixed lists of $E$ in $A$. Number levels from $i=0$. At each round recompute the baselines for current sizes, multiply by $2^{-i}$, round down and deduct the cumulative reductions of this level.

\head{Adjustments and trials}
Retire early any clique below $M_v$ and any entire target below $[S+261+2v]$. If the pool has fewer than $12L$ vertices, make an ordinary retirement for $j\ge3$. Otherwise change level, or finish at zero. When a reply is due and $|A|\le C_*=[S+240]$, test the small-set condition into every target with threshold $2J_g$ and demands
\begin{equation}\label{u-eq:13}
[p+R_0+210]\quad(A,Y_0,E),\qquad [r+R_0+210]\quad(R_*).
\end{equation}
If all tests pass, go to \us{12}. On failure record a minimal violation for one target and keep the per-clique conditions. We show below that $Z$ is empty at a trial and every violation minimal by inclusion contains a vertex of $A$.

\begin{enumerate}
\item On a right clique request first use an ordinary right neighbor outside this clique whose degree into it is low at $|Q|/(4[k])$. If this rule is used, reduce each demand in each clique by two. Next use the tight-set rule, then $E,R_*$ or a right ordinary vertex in the initial pool of the level. The right ordinary roster is empty on the first level.
\item For a request at a member of $E$ or its position in $A$, delete the corresponding pair. On other requests in $A$ first use a neighbor in $Y$ of low degree at $|A|/(4[w])$, then a vertex in $Z$. If a trial failed and the request in $A$ is still unanswered, pair within $A$ so as to delete a vertex of the violation.
\item Otherwise try the pool. On a miss a source under the per-clique conditions takes a safe neighbor in a right clique, a member of $Z$ uses $A$, and an ordinary right loose vertex takes a right clique neighbor, reducing each demand by one in all cliques. For a right clique request delete safely within the clique, avoiding the recomputed forbidden set. For a left clique request pair inside it, using first a free vertex not meeting $Y\cup H_0$, then any free vertex, and finally a position from a least-charged list of $E$. Here a free vertex is outside the retained lists. A request in $Z$ also takes a free neighbor if possible. If none exists, use a position and charge the loss.
\end{enumerate}

\head{Right degrees and mass}
Each clique gives $O(J_w\ell)$ low-degree priorities. Between retirements there are at most $2J_w$ misses initiated by ordinary right loose vertices, by looking just at those vertices. The deductions in a level are therefore $\Os(w+v+1)$. Every baseline is at least $[d+v+R_0+250]$ by $|Q|\ge M_v-2$, $g\le T$ and $v<w\le d$. Since $2^{T+1}<u$, the remaining demand exceeds $1/(2u)$ of the current baseline. Halving at the next level suffices for the reset.

There are fewer than $J_g+L$ tight-set replies per clique and size interval. Including initial rosters, old-vertex priorities and misses with a large pool, exceptional rounds that can damage right neighborhoods number $\Os(T+v+1)$ per level. By $S-w\ge T+R_0$ and tracing low degrees, ordinary right vertices keep a relative degree at least $1/([k]\ell^{53})$. Once on an initial roster they suffer only exceptional losses even when their degrees are high. The vertices in $R_*$ lose $\Os(T+w)$ neighbors in total and retain at least $[S+265]$. For $E$ the per-clique small-set condition now suffices.

Early retirements cost at most $2[v+1]M_v+2[S+262+2v]$ vertices per level. We leave $A$ out of both sides of the mass calculation. Replies inside $A$ cannot decrease the right net mass. By \ue{9} and the level calculation of \us{10},
\begin{equation}\label{u-eq:14}
(V_R-|\pool|+12L)/\Phi(j)\ge[S+291+2v].
\end{equation}

\head{Left degrees and trials}
There are at most $2L$ misses initiated by $Z$, by considering only $Z$. For the second vertex in a fallback within $A$, while $Y\cup H_0$ has at least $L$ vertices there are at most $L$ requests without a neighbor even in this set alone. Afterwards a forced hit on its neighborhood exhausts the free vertices outside that neighborhood. Before the next such hit some left loose vertex or member of $E$ must leave. The resulting damage to left degrees is $O(L)$.

We must keep requests in $Z$ from concentrating on the lists of $E$. On retaining $A$, thin those lists as in \ul{fixed}, leaving each vertex of $Z$ at least a third of its initial neighbors free. Require these neighbors only for replies to requests in $Z$, keeping all base edges in the low-degree priorities. The loss bounds below for $Z$ apply to these fixed free neighborhoods as well, since requests at neighbors still trigger priority. Thus $Z$ can always take a free neighbor.

Assume for the moment that $|E|<J_g/2$ at previous trials. By \ue{10} the target size is much larger than $2J_g[p+R_0+210]$. Any set of at least $2J_g$ sources includes $J_g$ internal sources, so \ue{C} applies. Each target only shrinks within a level, giving fewer than $2J_g$ replies deleting a member of a violation per target and level. There are at most $2u$ targets per level, giving $\Os(g+1)$ such rounds in all, restarting the target count at level changes.

For $Z$ a request at a neighbor triggers priority. Using \ue{12} and the violation and fallback counts, damage is $\Os(T)+\Os(g+w)$. Thus $Z$ must be empty before $|A|$ reaches $C_*$. In $A$ a least-charge reply exhausts free vertices and requires a release before the next such charge. Internal deletions on failed trials do not add free vertices. Each list therefore has $O(\ell)$ ordinary charges, besides $\Os(g+1)$ failed-trial replies. Every remaining member of $E$ has at least $P_E/10$ positions in $A$. At a trial
\[
 |E|\le10C_*/P_E\le[T-g-34]<J_g/2,
\]
using $T\le4d<2g$. There were no violation replies before the first trial. This proves the assumed bound by induction.

For the preexisting sources $Y_0,R_*,E$ in \ue{13}, with at most $J_g$ internal sources, sum the conditions over all cliques of a target. For each class if any clique uses the first term of \ue{11}, it already pays ten times the demand after reduction since $p\le3d$ and $r\le D+w$. Otherwise the total per vertex is at least the target size divided by $4000uL$, sufficient by $p\le D+2v$. With more internal sources apply (a), using $|E|<J_g/2$. Thus mixed sets of preexisting sources pass, and every minimal violation contains a vertex of $A$.

For vertices of $Y_0$ remaining low, requests at neighbors trigger the left low-degree priority. Other damage is at most
\[
 \Os(g+1)+O(L+J_w\ell)=o([S+240-w]/\ell^{54}).
\]
After $|A|$ crosses the trial threshold, requests there use only priority or violation replies, so $|A|\ge C_*/2$. All internal left loose vertices still have at least $[T+10]$ neighbors in $A$.

\head{Reaching zero before transfer}
With one right clique use the cleanup in Section~\ref{sec:cleanup}, assigning $E$ to $A$. With two right cliques write $a\le w$ for their mutual height. In \ul{5} take $I_0=Y_0$, $I=I_0\cup Z$, let $F$ be the ordinary right loose vertices together with $R_*$ and make $E$ the additional owners in $A$. The entire pool is smaller than $12L$. Remaining per-clique demands of $I_0$ are much larger than $1000J_a$. Degrees from $Z$ to $A$ are still at least $[S+264]$.

If an ordinary right loose vertex has the same height $k\ge a$ to both cliques, take at least $[S+a-k+265]$ neighbors in each at the end of level $a-1$. If the nearer height is $k<a$, take $[S+265]$ in the nearer and $[S+k-a+265]$ in the farther at the end of level $k-1$. Indeed the two cliques already occupy both units and the vertex is in the pool. For $k=0$ use the entire nearer clique and the relative degree into the farther at the end of level zero. These bounds follow from $M_v$ and the relative degrees. The vertex then has initial-roster priority. Subtracting $\Os(T+v+1)$ exceptional losses per subsequent level still leaves at least $[T+a+R_0+263]$ in a strong direction and $[T+R_0+263]$ in a weaker direction, whose height is $a$. For $R_*$ both directions are strong. The mutual degrees of the cliques are at least $M_0/([a]\ell^{53})$.

Before applying \ul{5} reduce $I\cup F$ below $J_g$. Keep only the conditions from $I_0$ into both right cliques with threshold $J_g$ and demand $2000J_a$. Use tight-set replies in right forbidden sets and pair members of $E$ with their positions on requests at either. Otherwise try $I\cup F$. On a miss a right clique vertex uses a safe internal reply, a vertex of $I$ uses $A$, a vertex of $F$ takes a safe position in a strong direction, and a left clique vertex is paired within $A$. Each forbidden set has size at most $2000J_aJ_g$, below the strong degree. There are at most $J_g$ misses and $O(L)$ rounds altogether. The mutual right degrees, degrees from $I$ to $A$ and from $F$ to both right cliques lose $O(L)$ each. Lists of surviving members of $E$ are damaged only on misses and retain $P_E/20$ positions. All hypotheses of \ul{5} hold.

\section{Assignment after a successful trial}\label{u:12}
Put $A$ into the pool. Let $O=A\cup Y_0\cup E\cup R_*$ and let $U$ be the remaining pool vertices, all ordinary right vertices. Fix this level's targets and retain only \ue{13}. Retire entire targets below $[S+256+2v]$ into $U$ and cancel their conditions. Let $G_r$ be the level-$r$ group containing the right parent, where $r=w+v<g$. First reach the simultaneous inequalities
\begin{equation}\label{u-eq:15}
|\pool|<4J_g,\qquad |\pool\cap G_r|<J_r.
\end{equation}

\head{Reaching both thresholds}
For a target request first use an ordinary right neighbor whose degree into this target is low at $|B|/[w+4]$. It may be in the target. Reduce each demand by two in all targets on using this rule. Next use the tight-set rule and then give priority to $R_*$. Otherwise try the pool. On a miss a source takes a safe position and a nonsource pool vertex takes a target neighbor, reducing all demands by one in the latter case. For an active vertex delete the request safely, then avoid the recomputed forbidden set in this target. Only on failure take a forced neighbor and deduct one.

There are $O(J_w\ell)$ low-degree rounds per target. The union of its historical forbidden sets has size at most $2J_g[p+R_0+210]=o(|B|)$, so there are at most $J_w$ failures to avoid it by \us{1}. Between retirements there are at most $2J_w$ fallbacks for nonsource pool vertices. Since there are at most $2u$ targets the total deduction is $O(uJ_w\ell)=o([r+R_0+210])$. There are fewer than $2J_g$ tight-set replies per target. Between retirements, while the pool has at least $4J_g$ vertices, at least $J_g$ internal vertices remain after excluding $E$. Otherwise, before \ue{15}, the pool has at least $J_r$ vertices in $G_r$, and requests from outside $G_r$ can only come from the rest of the pool. Count misses in these two intervals separately. Including $R_*$ priorities and rounds involving $E$, this gives $\Os(T+1)$ exceptional rounds.

Early retirements total at most $2[S+257+2v]$ vertices and adding $A$ costs only $C_*$. Thus by \ue{14} net mass remains at least $[S+289+2v]$. The initial block-degree bounds for ordinary right vertices follow by adding the individual clique bounds, with completeness in their own clique. Since $S-w\ge T+R_0$, these losses are $o(|B|/[w+4])$, leaving $d_B(x)\ge|B|/[w+5]$ by tracing back. For $R_*$ start with any constituent clique. Requests at neighbors trigger priority and at least $[S+263]$ neighbors remain. Thus the replies exist, active mass stays positive and \ue{15} is reached.

\head{Assigning lists}
In each target give each member of $O$ a list of $[p+R_0+180]$ positions. For $A,Y_0,E$ use the remaining demands of \ue{13} up to $2J_g$ sources and then expansion by $|E|<J_g/2$ and (a). The total fits by $p+g\le S_0+2v$ and \ue{15}. For $R_*$ use \ue{A} by actual height $k>w$. For $k>r$ use at most $4J_g\le4L$ sources. Otherwise they are in $G_r$ and number fewer than $J_r$. The respective inequalities are
\[
 p+T-r=T+v\le S_0,\qquad p+r-w=p+v\le4d\le S_0 .
\]
Check $2(T+1)$ times each demand by class before combining. The second threshold in \ue{15} is what allows these lists for sources previously protected only at demand $[r+R_0+210]$.

\head{Reduction to one or two targets}
Use $U$ as an inner pool. Let $j$ count the current targets and put $X=V_R-|O|-|U|+6L$. First retire targets smaller than $[S+250+2v]$ into the inner pool. Whenever $|U|<J_w$, use ordinary retirement by \ue{B} until one or two targets remain. Since $|O|\le4L$, we have $V_R\le X$ before such a retirement. Cancel the lists of retired targets.

For a target request first use an ordinary right neighbor of low degree at $|B|/[w+6]$. Then pair owners with their positions on requests at either. Otherwise try the inner pool and on a miss take an active target neighbor. Each list loses only $O(uJ_w\ell)$ positions while its owner remains, retaining more than half. Early retirements total at most $2[S+251+2v]$, and low-degree rounds and misses total $O(uJ_w\ell)$. Initially $j\le2u$, so $X/\Phi(j)\ge[S+285+2v]$ before these costs and at least $[S+279+2v]$ afterwards. In tracing degrees at most $4L$ owners take positions. Together with the exceptions above this is much smaller than $[S+250+2v-w-6]$. Thus ordinary right vertices still have at least $|B|/[w+7]$ neighbors.

Make the fewer than $J_w$ remaining inner pool vertices owners as well. In each target give all old and new owners $[w+2v+10000]$ positions each. Use existing lists for old owners. For new owners individual degree alone pays twice the demand of all new owners since
\[
 S_0+2v-w-(w+2v)-w=S_0-3w>0 .
\]
Check twice the demands separately and combine. We now have active subsets of one or two distinct level-$v$ groups in a common level-$w$ group, $v<w$, with $2w+2v\le4d\le S_0$ and each size at least $[S+250+2v]$. Apply \ul{4} with $h=v$ to complete the two-sided case.

\section{Lists with overlapping positions}\label{u:13}
The \emph{multiplicity} of a list system is the largest number of lists containing one position. Each list has distinct entries. Positions remain private unless a multiplicity is allowed explicitly. This section extends \ul{4}, changing both the size inequalities and the permitted multiplicity.

\subsection{Controlling losses on overlapping lists}

Each owner may have several lists in distinct targets. Cancellation is by entire target only. Suppose the multiplicity is at most $m_*$ and list lengths are at least $P_*$ up to the first possible failure. Assume initial lengths at most $P^*$ with $P^*/P_*=O(1)$. We can first trim to equal lengths and use half or a smaller fixed fraction as lower bound. We take $P_*\gg(m_*+1)\ell$.

On a request at a position to which the list rule applies, choose among its owners one that has suffered the most damage from such requests. Count this damage $c_x$ over all lists of owner $x$. No surviving owner loses more than $2m_*\ell$ positions in this way. Indeed the potential
$\sum_x\exp(c_x/(2m_*))$ on surviving owners does not increase. Removing a largest term among those concerned pays for the increases in at most $m_*-1$ other terms. Departures for other reasons only help.

On a request at an owner, choose uniformly from the legal positions of one specified list of that owner. There will always be at least $P_*/2$ legal choices. For a set $W'$ specified at some time, we can bound its subsequent losses to these replies by
\begin{equation}\label{u-eq:23}
O(m_*|W'|/P_*+\ell).
\end{equation}
Impose this simultaneously for all surviving lists and all current neighborhoods of internal vertices in each target, starting at every time. Indeed, with $q_i$ the conditional probability of a hit given the preceding history, $\sum_i q_i\le2m_*|W'|/P_*$ on every path, as each requested owner takes a position only once. For hit indicator $X_i$,
\[
 \EE(\exp X_i\mid\text{past})\le\exp((\mathrm e-1)q_i).
\]
Iterating conditional expectation for the exponential of $\sum_i(X_i-(\mathrm e-1)q_i)$ bounds the probability that $\sum_i X_i>(\mathrm e-1)\sum_i q_i+30\ell$ by $n^{-30}$. Condition on the history at the starting time and then sum over times and sets. For any fixed adversary strategy we may stop counting at the first possible failure. By backward induction in a finite game, if the responder had no winning strategy, the adversary would have one. Positive probability of success against any fixed such strategy thus suffices. We may use this argument separately in a phase which ends at a known winning position.

\head{Multiplicity in \ul{1} and \ul{2}}\label{sec:multi-transfer}
In the first case of \ul{1} and in \ul{2}, for $d\le w\le2d$ and $h=d$ allow the original lists to have multiplicity up to $[w+h+5]$, each original owner using a single specified clique. New owners in \ul{1} still have private positions.

\begin{proof}
Use the preceding rules for original owners. Since $P=[w+h+3000]$, we have $[w+h+5]\ell=o(P)$. The low-degree neighborhoods, forbidden sets and reserved neighbors to avoid on an owner request are $o(P)$ as before. The same bounds hold on the number of requests preempted by tight-set and low-degree rules. At the end of the first phase of \ul{1}, first assign each remaining vertex of $A$ a disjoint list of $10p$ positions in each clique by the remaining $20p$ condition. Color the right positions independently and uniformly with two colors. We can keep at least $4p$ positions of the first color in each new list and $P/4$ of the second in each original list. The two classes are then disjoint. There is no exceptional clique with original owners present. If no original owners remain this change is unnecessary.

In both lemmas, when safe free vertices run out in a clique with original lists and we need a safe position of an original list, choose uniformly from the union of all such legal positions in that clique. Divide play by clique size $z\le |Q|<2z$. While original owners remain $2z\ge P/8$. At such a choice the positions outside the original lists other than the request must be in low-degree neighborhoods, reserved sets or new lists. Their total is $O(bm\lambda+br[w]p+lp)=o(P)$, with $m=J_h$ and $r=\lceil\ell^3\rceil$ as in \us{2}. Thus at least $z/2$ choices are legal. After the choice safe free vertices are exhausted. Before another choice there must be a release or a change in low-degree or reservation status.

At interval start the clique has at most $16zm_*/P$ original owners. New list releases and other changes total $O(bm+br[w]+l+b)$. For a fixed original list, the sum of conditional hit probabilities in this interval is at most
\[
 O\left((zm_*/P+bm+br[w]+l+b+1)\min(1,P/z)\right).
\]
By the exponential moment argument of \ue{23}, summed over intervals, the loss is $O(\ell(m_*+bm+br[w]+l+b+\ell))=o(P)$. This includes choices after exhaustion of safe free vertices in \ul{1}. New lists are untouched. Once a clique has no original owners, start counting by the previous new-owner rules.

The original lower bounds on remaining lengths follow. For the mass calculation replace $V\ge P|O|$ by $V\ge P|O|/m_*$ and keep $V\ge P$ whenever an owner remains, using $P/8$ in the later phase of \ul{1}. In \ul{2} this gives $V-|O|\ge(1-o(1))V$, still much larger than $M$ while an original owner remains. The clique of the last departing owner still meets the original size requirement. All other priorities, low-degree protections and surplus exits are unchanged.
\end{proof}

The same proof applies for every $1\le h<w$ with these lengths and multiplicity bound. It uses $m=J_h\le l=J_w$, $m\lambda+lp=o(P)$, $[w+h+5]\ell=o(P)$ and the low-degree counts. In \ul{1} with empty left clique the original owners need not belong to the level-$w$ group.

\subsection{Two extensions of the repartitioning lemma}
\begin{lemma}\label{u-lem:6}
In \ul{4} assume also that the base degree of each internal vertex into its own set is at least the size of that set divided by $[h+8]$. Replace the size inequality by
\begin{equation}\label{u-eq:24}
2w+h\le S_0,\qquad w+2h\le S_0 .
\end{equation}
With private lists require also $w+3h\le S_0$. When $d\le w\le2d$ and $h=d$, we may allow multiplicity $[w+h-20]$ and omit $w+3h\le S_0$.
\end{lemma}
\begin{proof}
For $h\le4$ use the clique conclusions of \us{1}. Otherwise repartition as in \us{6}, using $h$ in place of $w$ for degrees within the same group. Multiplicity does not affect repartitioning for any individual list. Use $m_*=[w+h]$ with overlap and $m_*=1$ otherwise. In the batch retirement phase trim every list to $p_0=[w+h+9900]$ and apply the list rules above. Priority rounds other than list replies and misses cost $O([h]J_w\ell)=o(p_0)$ in all. The list rules add $O(m_*\ell+\ell)=o(p_0)$ damage, so half of each list remains in each batch. Before ordinary retirement $|O|\le2m_*V/p_0$, so the cumulative factor in \us{6} is still $1-o(1)$.

When an internal vertex becomes low let the batch size be $t$, with $k=h$ for the same group and $k=w$ for the other. At crossing the neighborhood has size at most $t/[k+12]+2$, counting equality as low. By \ue{23} replies to owner requests cost at most $O(m_*t/([k+12]p_0)+\ell)$ neighbors. Other damage is $O([h]J_w\ell)=o(t/[w+12])$ by the first inequality of \ue{24} and $t\ge[S+180]-2$. Thus the surviving batches give relative degree $1/[k+13]$.

At stopping, give each inner pool vertex $[w+h+9800]$ positions per batch. For private lists, use individual degrees and $w+3h\le S_0$ for up to $J_h$ sources of the same group. For the other group at actual height $j$, use \ue{A} up to $J_j$ sources and (a) beyond this, since $J_w[w+h+9800]\ll[S+180]$. Check double demands before combining with old private lists. With overlap choose separately for each vertex since $\beta/[w+13]\gg[w+h+9800]$ for batch size $\beta$. The initial multiplicity is at most $[w+h-20]$, and each further assignment adds $O(J_w+bJ_h)$, keeping the total below $[w+h]$.

If one batch or two in the same group remain, combine them into a right set $R$ with no left set. Otherwise make the smaller batch the left set $L'$ and the other one $R$. Denote the initial sets by $L_0,R'_0$. When $L'$ exists retain its largest clique $A$, of initial size at least $|L_0|/b$. Otherwise set $A=\varnothing$. Denote all owners by $O$. Keep one list per owner on the right, trimming to the clique with the most of its positions, with at least $[w+h+9700]$ left.

Move entire right cliques below $M=[w+h+4500]$ into the pool $U$ whenever they occur, costing at most $bM$ vertices. Put
\[
 \delta=|R|-|L'|-|U|-|O|,\qquad H_0=[S_0+20000].
\]
Initially use $(L'\setminus A)\cup U$ as the pool. At $\delta\ge H_0$ switch permanently to $L'\cup U$. With no left set switch immediately. Stop when the pool has fewer than $J_w$ vertices after adjustments.

On a request in $R$, first use an internal neighbor whose base degree into $R$ is low at $|R|/[k+15]$, taking $k=h$ for $R\cup U$ and $k=w$ for $L'$. Then handle owners and list positions. Otherwise try the pool and on a miss take any base neighbor in $R$. Low degrees and misses give $O((b+\ell)J_w)$ rounds. Including list-rule damage, each surviving list still has $[w+h+9600]$ positions, so its clique cannot retire. Owner pairs and pool replies do not decrease $\delta$. Before the switch a request in $A$ answered from the pool increases it by two. The initial value is at least $-|O_{\rm in}|-2bM$, so before the switch $A$ loses at most
\[
 O\bigl(H_0+m_*|L_0|/[w+h+9800]+bM+(b+\ell)J_w\bigr)=o(|A_{\rm in}|),
\]
using the former lists in the left batch for the second term. Thus $|R|\ge |A|+\delta\gg H_0$ before the switch and $|R|\ge\delta\ge H_0/2$ afterwards. With no left set use $|O_{\rm in}|\le m_*|R'_0|/[w+h+9800]$.

The base degrees of internal vertices into $R$ stay above $|R|/[k+17]$. Indeed, from a low crossing at size $t$, allow two vertices at the crossing and a jump of at most $bM$ from clique retirements. Apply \ue{23} to the neighborhood after crossing. The total loss is at most
\[
 O\left((b+\ell)J_w+bM+\frac{m_* t}{[k+15][w+h+9600]}\right)
      =o(t/[k+15])
\]
by the first inequality of \ue{24} and $t\ge H_0/2$. This also justifies the fallback.

Finally, repeatedly remove from $R$ a vertex having degree below $4\lambda$ into some right clique not containing it, using the level-$h$ layer and $\lambda=[w+10]$. Before a clique halves it causes fewer than $J_h$ removals since $M/2>8\lambda[h]$. No clique can therefore halve. Make the fewer than $J_w$ pool vertices and at most $bJ_h$ removed vertices owners. At least $H_0/3$ right vertices remain and the new owners have base degrees into them at least $|R|/[k+18]$ after these losses. As in the first assignment in this proof give each $[w+h+7000]$ positions. With private lists use $w+3h\le S_0$ for small same-group sets and \ue{A} or density for the rest, keeping the old lists by their slack. With overlap choose individually. Trim each list to $2P$ positions in one right clique. The total multiplicity with overlap remains below $[w+h+5]$. Apply \ul{2} if $A$ remains and the empty-left case of \ul{1} otherwise, using the overlapping versions where appropriate.
\end{proof}

\begin{lemma}[A smaller height for the last transfer]\label{u-lem:smallheight}
Take the setting of \ul{4} with
\[
 h=d=2\rho,\quad 2d\le w\le S_0/2,\quad |U_i|\ge[S+270+2h].
\]
Keep its group and internal degree assumptions, using $h$ in place of $w$ for degrees into one's own set. Replace the size inequality by $2w\le S_0$ and $w+2h\le S_0$. Require $[w+2h+200000]$ private positions per owner in each set. Then the position is winning.
\end{lemma}

\head{Additional loose vertices on the left}
We first note a supplement to \ul{2}. There may also be a set $I$ of fewer than $l$ loose vertices with at least $[w+h+10000]$ neighbors each in $A$. Require $|A|\le M$ also before the third exit test, which tests nonanchors. In the proof excluding a small $A$, that test is needed only for $|A|\le L_i/C^3\le M$. On a request in $A$ deal with anchors as in \us{2}, then if still unanswered use a neighbor in $I$ first. For a request in $I$ take a nonanchor neighbor. In voluntary internal choices of nonanchors first avoid the neighborhood of $I$. On a failed trial a nonanchor violator must still be removed. An ordinary forced hit on the neighborhood of $I$ exhausts the nonanchors outside it. Before the next such hit a member of $I$ must leave or the anchor status must change. Thus there are $O(l+br[w])$ hits. Including anchor operations, failed trials and departures from $I$, half of each neighborhood remains. The extra rounds and costs are covered by $O(C^2l)$ in \us{4}. On a transfer to the right $I$ is necessarily empty since the required neighborhood exceeds $M$. The surplus exit can include $I$ directly. With no right clique and a small pool assign triples to the residual pool and to $I$, using the demand-twelve condition for the former and checking demand six greedily for the latter before combining.

\begin{proof}[Proof of \ul{smallheight}]
\emph{Batches and initial selection.}
Partition each set into batches as in \us{6}. With $k=h$ for the same group and $k=w$ for the other group each internal vertex still has $|B|/[k+10]$ base neighbors in each batch. Check also the cliques $Q$ of size at least $[S+100]$ in the batches. Move to the owners every internal vertex in the same level-$h$ group with base degree less than $|Q|/(20[h])$ into such a clique, including vertices set aside in the partition. The low-degree count of \us{1} gives at most $O(b[h]J_h)=\Os(2h)$ vertices. Here and in subsequent individual clique tests use base edges, so (a) applies.

In each batch give each of these vertices $p_0=[w+h+100000]$ positions, allowing overlap freely. Indeed each batch has size at least $[S+h+268]$ by \us{6}, and $S_0\ge2w$. The removals are negligible compared with these degrees and the original list lengths. Trim original lists to $p_0$ per batch. The total multiplicity is below $[\max(w,2h)+5]$, using $h<w$. Put vertices set aside that have not become owners into the inner pool.

\emph{Damage by batch.}
Retire batches as in \us{6}, dividing the count into intervals $z\le j<2z$. In each batch reset $R_B$ at the start of an interval and count only actual deletions there in low-degree rounds or misses. Besides ordinary retirement, move the whole batch to the inner pool and cancel its lists if
\[
 |B|<[S+180]\quad\text{or}\quad R_B>|B|/[w+30].
\]
On a batch request first use an internal neighbor whose base degree into it is low at $|B|/[k+13]$, or a same-group internal neighbor low into the requested clique $Q$ at $|Q|/[h+13]$, checking the latter only when $|Q|\ge[S+100]$. Next apply the overlapping list rules. Otherwise try the inner pool, and on a miss take an internal neighbor in a surviving batch. Internal vertices include the inner pool.

Each interval has $O(bzJ_w\ell)$ low-degree rounds and misses. List losses including those from multiplicity total $\Os(w+h+5)=o(p_0)$. For internal degrees trace back to the last time at threshold. If the batch then had size $t$, total exceptional loss over the intervals is only $O(\ell(2+t/[w+30]))=o(t/[k+13])$. Replies to owner requests give another $o(t/[k+13])$ by \ue{23}. For individual cliques use the full exceptional count $\Os(w+h)=o([S+100-h-13])$ and again \ue{23} for owner requests. This preserves relative degree bounds with denominators $[k+14]$ and $[h+14]$ respectively.

As in \us{6} put $X=V-|U|-|O|+2J_w$, with inner pool $U$ and owners $O$. Nonordinary losses divided by $\Phi(j)$ in an interval are
\[
 O([S+180]/z)+\Os(2w+30)/z .
\]
We have $2w\le S_0$, initially at most $2[h]$ batches, and $|O|\le2[\max(w,2h)+5]V/p_0$ before ordinary retirement. The product estimate of \us{6} gives $X/\Phi(j)\ge[S+230]$. Thus we reach one or two batches and fewer than $J_w$ inner pool vertices.

\emph{Keeping the small right cliques for now.}
For two batches of different groups make the smaller the left batch $L'$ and the larger the right set $R$, retaining the largest clique $A$ of $L'$. Otherwise combine the batches into $R$ with no left batch. Owners keep only one right list, with $[w+h+90000]$ positions in the clique containing the largest part of the list. The inner pool vertices $U$ remain internal. Use
\[
 \delta=|R|-|L'|-|U|-|O|,\qquad H_0=[S_0+500000]
\]
to decide the pool switch. Start with $(L'\setminus A)\cup U$. At $\delta\ge H_0$ or with no left batch switch permanently to $L'\cup U$. Stop with fewer than $J_w$ vertices in the pool after testing for a switch. Do not retire any right clique early in this phase.

On a right request first use an internal neighbor whose base degree into $R$ is low at $|R|/[k+16]$. Before switching, on a request in $A$ first use an internal neighbor in that group low into $A$ at $|A|/[h+16]$. After handling owners and positions try the pool, then on a miss take an internal neighbor in $R$. Priorities other than list replies and misses total $O(J_w\ell)$, and half of each list remains. Ordinary pool replies cannot decrease $\delta$ and increase it by two for a request in $A$ before the switch. Owner pairs cannot decrease it either. With a left batch, initially $\delta\ge-|O_{\rm in}|-J_w$ and $|O_{\rm in}|\le2[\max(w,2h)+5]|L'_{\rm in}|/p_0$. Before the switch $A$ loses at most
\[
 O(H_0+J_w\ell+2[\max(w,2h)+5]|L'_{\rm in}|/p_0)=o(|A_{\rm in}|).
\]
Hence $|R|\ge|A|+\delta\gg H_0$ before switching and $|R|\ge H_0/2$ afterwards. Without a left batch use the initial right size and the same owner count bound. By \ue{23} and $2w\le S_0$, internal degrees into $R$ remain above $|R|/[k+17]$. If there was no switch, each remaining internal vertex in the left group has $|A|/[h+17]$ neighbors in $A$ by the individual clique check in the batch phase and the present low-degree priority. On a continuous low interval only $O(J_w\ell)$ losses need be charged.

\emph{The two outcomes.}
Without a switch use $a=w$ and let the remaining pool vertices of the left group be $I$. Their degrees into $A$ are much larger than $[w+h+10000]$. After a switch use $a=\max\{w-h+1,h+1\}$. Only the right set, owners and pool remain. In either case $h<a\le w$, and in the second case all right cliques are in one level-$a$ group.

First remove the right cliques with fewer than $[a+h+4500]$ vertices. Then repeatedly remove right vertices with degree below $4[a+10]$ in the level-$h$ layer into some other surviving right clique. Before halving, each clique causes fewer than $J_h$ removals, so no clique halves. Make the removed vertices and the pool outside $I$ new owners, at most $[a+h+4502]$ in all. Each new owner has at least $[a+h+400000]$ base neighbors in the remaining right set. For vertices of the right group use $S_0-h\ge w+h$. Other vertices need this bound only after the switch, when $S_0-w\ge\max(w,2h)=a+h-1$. The losses to the old lists are also negligible.

Give each new owner in turn $[a+h+9000]$ right positions, avoiding positions already used $[a+h+2]$ times by new owners. There are fewer than $[a+h+14000]$ such positions. Trim to $[a+h+8000]$ positions in a clique containing the largest part of each list. Trim the old lists to the same length. The old multiplicity is at most $1+O(b[h]J_h)<[2h+2]$, keeping total multiplicity below $[a+h+5]$. With $A$ use \ul{2} and the supplement for $I$ above. Without $A$ use \ul{1} with empty left clique. In both applications take the height parameter of those lemmas to be $a$.
\end{proof}

\section{Several cliques and a transfer between two sides}\label{u:14}
\subsection{Many cliques in a single group}

\begin{lemma}\label{u-lem:H1}
Let $h=d$, $m=J_h$, $1\le a\le[h+4]$, and put
\[
 D=[2h+20000],\qquad P=a[2h+40000].
\]
At most $a$ nonempty cliques and a pool lie in a single level-$h$ group. Call their vertices internal. Additional owners, possibly outside the group, each have $P$ private positions in one clique. Each clique starts with size at least $aD$. Each internal vertex has at least $2a[h+300]$ neighbors in the level-$h$ layer in each clique not containing it. If the total active clique size minus the pool size and the number of owners is at least $2a^2D$, the position is winning.
\end{lemma}
\begin{proof}
Write $U$ for the pool, $O$ for the owners, $j$ for the number of active cliques and $V$ for their total size. Use the level-$h$ layer for internal degrees into cliques not containing the vertex. For $j\ge3$ use retirement threshold $(j-1)D$, and for $j=2,1$ use $D/4,D/8$, respectively. Move any clique below threshold to $U$. Make no ordinary retirement while owners remain. When $O$ is empty and $|U|<m$, retire a smallest clique for $j\ge3$ and otherwise stop.

On a clique request first use an internal neighbor outside that clique with degree into it low at $\lambda_j=j[h+300]$. Next pair owners with positions, avoiding low-degree neighborhoods in the clique when the owner is requested. Otherwise try the pool. On a miss a pool vertex takes a neighbor in any clique in use, and a clique vertex is answered in its own clique. In the latter case the request is free and outside the low-degree neighborhoods. Take a second such free vertex first, then a position outside the low-degree neighborhoods from a least-charged list in this clique. If there are no lists take any other free vertex.

In a dyadic interval $s\le j<2s$ use the higher threshold $2s[h+300]$. Property (a) still bounds the number of low vertices per clique by fewer than $m$. The interval has $O(sm)$ low-degree replies, misses initiated in the pool and misses while the pool has at least $m$ vertices, counting the last two by intervals between retirements. The union of low-degree neighborhoods in any clique has size at most $2sm[h+300]=o(P)$, also negligible compared with the clique size.

For list charges split at entries and departures of low vertices for this clique and at changes in $j$. After a charge no safe free vertex remains. A release must occur before another charge in the same interval. Thus the least-charge rule costs $O(\ell)$ per list per interval. Including forced damage by low degrees and pool fallbacks, each list loses $O((am+m\ell+a)\ell)=o(P)$. A clique with a live owner therefore cannot retire.

For a continuous low interval, owner replies and voluntary internal choices avoid the low-degree neighborhoods. The only possible exception, a clique without lists in which the request is the sole safe free vertex, cannot occur since far more than one vertex lies outside those neighborhoods. A request at a neighbor triggers low-degree priority. From a crossing at $j_0$ cliques, all forced damage totals $O(j_0m)$, leaving degree at least $\lambda_{j_0}/2$. A vertex entering the pool on retirement already had the bounds towards the other cliques, and its former clique is no longer a target.

\emph{Checking the retirement thresholds.}
Put $X=V-|U|-|O|+2m$. Consider a time with $|U|<m$ after size adjustments, with $j_0$ cliques. For $j_0\ge3$, since $|O|\le2V/P$,
\[
 X\ge(1-2/P)j_0(j_0-1)D\ge j_0(j_0-1)D-o(D),
\]
using $a^2=o(P)$. If no such time has occurred use the initial bound. With owners gone an ordinary retirement preserves this form of the bound at the next clique count by \ue{B}. During the subsequent large-pool interval, owner pairs and pool replies cannot decrease $X$. For a drop from $j_1$ to $j\ge2$ by early retirements the total cost is at most
\[
 2D\sum_{q=j+1}^{j_1}(q-1)=(j_1(j_1-1)-j(j-1))D .
\]
Low degrees and misses cost another $O(am)=o(D)$. Restarting at the last such time gives $X\ge j(j-1)D-o(D)$ for $j\ge2$ throughout the large-pool interval. With $j\le2$ and a small pool, any further reply requires a surviving owner, so $V\ge P/2$ and we may restart as well. Going from two cliques to one costs only $D/2$. The last clique cannot fall below its required size.

At the end there are two cliques of size at least $D/4-2$ or one of size at least $D/8-2$. Designate any clique for each remaining pool vertex. The degrees are much larger than $1000m$, so \ul{fixed} applies.
\end{proof}

\subsection{Transfers with two kinds of left loose vertices}
For the rest of this section take $h=d$, $T=4d$, $S_0=5d$, $S=S_0+10^6$, and $S_0/2<w\le T-h$. Write $l=J_w$ and $m=J_h$. We use the batches of \us{6} and the multiplicity versions of \ul{1} and \ul{2} from \us{13}. As observed there, they extend to $w>2h$ since $m\le l$, $m[w+10]+l[h+100]\ll[w+h+3000]$, and the same holds for the multiplicity bound times $\ell$.

\head{A supplement to \ul{2}}\label{sec:two-left}
Allow fewer than $l$ left loose vertices in two sets $Z,I_0$. Their degrees into $A$ are at least $[w+h+11000]$ and $[w+11000]$, respectively. Each member of $I_0$ also has $[h+1000]$ private positions in each right clique. They may overlap the original owners' lists. Require initial length at least $10P$ for the original owners and keep all other assumptions.

Use independent two-coloring to separate the $I_0$ and original positions, losing only constant factors, and trim the $I_0$ lists to $[h+200]$. For the right reservations in \us{2} permanently exclude the positions initially kept for $I_0$ in each clique in use. Their number is at most $l[h+200]$, which leaves the eligible-label count valid. On suspending a clique cancel its $I_0$ positions. After the right low-degree priority, use the corresponding owner on a request at a live $I_0$ position. Replies to original owner requests and ordinary voluntary choices avoid these positions. Their only forced losses are from $O(bm)$ low-degree replies. In counting charges to original owners include releases of these lists as interval boundaries, adding $O(l)$ changes. The uniform-choice proof with multiplicity has just this extra term and $o(P)$ further excluded positions.

On a left clique request handle anchors first and then use left loose vertices. A loose vertex takes a nonanchor neighbor in $A$ on its request. Voluntary internal choices in $A$ avoid anchors and, unless required to remove a nonanchor violator, avoid the neighborhood of the left loose vertices first. A forced hit exhausts the nonanchors outside that neighborhood. Before the next one a loose vertex must leave or anchor status must change. These operations, failures of nonanchor tests and assignments give $O(b^2l+br[w])$ rounds altogether. A successful pool reply to a request in $A$ cannot add damage to a designated neighborhood since such a request would have used a loose vertex or the anchor rule.

Also require $|A|\le M$ in the third exit test of \us{4}, as it is needed only when $|A|\le L_i/C^3$. At the second and third tests the degree bound forces $Z$ to be empty. On success take $I_0\cup A$ as the sources in \ul{1}. Into each clique we have $[h+200]/2$ private positions for each member of $I_0$ and the $20p$ condition for $A$. Double the nonanchor test demands and anchor reservations in advance, so that combining still gives the $20p$ condition. This costs only $l$ more in mass. The proof of \ul{1} does not require this source set to be a clique. The surplus exit may keep all left loose vertices. With no right clique and a small pool use the left degrees to check demand six separately before combining. All extra costs fit the original bounds.

\subsection{A transfer with external owners}

\begin{lemma}\label{u-lem:H2}
In a level-$w$ group consider two sets $V_i$ on distinct sides, each in a different level-$h$ group. Each starts with at least $[S_0+2h+980000]$ vertices, and each internal vertex has base degree into its side's set at least the size of that set divided by $[h+8]$. Allow the following additional vertices.
\begin{enumerate}
\item At most $3L$ external owners $E$, each with $[w+2h+960000]$ private positions on each side. They may lie outside the level-$w$ group.
\item At most $l$ vertices $E_1$ in the group, of height greater than $2h$ to each side, each with at least $[w+2h+960000]$ base neighbors on each side.
\item At most $2l$ special vertices in the level-$w$ group, each assigned to a side at height $h<k\le w$ with at least $[S_0+h+960000]$ base neighbors there.
\end{enumerate}
Then the position is winning.
\end{lemma}
\begin{proof}
\emph{Partition and protection.}
Use \us{6} on each side with the internal base neighborhoods on that side, designated neighborhoods of special vertices, neighborhoods of $E_1$ on both sides and external lists as test sets. Each batch has at most $b_0=20d+1$ cliques. Set
\[
 \begin{array}{ll}
 B=[S_0+400000],&D_0=[S_0+700000],\\
 B_0=[S_0+510000],&M_0=[w+h+120000],\\
 A_0=[w+h+200000],&\lambda=[T+380000].
 \end{array}
\]
A clique is large at size at least $B$. Make additional special vertices of any internal vertices, including those set aside, whose base degree into some initial large clique on their side is below its size divided by $20[h]$. By (a) their number is $O(b_0[h]J_h)$, and they use only their own side. The resulting special set $D_s$ has at most $3l$ vertices. Put the remaining vertices set aside into the pool. Losses in all partition estimates are negligible.

Each special vertex fixes $[S_0+900000]$ base neighbors in one clique per batch on its side. Each external owner keeps $[w+h+900000]$ private positions in one clique per batch. Each $E_1$ vertex takes as many base neighbors per batch. Always choose a clique with the most positions and record the classes independently. Separate designated $E$ and $E_1$ positions by independent two-coloring, keeping at least a third in each list by the tail bounds and a union bound. From now on external owners include $E_1$, keeping $E,E_1$ distinct for counts. Only the $E$ lists are mutually private. The $E_1$ lists can overlap and a request at a position may be paired with any relevant owner. Fixed neighborhoods of special vertices may overlap and by their size are in large cliques. Initially each batch has at least $[S_0+h+970000]$ vertices. Its small cliques count in its size.

Until a transfer call the other vertices ordinary. Retired ordinary vertices keep their original sides. In all remaining large cliques maintain base degrees of ordinary vertices on that side at least the clique size divided by $[h+30]$, including vertices of the clique. Start with low threshold $|Q|/[h+12]$ and increase the denominator exponent by four at successive phase changes when needed. A crossing costs at most two vertices. Counting by size interval gives $O(m\ell)$ low-degree replies per clique. Each phase below gives at most $\Os(T+8)$ forced losses in tracing these degrees, much less than $B/[h+30]$. Each external list with surviving owner retains at least half its size after coloring, and each special neighborhood at least half its size. For the former we must separately bound the damage by $\Os(w+h+8)$. Stop the estimates at the first possible breach.

\emph{Reducing the batch count.}
Take the nonempty batches on both sides as units, with count $j$, total size $V$ and pool $U$. Retire a batch at $D_0$ unless it is the last batch on its side. In that case stop before retiring it and call that side the left side. The pool is small if $|U|<l$. With a small pool and $j\ge4$ retire a smallest batch among those leaving both sides nonempty. For $j\le3$ with a small pool start the waiting phase below. A batch retirement cancels all its lists.

With a large pool, on a batch request first use a same-side neighbor low into the requested large clique, then a special vertex assigned there, then service external owners and positions. A special request uses any surviving fixed neighbor of its own. Otherwise try the pool, and on a miss take a position in any large clique on the same side. A side with a batch above the stopping threshold has a large clique. Low degrees, special vertices and misses take $\Os(w+h+3)$ rounds in all. There are at most $3L$ departures from $E$. Its positions in the same clique are private and disjoint from those of $E_1$, whose entire class adds at most $l$ losses to an individual list. Requests touching a special neighborhood trigger priority. These counts give the stated protections.

Put $X=V-|U|+l$. Use denominator $\Phi(j-1)$ since at most one batch is ineligible for ordinary retirement when $j\ge4$, and the smallest eligible batch has size at most $V/(j-1)$. In a dyadic interval $z\le j<2z$, early retirement costs at most $4zD_0$, and all exceptional rounds together cost $\Os(T+8)$ even without normalization. The initial value divided by the largest denominator is at least $[S_0+970000]$. Hence
\begin{equation}\label{u-eq:H1}
X/\Phi(j-1)\ge[S_0+950000].
\end{equation}
If a last batch reaches $D_0$ first, skip the wait and choose the left clique directly.

\emph{Waiting with at most three batches.}
Make no further batch retirements. Wait until one side first decreases to $D_0$, and call it the left side. Keep the three priorities above. A pool request uses a large clique on the same side. For an unhandled clique request answer in its own clique. First take a safe free vertex, one outside external lists, current fixed special neighborhoods and current low-degree neighborhoods. If none exists take an external list position by the least-charge rule, and failing that any other vertex of the clique. When the request is the last vertex of its clique take a neighbor in a large clique on that side.

Split time at size interval changes of each clique, low roster changes and departures of special vertices. To bound the number of changes one may register low vertices at the fixed threshold for the upper end of each size interval, keeping them until its end. Constant factors in the threshold do not affect the tracing argument. Within one interval a voluntary choice of a list position or unsafe vertex exhausts safe free vertices. Before another such choice a list must be released. For overlapping $E_1$ positions once there are no $E$ lists in that clique, two forced choices in an interval require an intervening departure from $E_1$. The total such charges are $O(l+b_0m\ell)$. Use $E$ lists first while they exist, with per-list damage $O((l+b_0m\ell)\ell)$ by the least-charge rule. Other damage is bounded as before together with at most $l$ pool requests. The total forced unsafe choices are bounded by the number of intervals plus external departures, preserving special neighborhoods and low degrees. A singleton clique causes at most one extra loss. Sides stay fixed and two vertices leave each round, so the threshold is reached.

\emph{Choosing the left clique.}
The left active size lies between $D_0-2$ and $D_0$. No special vertices assigned there can remain. Retain a largest left clique $A$ and denote all other left ordinary vertices including pool vertices by $Y$. Let $U$ now be the right pool. Keep lists only in right batches. Call the right batches in use regular, with count $j$ and total size $V$. First merge any right batch below $B_0$ into $U$. This can occur only after waiting with at most three batches. By \ue{H1}, or by the right total of at least $D_0-2$ after waiting with a nonincreasing pool, we have
\begin{equation}\label{u-eq:H2}
\begin{aligned}
 |A|&\ge (D_0-2)/(3b_0),\qquad d_A(y)\ge|A|/[h+30]\quad(y\in Y),\\
 (V-|Y|-|U|+l)/\Phi(\max(1,j-1))&\ge[S_0+680000].
 \end{aligned}
\end{equation}
In the waiting case use $|Y|+|U|\le D_0-|A|+l+3B_0$ for the last bound. Henceforth the low threshold into $A$ is $|A|/[h+35]$.

\emph{Testing right cliques.}
Put every right clique below $M_0$ into $U$. The others, large or small, are targets. Try admitting $Y$ one by one into the small-set condition for each clique $Q$, with threshold $l$ and initial demand four times
\[
 p_Q=\begin{cases}
 \lfloor|Q|/[w+50000]\rfloor,&|Q|\ge B,\\
 [h+20000],&M_0\le|Q|<B .
 \end{cases}
\]
Call the vertices accepted by every clique $Y_0$ and put $Z=Y\setminus Y_0$. Fewer than $l$ are rejected per clique, so $|Z|=\Os(w+h+2)$. Thereafter let $p_Q$ decrease by this formula and use it as the baseline for $Y_0$. Cancel the condition at retirement at $M_0$. When a large clique becomes small, cancel the mixed condition below and start its small-clique forced-loss count at zero.

In a large clique $Q$, add the external owners and special vertices assigned there in its batch with unit demand, using only the fixed lists and neighborhoods for the batch. Restrict the size only of the $Y_0$ part. The other classes together have at most $3L+4l$ vertices. Their fixed neighborhoods pay triple their respective demands, using private positions for $E$ and individual degrees for $E_1$ and special vertices. For the external class one may first check six times the demands and combine. Check triple demands for the three classes separately and combine to get the joint condition. For between $l$ and $2l$ vertices of $Y_0$, (a) gives strict expansion and the total demand of the other classes is negligible compared with $B$. Thus the tight-set operations and safe deletions apply.

In each dyadic size interval for the clique the union of $Y_0$ vertices ever in a tight set has size less than $l$. When the union in \ue{C} first reaches this size, the other classes contribute at most $3L+4l$ and $Y_0$ at most $2l$ times the largest demand in the interval. The sum is less than half the final target size. A small clique still in use has the ordinary condition alone, with at most $l[h+20000]$ forbidden positions, far fewer than the length of an external list.

\emph{Regular and reserve batches.}
Remove a regular batch from the regular class on reaching $B_0$. When necessary keep it as a reserve batch, outside both the pool and the active mass. Its cliques are still targets and retire at $M_0$ as before. Every batch starts eligible to supply external lists. Loss of eligibility cancels all external lists for that batch. Keep special neighborhoods in every regular batch regardless of eligibility. They may be dropped when it becomes a reserve batch. Indeed while special vertices remain, every regular batch has at least $[S_0+900000]/2$ positions, so it cannot become a reserve batch by size.

Write $X_R=V-|Y|-|U|+l$, with $V$ the active clique total in regular batches. In a dyadic interval $z\le j<2z$, choose at the start
$c_z=\lceil z/\ell^2\rceil$ eligible batches to protect for this interval. They may include reserve batches from the previous interval. Move all other reserve batches into $U$ immediately. At $B_0$ a protected batch becomes a reserve batch. All others go directly to $U$. Keep the protected set fixed throughout the interval even if some lose eligibility. There are at most $c_z$ reserve batches. For $j\ge4$ and $|Y|+|U|<l$ retire a smallest unprotected regular batch as an ordinary retirement. Handle retirements in order and check for an interval change after each one. For $j\le3$ with a small pool take the outcome without transfer below.

\emph{Charging forced losses.}
Low-degree replies and misses initiated by $U$ below may consume positions by force. Charge each actual deletion to its clique. In a large clique deduct from $p_Q$ the cumulative number of forced losses while large. Other sources still have demand one. Subsets meeting $Y_0$ tolerate the deletion and the others are always covered by the fixed position counts. Deduct similarly in a small clique. As soon as a small clique has $[h+10000]$ forced losses in the current interval, move it to $U$ immediately. Its batch loses eligibility. Carry earlier small-clique deductions over at interval changes and separately count new ones. Unless retired the total is at most $O(\ell[h+10000])$. A clique with a live external list cannot fall to $M_0$, as verified below. Each batch has at most $b_0$ cliques. Complete the current count before changing intervals.

\emph{Testing the left clique.}
When $|A|\le A_0$, the set $Z$ is empty, as proved below. Test $A\cup Y_0$ into the union of all current right cliques, including reserve batches, with threshold $l$ and demand
\begin{equation}\label{u-eq:H3}
p_z=z^2[2h+220000].
\end{equation}
Do not include external owners or special vertices in this test. On success take the transfer outcome below. On failure choose an inclusion-minimal violation. The mass bound below gives total large-clique size at least $z^2[S_0+640000]$ on the right. Since at least $p_Q/2$ remains in each such clique, the sum of the per-clique conditions for $Y_0$ gives more than ten times this demand. Every violation chosen contains a vertex of $A$. The union of targets only shrinks in the interval, so \ue{C} gives fewer than $l$ replies deleting a violator per interval.

\emph{Replies with a large pool.}
Now the pool is $Y\cup U$. In this phase reply only while its size is at least $l$.
\begin{enumerate}
\item On a right clique request first use an ordinary right neighbor low into the clique, checking only large cliques. Charge both right clique deletions, when present, as forced losses. Next use the tight-set rule in this clique. Otherwise service external positions and fixed special neighborhoods, giving external owners priority. On a request at an external owner or special vertex take a position in a live fixed neighborhood. In a clique with the joint condition remove the source first and take a position outside the new forbidden set. In a small clique simply avoid the forbidden set. Drop all other demands of the departing vertex as well.
\item On a request in $A$ first use a neighbor in $Y$ low into $A$, then one in $Z$. If unanswered and \ue{H3} has been tested, delete a member of the violation in $A$ by an internal reply.
\item Otherwise try the pool. On a miss a member of $Y_0$ uses the safe source rule in any large regular clique, a member of $Z$ takes a position in $A$, and a member of $U$ takes a neighbor in a large regular clique, charging a forced loss. For a right clique request delete it safely and take a second vertex there outside the new forbidden set. Pair a request in $A$ internally, first avoiding all neighborhoods of $Y$.
\end{enumerate}
A safe internal choice in a right clique always exists since the forbidden set is negligible there. A reply from the pool can only release additional demands.

\emph{Checking losses.}
During an interval $O(z)$ batches of all types occur, giving $O(b_0z)$ cliques. Low-degree priority into large right cliques gives $O(b_0zm\ell)$ replies. Only clique or batch retirements replenish $U$. Between them there are at most $2m$ misses initiated in $U$ against $U$ alone. Total forced damage is $O(b_0zm\ell)$. Thus all deductions for a large clique are $\Os(2h+3)$, far below its smallest $p_Q$. The number of batches losing eligibility through small cliques per interval is at most $z/u^{9000}$. There are enough eligible batches initially, and at a change of interval $c_z-\lfloor z/u^{9000}\rfloor\ge c_{z/2}$. This supplies the next protected set and leaves at least one eligible batch.

All pool misses total $O(b_0zl)$ per interval. Each clique uses $O(l\ell)$ vertices of $Y_0$ in tight-set replies. Including low degrees into $A$, departures from $Z$, rounds for external owners and special vertices and violation replies for \ue{H3}, we have $\Os(T+8)$ rounds overall of the indicated kinds. A request at an external position removes the owner unless preempted by low degree, a tight set or a special vertex. In a large clique a different member of $E$ cannot answer by a tight set at that position because it can use only its own list there. All of $E_1$ adds at most $l$ rounds. A voluntary choice hitting another external list also requires a different class or overlap within $E_1$. Thus a fixed external list suffers only $\Os(w+h+8)$ actual damage. For special neighborhoods and low degrees into large cliques we can use the full count. Ordinary right degrees into large cliques stay above the fraction $1/[h+40]$.

In $A$, misses initiated in $Z$ number at most $2l$ by looking at $Z$ alone. Before \ue{H3} starts, while $|Y|\ge l$, requests in $A$ without a pool neighbor number at most $l$ by considering only $Y$. Thereafter a forced internal hit on the neighborhood of $Y$ exhausts all free vertices outside it. A vertex of $Y$ must leave before the next such hit, giving another $O(l)$ losses. Requests in neighborhoods of $Z$ trigger priority. Thus each surviving member of $Z$ loses only $\Os(w+h+4)$ from initial degree greater than $[T+680000]$ and $Z$ is empty by $A_0$. For a persistently low member of $Y_0$, requests at neighbors trigger low-degree priority first, so priority to $Z$ alone need no longer be counted. Once \ue{H3} starts there are at most $O(l\ell)$ further violation replies. Low-degree damage totals $O(l\ell+m\ell)$. Below $A_0$ the left clique loses vertices only to low degrees and violations. Hence throughout
\[
 |A|\ge A_0/2,\qquad d_A(y)\ge|A|/[h+38]\quad(y\in Y).
\]

\emph{Mass in regular batches.}
Ordinary pool replies and replies inside $A$ cannot decrease $X_R$. For each $z$ the costs outside ordinary retirement from size adjustments, clearing reserve batches and retiring small cliques for forced damage total $O(b_0zB_0)$. Even charging all exceptional rounds in the phase, other costs are $\Os(T+8)$. At ordinary retirement $V\le X_R$ and the maximum loss is $2X_R/(j-c_z)$. Use \ue{B} with denominator $\Phi(j-1)$. For $j\ge4$,
\[
 1-\frac{2}{j-c_z}\ge
 \left(1-\frac{2}{j-1}\right)\left(1-\frac{20}{j\ell^2}\right),
\]
since $c_z-1\le j/\ell^2$. The product of all extra factors is $1-o(1)$. Starting at \ue{H2} and dividing each interval's costs by its corresponding denominator gives
\begin{equation}\label{u-eq:H4}
X_R/\Phi(\max(1,j-1))\ge[S_0+660000].
\end{equation}
For $j=1$ include the first possible removal of the last batch in the costs. This rules out losing all regular batches. The small cliques in regular batches total at most $2zb_0B$, so the large-clique total is at least $z^2[S_0+640000]$. This verifies the claim used for \ue{H3}.

\emph{Outcome without transfer.}
When $j\le3$ and $|Y|+|U|<l$, there are at most four batches including the reserves. All remaining cliques have size at least $M_0$. Repeatedly remove right clique vertices of degree below $4[w+10]$ in the level-$h$ layer into another right clique. Before halving each clique causes fewer than $m$ removals, totalling $O(b_0m)$, so none halves. The removed vertices and residual $U$ have many more than $[w+h+50000]$ neighbors each in a largest right clique, since it has at least $[S_0+630000]$ vertices. Make them and the special vertices right owners. Give each $[w+h+40000]$ positions in an available clique with arbitrary overlap. External owners keep one original list in an eligible batch trimmed to the same length. Total multiplicity is at most $5l+O(b_0m)+1$. Each clique can still supply $[h+1000]$ private positions per member of $Y_0$ by the separate small-set condition, since the removals total $O(b_0m)$. The two classes $Z,Y_0$ have the required degrees into $A$. Apply the supplement in Section~\ref{sec:two-left}.

\emph{Outcome with transfer.}
If \ue{H3} succeeds, fix $z$ and all current right cliques, including the reserve batches. Make no more retirements of cliques or batches. Let $R$ be their union, still calling a clique large at size at least $B$. Assign the external owners to a common eligible batch using their fixed lists. Assign special vertices to a common regular batch using their original fixed neighbors. Combine $D=A\cup Y_0$ with $U$ into a pool. Keep only the condition from $D$ into $R$ with threshold $l$ and demand $\lfloor p_z/8\rfloor$, adding these external owners and special vertices with demand one and no size restriction on these two classes. Check triple demands separately and combine. Cancel all previous per-clique tests.

While the pool has at least $l$ vertices, retain low-degree priority into large cliques for ordinary right vertices only. Then use tight sets of the joint condition, external lists and special vertices and their fixed neighborhoods in order. Otherwise try the pool. On a miss a vertex of $D$ takes a safe position in $R$ and a vertex of $U$ takes a large-clique neighbor. On a request in $R$, delete it safely and take a right neighbor outside the new forbidden set, using a large-clique neighbor directly if necessary. For right vertices consumed by low-degree priority, misses initiated by $U$ or failure to avoid the forbidden set, deduct one per vertex from the demand of each member of $D$. The other classes rely on their lists and degrees.

Put $X=|R|-|D|-|U|$. At transfer, \ue{H4} and $|A|\le A_0$ give $X\ge z^2[S_0+640000]$. Up to a first possible drop below $z^2[S_0+630000]$, \ue{C} still bounds historical unions of joint tight sets and forbidden sets. The historical forbidden set has size at most $lp_z+3L+4l$, negligible compared with $|R|$. Within the right level-$h$ group there are at most $m$ failures to avoid it and $2m$ misses initiated by $U$. Low-degree priorities number $O(b_0zm\ell)$. The remaining demand for $D$ exceeds $p_z/10$. Misses against the full pool number fewer than $l+1$. Including tight-set replies by \ue{C} and owner departures gives $\Os(T+5)$ exceptional rounds, of which only $\Os(w+h+5)$ can damage an individual external list. Degree tracing and list preservation are as before. Thus the lower bound on $X$ cannot fail. When the pool is small each ordinary right vertex still has at least $|Q|/[h+50]$ base neighbors in each remaining large clique $Q$.

Put $a=10b_0z\le[h+4]$, an upper bound on the number of right cliques. To apply \ul{H1}, write
\[
 D_*=[2h+20000],\qquad P_*=a[2h+40000].
\]
Before changing the sets make separate preliminary assignments.
\begin{itemize}
\item There are fewer than $l$ remaining vertices of $D$. By Hall's theorem give each $\lfloor p_z/10\rfloor$ private positions in $R$. Trim to the clique holding the largest part of each list, retaining at least $p_z/(11a)\gg10P_*$. The private lists of $E$ in their designated cliques are also much longer than $10P_*$.
\item The special vertices can simultaneously get $10P_*$ private positions each in their designated cliques. For the original special vertices group by height $k>h$ and use \ue{A}. The exponent in $P_*l/[k]$ is at most $3h+w-h+40010\le S_0+40010$, and their fixed degrees are at least $[S_0+900000]/2$. The additional special vertices number $\Os(2h)$, so individual degrees suffice. Check $2(T+1)$ times each demand by class and combine.
\end{itemize}

Put all right cliques of size below $2aD_*$ and the remaining $U$ into a local pool. Each clique chosen above has size at least $10P_*$. Among all ordinary right vertices repeatedly remove those of degree below $2a[h+300]$ in the level-$h$ layer into a surviving clique not containing them. Set these aside as new owners. Each clique causes fewer than $m$ removals before halving, so there are at most $am$ removals and none halves. A largest clique before these changes has at least $z^2[S_0+630000]/a$ vertices. Each new owner still has at least $z[T+620000]$ base neighbors there, using completeness for a vertex from that clique. This suffices for demand $10P_*$ since $amP_*\ll z[T+620000]$. For $E_1$ split by height $k>2h$ to the designated clique and apply \ue{A} to obtain $10P_*$ private positions each, using $P_*l/[k]\le[w+h+40010]$. Even after losing $am$ positions the preliminary assignments support five times the final demands separately. Combine the five classes by Hall's theorem. At most $2a^2D_*+l$ vertices moved into the local pool, negligible together with all owners compared with the right total. Apply \ul{H1}.
\end{proof}

\subsection{Whole blocks in a high parent}
\begin{lemma}\label{u-lem:H3}
Let $S_0/2<w\le T-h$. In a level-$w$ group take distinct level-$h$ blocks and an inner pool $U$. Fewer than $2L$ external vertices $E$ lie outside the level-$w$ group. With $V$ the total active block size suppose
\[
 V-|U|-|E|\ge[S+2w+294],\quad |Q|\ge[S+w+h+278],
 \quad d_Q(x)\ge |Q|/[k_Q(x)+4]
\]
for every block $Q$ and every surviving $x$. Then the position is winning.
\end{lemma}
\begin{proof}
In each block of initial size $\beta_0$, give every member of $E$ a private list of $\lfloor\beta_0/[T+20]\rfloor$ positions by \ue{A} at the actual heights. Call vertices of the level-$w$ group internal. Descend from $v=w-1$ to $h$, using the nonempty level-$v$ groups in use as units, with $j\le2u$. Each block of current size $\beta$ has a counter $R_Q$, reset at every level, counting actual deletions there in low-degree rounds, initial inner roster replies and misses. At each adjustment retire the whole block to the inner pool and cancel its lists if
\[
 \beta<[S+v+h+272]\quad\text{or}\quad R_Q>\beta/[T+60].
\]
With fewer than $l$ vertices in the inner pool make an ordinary unit retirement for $j\ge3$, ending the level otherwise.

On a block request first use an internal neighbor low into this block at $\beta/[k_Q(x)+6]$. Next pair external owners and their positions. Then use an internal neighbor in the initial inner pool of the level, omitting this rule on the first level. Otherwise try the inner pool and on a miss take an internal neighbor in any block in use. There are at most $2[v+1-h]$ blocks per level. Count low degrees by height and size interval, and misses between retirements. With roster priorities this gives $\Os(w+v+1-h)$ rounds. Per level each list loses at most $2+\beta_0/[T+60]$ positions.

For a continuous low interval starting at size $t$, among other rounds only external owner pairs can damage the neighborhood. There are at most $2t/(\beta_0/[T+20]-2)$ such rounds, since at this time each external owner has half its original list in the block. By $\beta_0/[T+20]\gg[w+100]$ and the counters, every internal vertex keeps at least $\beta/[k_Q(x)+7]$ neighbors in each block in use. Once in the pool at a level end, a vertex has roster or earlier priority on requests at its neighbors. From block size $t$ then it retains at least $t/[k_Q(x)+8]$ neighbors.

Take $X=V-|U|-|E|+2L+l$. Pairing external owners does not decrease $X$. The losses in a level through early retirements by size and counters and through exceptional rounds total $O([S+2v+274])$ since
\[
 T+w+v-h\le S_0+2v
\]
by $w\le3h$ and $v\ge h$. Use \ue{B} for ordinary retirements, starting each level with at most $2u$ units. Dividing the net mass coefficient by $100$ per level suffices. Since $100^T<u$, the final net mass is at least $[S+2h+290]$.

The final one or two blocks each have size at least $[S_0+2h+10^6+272]$, and $|U|<l$. If there is one block or both lie in one level-$2h$ group, each pool vertex has degree into each block at least its size divided by $[w+7]$. Group by height and assign $[4h+250000]$ private positions per vertex. For outside sources use \ue{A} up to $J_k$ at height $k$, then (a). In the block's own group use individual degrees up to $m$ sources and then (a). The total demand is at most $l[4h+250000]\ll[S+2h]$. The external lists have enough slack to combine. Relative degrees for the remaining internal vertices use parameters $2h,h$. Apply \ul{smallheight} with local height $2h$, for which both inequalities are $4h\le S_0$.

Otherwise the least common group of the blocks has height $q>2h$. At the end of level $q-1$ their ancestors already occupied both units. Inner pool vertices outside these ancestors, at heights $k\ge q$ to the blocks, were already in the pool then. They retain at least
\[
 [S+q-1+h+100-k]\ge[w+2h+990000]
\]
neighbors in each block. Use them as $E_1$ in \ul{H2}, retaining the base neighborhoods separately. For a pool vertex inside one ancestor, if its height $k$ to the surviving block on that side exceeds $h$, it was in the pool by the end of level $k-1$. Its absolute degree on this side is at least $[S_0+h+990000]$. Make it a special vertex. For $k=h$ include it among the internal vertices on this side. Since there are fewer than $l$ such vertices the relative bound persists with denominator $[h+8]$. The original external lists have sufficient slack. These estimates use $2w\le S_0+h$. Now \ul{H2} applies.
\end{proof}

\section{A local matching condition between two cliques}\label{u:15}

Here is a separate endgame result. A cross edge is an edge between the two cliques. Absence of an empty $r$-by-$r$ cut means that every choice of $r$ vertices in each clique has a cross edge.

\begin{lemma}[Local matching]\label{u-lem:local}
Let $A,B$ be disjoint cliques and let $x_1,\ldots,x_k$ be the remaining vertices, $1\le k\le l$. Give each $x_i$ sets of neighbors $U_i\subset A$ and $V_i\subset B$, all these sets pairwise disjoint. Assume the following.
\begin{enumerate}
\item The cores $A'=A\setminus\bigcup_i U_i$ and $B'=B\setminus\bigcup_i V_i$ have at least $100l$ vertices each, and $A,B$ have no empty $l$-by-$l$ cut.
\item For each $i$, $|U_i|=|V_i|\ge2000(k+r)$. The two sets have no empty $r$-by-$r$ cut, where $r\ge1$. After arbitrary deletion of at most $100k$ vertices in total from them, there remains a cross matching covering the smaller set.
\end{enumerate}
Then the position is winning. Between the two cliques we need only the stated matching and cut assumptions.
\end{lemma}
\begin{proof}
\emph{Setting aside edges.}
We may set aside any disjoint cross edges if we can win on the remaining vertices with last vertex in $A\cup B$. On a request at an endpoint delete its edge. When only these edges and a singleton remain, a request at the singleton can be answered with the endpoint of any remaining edge on that side. Its other endpoint becomes the new singleton.

Call the remaining $x_i$ owners and each pair $U_i,V_i$ a row. Remove positions from a row only as specified. On a request at an owner or its position, delete the owner and one of its positions, including the request. Set aside a cross matching of the remaining row covering the smaller set. Call the leftover vertices loose. They still belong to the original cliques. The cores only shrink and never absorb loose vertices.

\emph{Rows and a few loose vertices.}
First suppose the cores are empty, at least one row remains, every row has equal lengths on the two sides, at most ten positions have previously been taken from each, and there are $m\le20k$ loose vertices. While there are at least two rows, handle requests in rows as above. On a loose request first take another loose vertex on the same side. Failing that, take a position in any current row on this side. With $t$ remaining owners the quantity
\[
 t+m+\sum_{i:\,x_i\ {\rm present}}\bigl||U_i|-|V_i|\bigr|
\]
does not increase. Using a position for a loose request changes a unit of loose count into at most one unit of imbalance. Removing a row creates at most its previous imbalance plus one loose vertex. Between successive row removals each side uses at most one position for loose requests, since afterwards that side has no loose vertex. Each row loses at most $2k$ more positions, so the required matching exists.

With one row left there are at most $21k$ loose vertices. On a request at a position use the owner, and on a request at the owner take any of its positions. Use a same-side position on a loose request. Within $21k+1$ rounds the owner departs. Restore the remaining loose vertices and positions to two cliques of sizes at least $1900(k+r)$ each. There is no empty $(r+21k)$-by-$(r+21k)$ cut, since removing loose vertices still leaves $r$ vertices per side in any such cut. Apply \ul{one}. The last vertex lies in the two cliques.

A second case has every row one longer on side $B$, at most five positions previously used per row, and any number of loose vertices, all on side $B$. With at least two loose vertices, pair loose requests internally among them. Removing a row creates zero or two loose vertices on side $B$. If all owners go first only an odd number of $B$ vertices and the edges set aside remain. If fewer than two loose vertices remain first, make the extra position of every row loose, returning to the first case. Both strategies satisfy the singleton requirement.

\emph{Playing on the two cores.}
Continue to handle requests at edges set aside, positions and owners by the preliminary rules. If all owners leave with both cores of size at least $20l$, restore the vertices to the two cliques and apply \ul{one}. We now consider play with owners present. Write $a,b'$ for the core sizes. A direction passes if the source core satisfies the unit-demand small-set condition into the target core with threshold $l$. Use tight sets and safe deletion as in \us{1}. Answer a loose request with a safe vertex in the core on its side. If no condition into this side is being maintained every vertex there is safe.

While neither direction passes, on a request in either core delete a member of a minimal violation for that direction inside the same core. By \ue{C} there are fewer than $2l$ such rounds in total. Suppose $A'\to B'$ passes first. While the reverse direction fails, handle a request in $B'$ as in the proof of \ul{one}, using a tight set in the forbidden set and otherwise deleting a reverse violator internally. Such requests total fewer than $2l$.

On a request in $A'$ first take a loose vertex of $A$, then an $A$ position from a row still of equal lengths. If neither is available and $b'-a\ge l$, there is an exit before replying. Indeed each set of more than $l$ sources covers all but fewer than $l$ vertices of $B'$, so we can set aside a matching covering $A'$. What remains is the second case above. Without this exit answer inside $A'$.

In this process each row lends at most one position and removing a row creates at most two loose vertices. Adjustments involving loose vertices and rows therefore take at most $5k$ rounds apart from internal $A'$ pairings. The loss in $B'$ is at most $8l+2k$. Internal $A'$ pairings occur only when $a>b'-l$. If there are none, $A'$ suffers only tight-set, violation and adjustment losses in the preceding phases. Otherwise start from the last such pairing and subtract the remaining losses of those types. Both cores thus have size at least $70l$ until both directions pass.

Relabel the sides at that point so $a\le b'$. Before each round check the following exits.
\begin{enumerate}
\item If $0\le b'-a\le10k$, a matching covers $A'$. A Hall violation of size greater than $l$ would leave fewer than $l$ vertices outside its target neighborhood, more than the size of its source complement, contradicting the reverse condition. Set aside the matching, make the extra vertices in $B'$ loose, and make any extra position on either side of each row loose. There are at most $13k$ loose vertices. Use the first case.
\item If $b'-a>10k$, every row has one extra position in $B$ and no loose vertex lies in $A$, again set aside a matching covering $A'$ and use the second case.
\end{enumerate}

Otherwise keep both directions valid. For a forbidden request, say in $B'$, take a perfect matching of the union $X$ of forward tight sets onto its neighborhood and delete the requested vertex and its partner. Every forward tight set is matched onto its neighborhood, preserving the forward condition. For any reverse tight set $Y$, this matching sends $Y\cap N(X)$ injectively into $X\cap N(Y)$, and a reverse perfect matching gives the opposite injection. The two intersections thus have equal size. If the deleted vertex of $A'$ lies in $N(Y)$ then the requested vertex lies in $Y$, preserving the reverse condition as well. Each direction has fewer than $l$ such operations.

For a safe request in $B'$ first delete it and then take a vertex outside the new forbidden set in $B'$. On a safe request in $A'$ first take a loose vertex on that side, then an $A$ position of a row which does not yet have an extra position in $B$. One is available since otherwise the second exit applies. Each row lends at most two further positions. A loose request still uses a safe core vertex on the same side. Since play continues only with $b'-a>10k$ and the difference decreases by at most two per round, $a\le b'$ persists. The additional loss in $A'$ is at most $2l+6k$, so each core always has at least $60l$ vertices. All matching and safe-deletion steps therefore have the required sizes. Since each round deletes two vertices, an exit is reached.
\end{proof}

\section{Short lists in at most three cliques of one group}\label{u:16}
\begin{lemma}\label{u-lem:T}
Let $h$ be even and $m=J_h$. One, two or three cliques lie in one level-$h$ group. Each has at least $[3h/2+5000]$ vertices. Each additional owner has one list of neighbors in one clique. The owners fall into at most $u$ classes. In class $i$ the lists have length $P_i\ge[3h/2+5000]$ and multiplicity at most $P_i/[20]$ at any position. Then the position is winning using the level-$h$ layer and one additional shared-label system with pair probability at most $[300-h]$ within the group.
\end{lemma}

\head{A consequence of local matching}\label{sec:row-consequence}
Suppose two cliques of sizes $\gg m$ in the group have $k\le m$ additional vertices, each with at least $[h/2+100]$ private positions on both sides, the two sets forming a clique together with their owner. Then the position is winning. For $k=0$ use \ul{one}. Otherwise put $s=\lceil\sqrt m\rceil$. If $k>s$ first keep $[h/2+100]$ positions per side for each vertex. On a request at an owner or a position, delete the pair and release the other positions. Pair free vertices within a clique when possible, taking a position of a least-charged list in that clique for a last free vertex. As in \ul{fixed} each list loses $O(\ell)$ positions. When $k$ falls to $s$ each clique still has size at least $s[h/2+100]/2$. We now have at most $s$ owners. If $k\le s$ initially, we need set aside only $O(s^2)=O(m)$ positions in each clique, leaving sizes $\gg m$. Trim each row on each side to $5000(s+1)$. Apply \ul{local} with $l=m$ and $r=1$.

\begin{proof}[Proof of \ul{T}]
\emph{Handling all original lists.}
Put
\[
 G=[3h/2+3000],\qquad q=[h/2+1000].
\]
First separate the list classes. If there are owners, assign each position independently and uniformly to a class. We can retain at least $P_i/(2u)$ positions of each list in its own class. Trim to $\lfloor P_i/(2u)\rfloor$. The classes now use disjoint positions. Call these lists original to distinguish them from rows below. There will be only constantly many further constant-factor truncations. We check that losses between truncations are of smaller order than list lengths.

Except in specified rounds, on a request at an original position take its owner with largest accumulated damage as in \us{13}, within the appropriate class. For an original owner request choose a legal position uniformly. At most $O(mq)=o(G)$ positions need be avoided. By \ue{23} and the multiplicity rule, damage is of smaller order than the length. On an owner's departure cancel its claim on all other positions. In a voluntary internal choice first take a legal vertex outside the original lists. If none exists, choose uniformly from the union of all legal original positions. The sets to avoid, even their historical union, have size $O(mq)$ in each application. A request reaching this rule is outside the live original lists. Count separately rounds removing a violator or requiring a specific reply.

In a size interval $t\le |Q|<2t$ the presence of original lists implies $t\gg G$, stopping at the first possible failure to retain half each starting length. At interval start the clique has $O(tu^{-18})$ owners by summing over classes the multiplicity divided by the surviving length and multiplying by the clique size. A forced choice from original positions has at least $t/2$ legal possibilities. Before another such choice there must be an owner departure or the later nonlist request must have been in the historical set to avoid. These latter requests are distinct. For a list of length at most $P_i$, conditional hit probabilities in the interval therefore sum to at most
\[
 O\bigl((1+tu^{-18}+mq)\min(1,2P_i/t)\bigr).
\]
Applying the exponential moment proof of \ue{23} and summing over size intervals gives loss $o(P_i/u)$. Other special rounds capable of damaging original lists will total $O(G)$ or occur only in a clique with no original list. This excludes the first breach. Restart after each fixed-factor truncation. A clique with an original owner always has size $\gg G$. Also all owners of original lists in one clique can simultaneously get nine private positions each. For any subset of owners, counting by class and multiplicity gives a neighborhood much larger than nine times its size.

\emph{Tickets and two matching conditions.}
For $h\le300$ we may complete each level-$h$ group since $[300-h]\ge1$. The preceding assignment and \ul{one} then suffice. Otherwise use $N=[h+100]$ labels called tickets in each level-$h$ group. Each vertex independently samples $[200]$ distinct tickets. Join vertices holding a common ticket. We can require that any $m$ vertices hold more than $9N/10$ tickets in their union, and that any $m$ tickets and any $m$ vertices have at least one incidence. The failure probabilities per group are at most
\[
 n^m2^N(9/10)^{m[200]},\qquad (nN)^m\exp(-m^2[200]/N)
\]
respectively. The total is $o(1)$, and the union bound gives the pair probability.

A clique reaching $G$ is a candidate pool. For each candidate consider its assignments into the other two cliques independently, keeping cancellations of tickets separate for each candidate. The first condition is the small-set condition from candidate vertices to uncancelled tickets with threshold $m$ and demand one. The second condition is from uncancelled tickets to each of the other two cliques with threshold $m$ and demand $q$ per ticket per clique. Later one clique may use $\lfloor q/100\rfloor$. The two incidence properties give the strict expansion required in all three tests while both targets have at least $G/300$ vertices and fewer than $N/10$ tickets have been cancelled.

\emph{Choosing the pool.}
While all three cliques exceed $G$, answer within each by the list and voluntary choice rules. When a clique falls to $G$ or below, it enters the trials with no original owners remaining there. First check the second condition and cancel all tickets in a minimal violation repeatedly until it holds in both targets. Then try all vertices of the candidate in the first condition. On failure keep a minimal violation. On a request in that clique delete a member of the violation internally. Other cliques follow their own rules. After each round update all candidates, including further cancellations for the second condition. On the first success choose that candidate as the pool $B$ and cancel the other tests. By \ue{C}, per candidate system and target fewer than $m$ tickets have been cancelled by the second condition, and there are fewer than $m$ replies removing a violator of the first. Thus cancellations stay within the allowance, and at selection
\[
 G-2m-2\le |B|\le G,\qquad |A|,|C'|\ge G-2m-2,
\]
where $A,C'$ are the other cliques. Since the total decreases each round some candidate is chosen.

\emph{Shrinking the three cliques.}
While $|B|\ge m$, for a request in the second forbidden set in $A$ or $C'$ cancel an incident ticket in the least tight set whose neighborhood contains the request. This makes deletion of the request legal. If the ticket is in the first forbidden set, use an adjacent vertex of $B$ from the corresponding least tight set. The two vertices share this ticket. Otherwise continue with original lists and the other rules. A target request outside the forbidden set is safe to delete. Original owner requests and internal choices avoid the corresponding second forbidden set. By \ue{C} including the initial checks, each target causes fewer than $m$ such cancellations and its historical forbidden sets together have size at most $mq$.

On a request in $B$ first try $B$. On a miss remove the requested source and choose an uncancelled ticket it holds outside the new first forbidden set. Cancel that ticket and take an adjacent safe position in a target clique. The source-deletion rule of \us{1} applies twice in succession to supply the ticket and the position. There are at most $2m$ such cancellations. Thus both conditions have the required margins.

Otherwise try $B$ and on failure make a safe voluntary choice within the requested clique. Since $B$ only shrinks there are at most $m$ such misses. Continue to $|B|<m$ or until a target falls to $G/100$ or below. In the latter case call the smaller one $A$. Then
\[
 |A|\ge G/100-2,\qquad |B|\le G/100+O(m),\qquad |C'|\ge9G/10.
\]
Indeed for each target start counting at selection or its last drop to $G$. Its original owners are gone from that point. Except for $O(m)$ misses and tight-set replies, a loss there also removes one pool vertex. The losses for the two targets use distinct pool vertices. Thus the decrease in $A$ has spent at least $99G/100-O(m)$ pool vertices, proving the bounds.

\emph{A trial for the smaller target.}
Reduce the second demand into $A$ to $\lfloor q/100\rfloor$, keeping $q$ into $C'$. While $|B|\ge m$, try all of $A$ into $C'$ with demand nine and threshold $m$, using the level-$h$ layer and shared-ticket edges together. If the test succeeds, each set of at most $m$ vertices in $B$ can also have nine positions per vertex by the two conditions. Use density for larger sets in either class, since throughout this phase $|C'|\ge4G/5$ and $|A|,|B|\le G/100+O(m)$. Together with the original owners in $C'$ we can give all three classes private triples. Apply \ul{one}.

On failure, for a request in $A$ still apply the two ticket rules first. Unless a vertex of $B$ was used, delete a member of a minimal violation of this round's trial internally. To see this is possible, safely delete the request. If it was not in the violation then the violation cannot be contained in the new second forbidden set. Indeed a matching for the union of tight sets there associates each vertex of that forbidden set to a ticket it holds, with at most $\lfloor q/100\rfloor$ vertices per ticket. If the violation lay wholly in the set it would use at most $m$ tickets. In $C'$ they have $q$ distinct positions each, all adjacent to the associated vertices. This is more than the nine required, a contradiction. If the request itself was a violator take any other safe vertex. Continue the other rules, directing pool misses to safe positions in $C'$.

There are fewer than $m$ violation replies by \ue{C}, since $C'$ only shrinks. Other losses in $A$ in this phase come only from fewer than $2m$ second-condition tight replies. The loss in $C'$ from this phase's start or its last drop to $G$ is at most the initial pool size plus $O(m)$. This verifies $|C'|\ge4G/5$ and gives $|A|\ge G/200$. The ticket and list estimates therefore apply. Unless we finish with the one-clique rule, we reach $|B|<m$.

\emph{Fixing the positions on both sides.}
Both $A$ and $C'$ have at least $G/200$ vertices. Match the remaining pool vertices to distinct tickets by the first condition, then assign each at least $\lfloor q/100\rfloor$ private positions in both cliques by the second. Each owner and its two sets of positions form a row spanning a clique. Color the target positions independently with two colors. By concentration and a union bound keep at least a third of each row list in the first color and at least a third of each original list in the second. Use only these positions and trim each side of each row to $\lfloor q/400\rfloor$. If the original owners are gone, apply the consequence in Section~\ref{sec:row-consequence}.

While original owners remain, on requests at a row owner or position delete the pair and release the rest of that row. Apply the original list rules and avoid row positions in internal choices. There are at most $mq$ row positions per clique, so these rules apply while both cliques exceed $G/1000$. The historical set to avoid has size at most $mq$, as required for the earlier charge estimate. Continue until no original owner remains or one side drops to $G/1000$. In the latter case call that side $A$ again. The other clique $C'$ still has original owners, so $|C'|\gg G$.

Trim the $A$ positions in each row to one percent of their current length. Test all of $A$ into $C'$ with demand nine each round. On success combine with the nine positions each for row owners and original owners and finish in $C'$. On failure first handle requests at rows and original lists. On other $A$ requests delete a violator internally avoiding row positions. The preceding argument applies again since each surviving row has far more than nine times as many positions in $C'$ as in $A$. Other $C'$ requests use the existing rules. There are fewer than $m$ violation replies and fewer than $m$ departing row owners. Hence $|A|\ge G/2000$. If the original owners disappear before success, both cliques still have sizes $\gg m$ and row lengths exceed $[h/2+100]$. Apply Section~\ref{sec:row-consequence}.

\emph{Fewer than three initial cliques.}
With one clique assign triples directly. With two cliques there is no pool or row. Start with the last waiting procedure for original owners, using the same voluntary choices. If one side drops to $G/1000$, use the same trials.
\end{proof}

\section{Supplementary lists among three cliques}\label{u:17}
\begin{lemma}\label{u-lem:F}
In a common level-$h$ group take three cliques $H,B,C'$ and original owners as in \ul{T}, with $h$ even. The three cliques have sizes at least $[3h/2+5000]$ and the original owners satisfy all the list hypotheses there. Allow at most $m=J_h$ additional owners. Each such $x$ has a set $Y_x$ of $60$ neighbors in $H$ and a list of
\[
 P_0=[h+4000]
\]
positions in each of $B,C'$. All positions in the two lists are adjacent to every member of $\{x\}\cup Y_x$. The supplementary lists for different $x$ are pairwise disjoint, as are the sets $Y_x$. Overlap with original lists is permitted. Then the position is winning using only the edges of \ul{T} and the relations just specified.
\end{lemma}
One application uses a ticket shared by $x$ and all of $Y_x$, with the corresponding incoming ticket at each position in the other two cliques. No adjacency between the two lists is required.

\begin{proof}
For $h\le300$ use the completion in \ul{T} and assign triples in the resulting clique, checking six positions per owner separately for the original and additional classes. Otherwise use $G=[3h/2+3000]$, $q=[h/2+1000]$, tickets and the two matching conditions of \ul{T}.

\emph{Before trials.}
Temporarily remove all $Y_x$ from $H$ and use the remaining clique for the trials. Original lists lose only $O(m)$ positions. Separate supplementary lists from original lists by random coloring, retaining at least a third in each, then separate the original classes as in \ul{T}. Divide each supplementary list evenly among $x$ and the members of $Y_x$, giving each $\lfloor P_0/300\rfloor$ positions per clique. Use the following rules for each group $\{x\}\cup Y_x$.
\begin{itemize}
\item While $x$ remains, on a request in this group pair $x$ with a member of $Y_x$, including the request. On a request at any of the group's positions use $x$ first. Thus while $x$ remains all of $Y_x$ remain.
\item After $x$ departs each surviving member uses its own two lists. For a request at that member take a position in either list. At a position use the corresponding member.
\end{itemize}
Run the pool selection of \ul{T} on these three cliques. After a failed candidate trial, on a request in that clique which can remove a supplementary owner use that reply first. On other requests there remove a violator of the corresponding test. The candidate has no original lists left. A violator may be a supplementary position, but these losses total $O(m)$. At most $61m$ extra replies can remove supplementary owners. At selection all three cliques therefore have size at least $G-O(m)$, with pool size at most $G$. Here and below the constant in $O(m)$ is absolute.

\emph{Owners after selection.}
Until rows are fixed, update the pool and the two targets as in \ul{T}. Call the additional owners now in use short-list owners.
\begin{enumerate}
\item If the pool is the remainder of $H$, make every surviving group member a short-list owner with its two lists in the targets. Drop the earlier priorities within groups.
\item If the pool is $B$ or $C'$, restore surviving members of each $Y_x$ to $H$, excluding them from the second matching condition. Only surviving $x$ are short-list owners. Each has $60$ private positions in $H$ and its supplementary list in the other target. Cancel the other supplementary lists.
\end{enumerate}
Each short-list owner has a list of length a fixed fraction of $P_0$ on at least one side. Call that side designated. When both sides qualify, choose the same side for all owners.

\emph{Requests at short-list owners.}
On such a request take a uniform surviving position of that owner on the designated side. It may be in the second forbidden set. Accordingly keep a separate demand for each ticket and target, initially $q$, allowing individual reductions. Before choosing a position match the union of all tight sets in the second condition to its neighborhood with full demands. If the position taken belongs to this neighborhood reduce by one the demand of the ticket matched to it. Every tight set whose neighborhood contains this position fills its entire neighborhood, so it contains this ticket. Nontight sets have a unit of slack. Thus the deletion with this reduction is legal. Outside the forbidden set make no reduction.

For a fixed ticket each operation has conditional probability at most $1000q/P_0$ of reducing it, since the matching is chosen first and uses at most $q$ positions for the ticket. We verify below that the designated list still has at least $P_0/1000$ positions. There are at most $61m$ operations. By the exponential moment argument of \ue{23} we can simultaneously bound the reductions per ticket by
\[
 O(mq/P_0+\ell)=o(q).
\]
When switching to smaller demands in the smaller target, cap at $\lfloor q/100\rfloor$ and subtract actual reductions since that switch. Each ticket thus has demand at least $q/2$ in the large target and $q/200$ in the small one. Individual reductions do not change ticket counts in the first condition.

The history bound \ue{C} applies to decreasing demands. Add tight sets chronologically to the union. Charge each new ticket at its current demand. The number of new neighbors is at most the sum of these demands since the intersection already satisfies its condition. This bounds the historical neighborhood size by $q$ times the number of tickets. A minimal violation before cancellation obeys the same estimate using the condition on proper subsets. By strict expansion fewer than $m$ tickets occur in this history and at most $mq$ vertices ever need to be avoided.

\emph{Other moves and the two trials.}
On a request at a list position first handle the second condition as in \ul{T}. If the tight-set rule gives a reply, stop. Otherwise service lists first and then use the pool rules as before. The $60$ private positions, when present, lie outside the second test. On a request at one use its short-list owner. Avoid them in voluntary internal choices. When an owner of any other original or supplementary list departs, release all its remaining positions in all cliques.

If a target first reaches $G/100$, run the smaller-clique trial of \ul{T} with all demands of nine there replaced by twelve. Cancel any lists of length $60$ on the smaller side, retaining the lists on the larger side. Keep lists on the smaller side whose length is a fixed fraction of $P_0$. On a failed trial a request at such a position can first be paired with its short-list owner, and a position may also be taken in removing a violator. For a short-list owner taking a position in the smaller target use the preceding demand reduction rule. On success the four classes consisting of the smaller target, the pool, original owners and short-list owners have twelve positions each separately in the larger target. For the original owners use the same multiplicity estimate as for nine. The four classes together have private triples by considering a largest class of any subset. While the pool remains the ratio excluding a violation wholly inside the forbidden set is still
\[
 (q/2)/\lfloor q/100\rfloor\ge50>12 .
\]
Match at the actual ticket demands. Short-list owners and restored members add only $O(m)$ losses to \ul{T}. The size bounds for simultaneous shrinking and the smaller-clique trial still hold with increased constants in $O(m)$.

If the pool falls below $m$, assign each of its vertices via tickets at least $\lfloor q/200\rfloor$ positions per target. Separate original lists, supplementary lists and rows by coloring again in both targets. Any remaining $60$-position lists were already set apart and excluded from the second condition. Trim the rows to $\lfloor q/1000\rfloor$ per side. If original owners remain, use the wait and trial in \ul{T}, again with twelve in place of nine. In a trial reduce the smaller side's row lengths to one percent and cancel any lists of length $60$ there. If such lists were previously cancelled on a side, that side was then of size at most $G/100$, so it had no original owners. While still waiting for original owners, the other side cannot now be the small side for this trial. The four classes to be merged into the larger side are the smaller side, row owners, original owners and short-list owners, each with twelve positions separately.

\emph{Losses.}
In these phases, tight-set replies preempting a request at a supplementary position, required deletions of violators, short-list owner requests and the additional pairings together number $O(m)$. The number of vertices restored after the initial trial is also $O(m)$. Original owners still avoid the forbidden sets on requests at them, separately from the rule for short-list owners. The two classes use disjoint positions. Between colorings, ordinary internal choices avoid row positions, second forbidden sets and retained lists of $60$ positions. Use a legal free vertex first, and when forced to take a list position choose uniformly from the union of legal list positions.

All clique sizes in these phases are at least $G/2000$. In an interval $t\le\beta<2t$ the historical set to avoid has size $O(mq)$ including restored vertices. Thus the sum of conditional hit probabilities in the voluntary choice argument of \ul{T}, for one supplementary list, is at most
\[
 O\bigl((1+t/[18]+mq)\min(1,2P_0/t)\bigr)=o(P_0/\ell^2),
\]
including $O(m)$ short-list departures. By the proof of \ue{23} and a union bound the actual loss to voluntary choices is $o(P_0)$. This verifies the assumption for requests at short-list owners. Even after fixing rows each long supplementary list keeps at least $P_0/10000$ positions. The original lists satisfy the same estimates as in \ul{T}. Once original owners are gone the supplementary lists are needed only on the designated side.

\emph{Only rows and short-list owners remain.}
Without short-list owners use Section~\ref{sec:row-consequence}. Otherwise retain $\lfloor P_0/20000\rfloor$ distinct positions on the designated side only for each such owner. Each row still has length greater than $[h/2+800]$ on both sides. Put $s=\lceil\sqrt m\rceil$. While there are more than $s$ rows and short-list owners remain, service row owners and positions by pairs, and similarly for short-list owners and positions. Other requests take free vertices within their cliques or, if necessary, a position from a least-charged row or short list there. Short-list owners use their designated positions. Each list loses $O(\ell)$ positions to voluntary choices since two forced charges require an intervening release. While at least $s$ rows remain, their lengths alone ensure clique sizes $\gg m$.

When at most $s$ rows remain, both cliques still have sizes $\gg m$, using the previous size bounds if there were fewer than $s$ initially. If the short-list owners disappear first, use Section~\ref{sec:row-consequence}. Otherwise trim each row on both sides to $10^8s$ positions. All rows together use at most $2\cdot10^8m$ positions per side. Pair free requests internally avoiding row and short-list positions. When there is no legal free vertex on the designated side take a position only from short lists, by least charge. Continue until all short-list owners are gone or a side falls to $10^{12}m$. In the former case trim the rows to $10^5s$, leaving at least $100m$ vertices on each side outside the rows. Apply \ul{local} with $l=m,r=1$, or \ul{one} if there are no rows.

If a side reaches $10^{12}m$ first it must be the nondesignated side. Trim its row lengths to $10^5s$ without changing the other side. Test all of the smaller side into the larger with demand twelve and threshold $m$ each round. As long as a short-list owner remains the larger side has size $\gg10^{12}m$. On success combine with the row and short-list owners to give everyone private triples. On failure service rows and short lists, then on remaining small-side requests delete a violator internally avoiding row positions. The ratio between row lengths on the two sides again permits this choice. There are fewer than $m$ such replies and at most $s$ row departures. Thus if the short-list owners are gone before success, the same local matching or two-clique conclusion applies.
\end{proof}

\head{Two cliques only}\label{sec:two-short}
For two cliques in a level-$h$ group and at most $u$ classes of owners, each with a list of at least $[h+100]$ positions in a specified clique, suppose the multiplicity in each class is at most its list length divided by $[20]$. Use a common trimmed length within each class and impose the multiplicity bound after trimming. Initial clique sizes at least $[h+100]$ suffice. Use the coloring and voluntary choice rules of \ul{T}, with no sets to avoid, until all owners are gone or the smaller clique drops to $40m$. If owners remain all their lists are in the larger clique with lengths $\gg m$. Test the smaller clique into the larger with demand six and threshold $m$. On failure remove a violator on each request in the smaller clique. This keeps its size above $35m$. On success finish in the larger clique, combining with the owners. If owners disappear first use \ul{one}. The same argument works with the common group height and the corresponding indices substituted throughout.

\section{One left clique and many right cliques in a single group}\label{u:18}
\begin{lemma}\label{u-lem:M}
Let $h$ be even and sufficiently large, $3h/2\le w\le2h$, $l=J_w$, $m=J_h$. In one level-$w$ group take a left clique $A$, possibly empty, and $1\le k_0\le[h+10]$ right cliques, all the latter in a single level-$h$ group. Suppose the following hold.
\begin{enumerate}
\item Each right clique has size at least $[w+3h/2+320000]$. Each right clique vertex has at least $[2h+160000]$ neighbors in the level-$h$ layer in every other right clique.
\item Each external owner has a list of $P=[w+3h/2+310000]$ positions in one designated right clique, with multiplicity at most $P/[1000]$. These owners need not lie in the level-$w$ group.
\item If $A$ is nonempty, $|A|\ge[w+5h/2+290000]$ and the initial ticket conditions below hold. Neither requirement applies for $A=\varnothing$.
\end{enumerate}
The position is winning. In addition to the edges used so far, the extra pair probabilities are at most $[400-w]$ within a level-$w$ group and a further $[5000-h]$ within a level-$h$ group. The layer and label properties can all be imposed simultaneously.
\end{lemma}

\head{Three phases}
Before transfer, right cliques retire into a pool for the left clique at thresholds depending on the actual number of cliques left. Once small enough the whole left clique becomes a pool. The right cliques need only retain enough tickets. A clique may cease to supply positions if actual losses there become excessive. When fewer than $l$ left vertices remain, we select a subclique in each of several right cliques to give each left vertex private neighbors. Once we have at most two ordinary cliques, there will be at most one extra selected clique. At about $[h/2]$ ordinary cliques a further ticket system comes into play. It will put the last few loose vertices in the setting of \ul{F}.

\begin{proof}
Here $D$ is a unit of mass local to this section. Call the original external owners \emph{long-list owners}. Internal right vertices are those in right cliques in use and those retired from them into the pool. For each right clique $Q$ in use, of size $\beta$, monitor the level-$h$ degrees of internal right vertices outside it. In the first two phases use low threshold $\lambda=[2h+150000]$. Put
\[
 \begin{gathered}
 D=[w+3h/2+270000],\qquad M=[w+3h/2+220000],\\
 R(k)=\lfloor kD(2+\log k)\rfloor\quad(k\ge1),\qquad R(0)=0 .
 \end{gathered}
\]
Define $B_k=R(k)-R(k-1)$. For $k\ge2$,
\[
 kB_k-R(k)\ge k(k-1)D\log(k/(k-1))-k\ge kD/2-k .
\]
All $B_k\le\ell^2D$ for the values we use. Stop estimates at the first potential failure throughout.

\subsection{Incoming tickets and initial conditions}\label{sec:initial-tickets}

In each level-$w$ group introduce $N=[w+h+1000]$ tickets. Each vertex independently draws $[100]$ outgoing tickets and, independently, $[h+1200]$ incoming and $[w-h+1200]$ auxiliary tickets, each sample without replacement. Join two vertices if an outgoing ticket of one is incoming or auxiliary for the other. In the same level-$h$ group also join them if an incoming ticket of one is auxiliary for the other. There is no restriction on intersections of one's own incoming and auxiliary sets. The union bound gives the claimed costs. Write
\[
 r=[w-h+100],\qquad s=[w+h+970].
\]
Impose the following properties simultaneously.
\begin{enumerate}
\item Any $l_2=J_{2h}$ vertices together have more than $N/2$ auxiliary tickets. Any $s$ vertices together have more than $N/2$ outgoing tickets. Among any set of at least $M/2$ vertices, fewer than $N/[10]$ tickets occur fewer than $[200]$ times as outgoing tickets.
\item Write $e_I(E,W)$ for incoming incidences between tickets $E$ and vertices $W$, and put $\pi=[200-w]$. For $|E|,|W|\ge l$,
\[
 e_I(E,W)\ge\pi|E||W|/2 .
\]
For arbitrary sets,
\[
 e_I(E,W)\le10\pi|E||W|+10(|E|+|W|)\ell .
\]
\end{enumerate}
The first two failure probabilities in item 1 are bounded by $n^{l_2}2^N2^{-l_2[w-h+1200]}$ and $n^s2^N2^{-s[100]}$. For the last claim fix $N/[10]$ tickets and $\beta\ge M/2$ vertices. The mean is $\beta[90]\gg N[190]$ and the lower tail is summable even after multiplication by $2^Nn^\beta$. Use the proof of \ul{density} for item 2, multiplying the exponential moments of independent samples taken without replacement by the different vertices. The failure probability summed over all groups and parameters is $o(1)$.

\head{Historical losses of low tickets}
Every surviving ticket should have incoming degree at least $d_Q=\beta/[w+400]$ in each right clique in use. Call it low in $Q$ at degree $4d_Q$ or below. In any size interval $t\le\beta<2t$ fewer than $l$ tickets ever become low in $Q$ by the lower incidence bound. When a request touches low tickets in this clique and the low-ticket rule applies, cancel one of the touched tickets with the greatest accumulated damage from such requests in this interval. Charge one loss to every other live low ticket touched. Keep separate counts by clique and size interval.

Each ticket loses $O([500]\ell)$ positions this way in one interval. Indeed let $D_i$ be the tickets ever reaching $i[500]$ losses, with $D_0$ all tickets ever low. For a ticket reaching $D_{i+1}$, between its $i[500]$th and $(i+1)[500]$th losses each accompanying cancellation was of a ticket already in $D_i$. The corresponding distinct requested vertices form a set $W_i$ of size at most $|D_i|$. By item 2,
\[
 [500]|D_{i+1}|\le e_I(D_i,W_i)
 \le10\pi l|D_i|+20\ell|D_i|\le[500]|D_i|/2 .
\]
This proves the bound, totalling $O([500]\ell^2)$ over all size intervals of the clique.

\head{Initial ticket conditions}
First cancel tickets with fewer than $[200]$ outgoing occurrences in the initial left clique. Additional cancellations are allowed with total cancellations below $N/u^5$. All remaining tickets must have incoming degree at least $8d_Q$ in every right clique. The first matching condition, from all internal right vertices to surviving tickets by auxiliary incidence, has threshold $l_2$ and demand $r$. Require it to hold initially.

Here is a static preparation for the application when $A$ is nonempty. Suppose initially each right clique has at least $[w+3h/2+321000]$ vertices. Repeatedly remove a right vertex of degree below $[2h+160000]$ in the level-$h$ layer into another right clique, cancel tickets of incoming degree below $8d_Q$ in any right clique, and remove one vertex in a minimal violation of the first condition, until none applies. These removals only change roles. Up to the first possible halving of a clique the three operations cost fewer than $k_0m$ vertices, $k_0l$ tickets and $l_2$ vertices respectively. Use density before halving for the first two and \ue{C} for the last, since any $l_2$ vertices still cover more than $N/3>2l_2r$ surviving auxiliary tickets. This excludes halving and gives the conditions. At application the removed vertices must still receive long lists.

\subsection{Phase one. Keeping the left clique available}

\head{Anchors on the left}
A surviving left vertex never assigned to any ticket is a candidate. Every unassigned surviving ticket has at least $[200]$ choices by outgoing incidence among the candidates. After a deletion round, first make a tentative assignment of distinct candidates to all unassigned tickets. Each ticket has at least $[200]-2$ choices and each vertex has only $[100]$ outgoing tickets, so Hall's condition holds. Implement the assignment only for tickets with fewer than $[200]$ choices, continuing with the same tentative assignment for those thereby falling below threshold. The assigned vertex is the ticket's anchor. It never becomes a candidate again, even after cancellation. A surviving vertex released on cancellation loses its anchor status and is treated as a nonanchor in trials.

While $|A|\ge M$ there are at least $M-N\ge M/2$ candidates. Fewer than $N/[10]$ tickets in total have been assigned or were initially deficient in $A$. Indeed the candidate set only shrinks and every ticket assigned on account of deficiency is still deficient in the last candidate set.

\head{Cancellations in response to requests}
On a request in a right clique in use remove the request from the first set of sources first. If the low-ticket rule cancels a ticket, check whether it is in the first forbidden set. If so, use a right vertex holding it from the corresponding least tight set. The request and reply share an incoming and an auxiliary ticket. On a request at a left anchor cancel its ticket as well. If it is forbidden use the same rule, this time sharing an outgoing and an auxiliary ticket. If it is safe continue with the other rules. A reply in a right clique in use counts as a forced deletion there. By the first condition's history there are fewer than $l_2$ such tight-set replies in all.

\head{Forced cancellations}
If a ticket falls below $d_Q$ in some right clique, cancel it immediately and reduce the first demand by one for every vertex. These cancellations do not require tight-set replies. We bound their number below by distinguishing forced deletions from other losses.

Write $k$ for the current number of right cliques in use. The right pool $F$ starts empty. If $k\ge2$ retire cliques below $B_k$ into $F$, and if $k=1$ use threshold $M$. Recompute after each retirement. Only the target status is dropped. Surviving right vertices stay in the first condition. After these operations apply the following tests.
\begin{itemize}
\item For $|F|<l$ and $k\le1$ take the small-pool exit below.
\item For $|F|<l$, $k\ge2$ and $|A|\le R(k)$, try all nonanchors into the surviving tickets by outgoing incidence with threshold $s$ and demand one. On success start phase two. On failure keep a minimal violation.
\end{itemize}
If there is no exit, use these replies in order.
\begin{enumerate}
\item On a request in a right clique in use first take an internal right neighbor low into this clique at $\lambda$. Both deletions count as forced wherever in right cliques in use. Otherwise, on touching low tickets use the cancellation rule based on damage in this clique. Handle a request at a left anchor by cancellation as well.
\item For a request at an original owner or original position use the multiplicity rule of \us{13}. An owner taking a position avoids the union of ordinary low-degree neighborhoods in its clique, but need not avoid low tickets. For remaining right clique requests choose internally avoiding both kinds of low neighborhoods. First take a free vertex, then choose uniformly in the union of legal original positions.
\item If a failed trial was recorded and a left request is still unanswered, delete a nonanchor violator inside the clique. If it was the requested vertex take any further nonanchor. On other left requests first try $F$ when $|F|\ge l$, taking a nonanchor internally when the pool is small or on a miss.
\item For a request in $F$ try $F$ first. On failure remove the requested vertex and select a surviving ticket it holds outside the new first forbidden set. If assigned, take the anchor and cancel the ticket. Otherwise take a candidate holding it as an outgoing ticket without needing to cancel it.
\end{enumerate}

\head{Long lists and low degrees}
In any fixed right clique fewer than $m$ internal right vertices ever become low at $\lambda$, since $\beta\ge M-2>2\lambda[h]$. Ordinary low-degree and first-condition tight-set replies cause $O(k_0m+l_2)$ forced deletions in total. While a degree stays low, owner and voluntary choices avoid its neighborhood, leaving degree at least $\lambda/2$.

In a size interval $t\le\beta<2t$ for a clique, the historical union of ordinary low-degree and low-ticket neighborhoods to avoid has size at most
\[
 m\lambda+8lt/[w+400]\le t/u^{300}.
\]
Start each low ticket at its first low time in this interval and use the fact that its neighborhood only shrinks. Owner requests and position requests cause the losses estimated in \us{13}. Original position requests preempted by earlier rules cost, besides forced deletions, at most $O(l\ell)$ further losses since each interval has fewer than $l$ low-ticket cancellations. On a forced voluntary choice of an original position, at least $t/2$ are legal. Between two such choices either an owner departs or the later request was previously in the set to avoid. For a list of length $P$ the conditional probabilities of hits in this interval sum to at most
\[
 O\bigl((1+t/u^{1000}+t/u^{300})\min(1,2P/t)\bigr).
\]
The argument of \ue{23} gives total loss $o(P)$. Apply these and the analogous estimates of phase two up to a first possible drop below $P/2$, thereby excluding it. A clique with a live owner is far above the retirement threshold.

\head{Ticket losses}
By \ue{23}, for the incoming holders of any ticket in any clique at any time, we can also bound subsequent losses to random choices by requested owners by $O(u^{-1000})$ times the size of that set plus $O(\ell)$. Together with all original list requirements there are still only polynomially many sets in $n$.

Let $Y$ be the set of right clique vertices forcibly deleted in this phase. For a forcibly cancelled ticket, in a witnessing clique trace back to the last time above $4d_Q$ or to the start. Requests at its neighbors then trigger ordinary low-degree priority or the low-ticket rule, allowing two extra vertices at the crossing. Losses on owner requests were just bounded and losses under the low-ticket rule are $O([500]\ell^2)$. Voluntary choices avoid it. Hence the ticket has at least $M/[w+410]$ occurrences in $Y$. Here use the degree and size at the last time above threshold and note that $d_Q$ only decreases. For the set $E$ of forcibly cancelled tickets we have
\[
 |E|M/[w+410]\le10\pi|E||Y|+10(|E|+|Y|)\ell .
\]
Since $|Y|=O(k_0m+l_2)$ we obtain $|E|=o(r)$. Indeed $M/[w+410]=[3h/2+219590]\gg\pi|Y|+\ell$. Absorb the terms in $|E|$ to get $|E|=O(|Y|\ell/[3h/2+219590])$ and use $w-h\ge h/2$.

The first demand therefore stays at least $r/2$. Right low tickets cost at most $O(k_0l\ell)$ cancellations and all other nonforced cancellations are bounded by the number of anchors assigned. Including initial and forced cancellations the total is less than $N/10$. This gives strict expansion for the first condition and the nonanchor trials, verifying the bounds of fewer than $l_2$ first tight-set replies and fewer than $s$ nonanchor violation replies.

\head{Size of the left clique}
Track $|A|-|F|$. A right retirement costs at most $R(k)-R(k-1)$, and going from one clique to none costs only $M$. Left requests answered in $F$ and requests in $F$ answered on the left do not decrease the difference. With a large pool there are at most $l$ left requests missing it between retirements. With a small pool ordinary internal left replies require $k\ge2$ and $|A|>R(k)$, leaving $|A|-|F|\ge R(k)-l-2$. From the last such reply or the start, losses from large-pool misses, violation replies and first tight-set replies total
\[
 O((k_0+1)l+s+l_2)=o(D).
\]
Thus $|A|-|F|\ge R(\max(k,1))-o(D)$, verifying all size requirements for candidates and nonanchors. Finiteness forces an exit.

\head{Small-pool exit}
For $|F|<l$ and no right clique, give each pool vertex twelve distinct tickets by the first condition, completing the tentative anchor assignment. This gives private positions in the left clique, so apply \ul{one}. With one right clique, each pool vertex has at least $\lambda/2$ neighbors in it. Make it a new owner. Each owner now has a list in one of the two cliques of length much larger than $l$, with new multiplicity at most $l$. Separate the two classes by coloring, cancelling unused claims. Use the list rules of \ul{T} until owners are gone or one side has size at most $40l$. With owners gone apply \ul{one}. Otherwise all lists are in the larger clique. Try the smaller into the larger with demand six and threshold $l$, removing a violator on a small-clique request on failure. The larger clique keeps its list rules and stays much larger than $l$ through the last owner departure. By \ue{C} the smaller stays above $35l$. On success use density for sets larger than $l$. All owners too have six positions each separately, so combine to give private triples and finish.

\subsection{Phase two. Transferring the left clique}
Let $k_1\ge2$ be the number of right cliques when the trial succeeds. Denote the whole left clique by $S'$ and rename $F$ as $U$. This phase runs until $|S'|<l$. Each right clique still uses its current size $\beta$ and retires to $U$ below $M$. Write $V$ for the total size of right cliques in use and $O$ for the long-list owners. Initially
\[
 V-|S'|-|U|\ge k_1 B_{k_1}-R(k_1)-l\ge k_1D/2-k_1-l .
\]
By multiplicity of the long lists $|O|\le2V/[1000]$. Since $|S'|\le k_1\ell^2D$, this gives
\[
 X=V-|O|-|S'|-|U|\ge2k_1D/5.
\]

Cancel the old first condition and replace it by the outgoing condition at threshold $s$ from nonanchors in $S'$ to surviving tickets. Give each ticket with an anchor a separate private copy usable only by that anchor. Ordinary copies are for nonanchors only. Restart the low-ticket counts for tickets and copies. On a right clique request touching low tickets, after ordinary low-degree priority cancel an incident low ticket with maximum historical damage in this phase and clique. When cancelling a private copy whose anchor survives use that anchor as reply. When cancelling an ordinary copy in the first forbidden set use a nonanchor from the corresponding least tight set. If no left vertex was used, continue with the other rules. There are at most two copies of a ticket. Doubling the incoming incidence upper bound in the count by damage levels gives the same loss estimate.

\head{Eligibility}
All right cliques start eligible. Only eligible cliques apply the low-ticket rule. In each clique start a counter $H_Q$ for forced deletions in this phase and test at each step whether
\[
 H_Q>\beta/[w+600].
\]
On crossing this threshold the clique permanently loses eligibility, retaining its active status and long lists. Loss of eligibility cancels only the ticket requirements into this clique. Since initial ticket degrees in this phase may be only $d_Q$, use low threshold $d_Q$ and maintain at least $d_Q/2$.

\head{Replies}
On a right clique request first use an internal right neighbor low into this clique, then apply the low-ticket rule if eligible, and then the long-list rule. For remaining right clique requests try $S'$ first, on a miss choosing internally and avoiding both low-degree neighborhoods and the low-ticket neighborhoods still monitored here. Pair requests in $S'$ within $S'$. For requests in $U$ try $U$ first, on a miss taking a neighbor in any clique in use. Only ordinary low-degree priorities and misses initiated in $U$ count as forced deletions. Charge $H_Q$ only for actual deletions in $Q$.

There are $O(k_1m)$ forced deletions, since $U$ increases only at retirements and its own misses between them are bounded within the same level-$h$ group. The preceding low-degree tracing, voluntary list choices and individual random loss estimates for tickets apply. In particular while a clique is eligible, forced deletions there number at most the current $d_Q/u^{200}$. Each surviving ticket still has incoming degree at least $d_Q/2$. There are at most $O(k_1l\ell)$ low-ticket cancellations, so more than $9N/10$ ordinary copies remain and the first condition has strict expansion.

\head{Mass}
Ordinary right clique requests missing $S'$ total at most $l$. Long-list pairs and right replies using $S'$ cost nothing in $X$. Retirements cost at most $2k_1M$ and forced deletions and misses cost another $O(k_1m+l)$. Hence $X\ge k_1D/3$. All cliques losing eligibility have total size at the respective times of loss at most
\[
 [w+600]\sum_Q H_Q=O(k_1m[w+600]).
\]
This is much smaller than $k_1D$, so the right cliques cannot all disappear. At $|S'|<l$ the eligible cliques in use have total size at least $k_1D/4$.

\subsection{Phase three. Tickets at several levels}\label{sec:layer-tickets}

\head{Construction and uniform bounds}
Introduce a further system within each level-$h$ group. Set
\[
 d_*=h/2+5000,\qquad J_*=[d_*],\qquad R_*=[2000].
\]
The ticket levels are the integers $0\le a\le d_*$. Level $a$ has $N_a=[h+a+1000]$ tickets. Each ticket below the top level has $u$ children at the next higher level. Every vertex takes $R_*$ independent uniform draws with replacement from the top level, retaining their indices. Project each draw to its ancestor at every lower level. This gives $R_*$ \emph{narrow tickets} per level, with repetitions. Also draw $[a+1200]$ \emph{wide tickets} independently at each level, without replacement within that sample. Join two vertices if a narrow ticket of one equals a narrow or wide ticket of the other at a common level. The total pair probability is at most
\[
 \sum_{a=0}^{d_*}\frac{R_*^2+2R_*[a+1200]}{N_a}\le[4000-h].
\]
The two density parameters for narrow and wide incidences are, respectively,
\[
 \nu_a=[1000-h-a],\qquad\pi_*=[200-h].
\]
For either count, with corresponding parameter $\theta$, every set $E$ of tickets and set $W$ of vertices satisfy
\begin{equation}\label{u-eq:F1}
e(E,W)\le10\theta|E||W|+10(|E|+|W|)\ell .
\end{equation}
If $\theta\min(|E|,|W|)\ge[50]$, also require
\begin{equation}\label{u-eq:F2}
e(E,W)\ge\theta|E||W|/2 .
\end{equation}
At any fixed level the projected narrow draws are still independent and uniform. For wide tickets use the deviation bounds for sampling without replacement. The proof in \us{1} imposes both estimates simultaneously.

Write $j$ for the number of main cliques and choose the smallest nonnegative integer $a$ with $j\le[a]$. Use this system only while $j\le J_*$. Each main clique has size at least $j[2h+80000]$, and there is a separate clique $H$ of size greater than
\[
 G_0=[3h/2+60000].
\]
Set
\[
 \lambda_j=j[h+30000],\qquad \sigma=[6000].
\]
At a fixed ticket level $b$, let $n_\gamma$ count all narrow occurrences of $\gamma$ in $H$ and let $v_\gamma(Q)$ count wide holders of the same ticket in main clique $Q$. Put
\[
 z_\gamma=\min(1,n_\gamma/\sigma),\qquad
 r_\gamma(Q)=\min\left(1,\max\left(0,\frac{v_\gamma(Q)-2\lambda_j}{2\lambda_j}\right)\right).
\]
Let $r_\gamma$ be the minimum of $r_\gamma(Q)$ over all main cliques. Call vertices in main cliques and the right pool $U$ that have not been set aside as owners ordinary. Write $\gamma_i(x,b)$ for the projection of ordinary vertex $x$'s $i$th narrow draw at level $b$. Define
\[
 W_b(x)=R_*^{-1}\sum_i r_{\gamma_i(x,b)},\qquad
 F_b(x)=R_*^{-1}\sum_i\min(z_{\gamma_i(x,b)},r_{\gamma_i(x,b)}).
\]

\head{Counting low scores}
For a main clique $Q$ at any one level, fewer than $[h-100]$ tickets have $v_\gamma(Q)<4\lambda_j$. Indeed applying \ue{F2} to that many tickets and $Q$ gives mean holder count at least $\pi_*|Q|/2\ge j[h+80200]/2>4\lambda_j$. At any level $b$, fewer than $[h+b-100]$ tickets have $n_\gamma<\sigma$, also by \ue{F2}. The first bound on low tickets holds even historically in a dyadic interval $z\le j<2z$ for a level and a main clique. Use the last vertex set while the clique is a target and the largest threshold in the interval. Two final deletions have negligible effect. The argument for $H$ is the same. Moving ordinary vertices to the pool does not affect the count. For a target withdrawn during the interval use its last time before withdrawal.

While the current level is $a$ there are at most $[a]$ main cliques involved. The combined set of low tickets has size below $2[h+a-100]$ per interval, and the extra factor $O(\ell)$ for the historical union over intervals is harmless. By \ue{F1} fewer than $[h+a]$ vertices ever have $F_a(x)<1-u^{-10}$. Otherwise take this many as $W$. Their narrow draws hit the low ticket set at least $[1990]|W|$ times, contradicting \ue{F1}. This bound holds also for $W_a$. Vertices need not be low at the same time. When some are set aside as owners on activation use separate counts before and after that change.

\head{Choosing a level for each vertex}
On first activation handle the ordinary vertices with $F_a(x)<1-u^{-10}$ separately as below. Others start at the current $a$. Thereafter whenever $a$ drops check $W_a(x)$ at the new level for every surviving ordinary vertex. If $W_a(x)\ge1-u^{-10}$ switch to the new level. Otherwise retain the old level. Moving from a main clique to the pool does not change a vertex's level. No new ordinary vertex joins. The system has already stopped when $H$ as a whole goes to the pool.

Write $b(x)$ for the level in use. On switching, $z$ for each index cannot decrease, as all occurrences of a child count for its parent. Therefore
\begin{equation}\label{u-eq:F3}
F_a(x)\ge F_{b(x)}(x)-(1-W_a(x))\ge F_{b(x)}(x)-u^{-10},
\end{equation}
where the right side uses the value before switching. Crucially, fewer than $[h+a]$ vertices retain a higher level at this check. Even counting every one of them separately, in each dyadic interval the historical number satisfying
\[
 F_{b(x)}(x)\le1-u^{-5}
\]
is $O(z[h+1])$. Indeed an interval meets at most two current levels and $[a]\le2zu$. If activation is partway through the interval, start counting there.

\head{Sharing the damage on a request in $H$}
One request in $H$ may touch many ordinary vertices with low $F$. Deleting just one might leave the others without enough narrow occurrences. We restrict how many times a ticket may be used for protection, counting indexed draws, and keep a cumulative count of contacts for each vertex.

Fix a level $b$. When a vertex first has $F_b(x)\le1-u^{-5}$ while using that level, present its $R_*$ \emph{indices}. Each vertex is presented at most once per level. Fewer than $4[h+b]$ vertices are ever presented there. Use the low-score count while the current level is $b$. After leaving that level fewer than $[h+b]$ vertices still use it and no new vertex will switch to it.

On or before first presentation we can permanently retain at least $(1-u^{-30})R_*$ indices per vertex, using each ticket at most $C_0=[1200]$ times across retained indices. To see this take any $s_0\le16[h+b]$ vertices. View indices as separate elements and ticket names as colors. First cap each color at $\lfloor C_0/2\rfloor$. The set $D'$ of tickets reaching this cap has size at most $3s_0[800]$. By \ue{F1} with $\nu_b=[1000-h-b]$, their total occurrences are at most
\[
 30\nu_b s_0^2[800]+10(1+3[800])s_0\ell<s_0[1850].
\]
The total after capping is at least $s_0R_*(1-u^{-150})$.

Call a color old as soon as it occurs at least $\lfloor C_0/2\rfloor$ times in all indices of processed rows and rows pending in the current batch. For a new unprocessed presentation, start a batch with that row. Add unprocessed rows hitting the current old colors at least $R_*u^{-60}$ times, one at a time, updating old colors until no addition is possible. Each extra row increases the half-cap total by at most $(1-u^{-60})R_*$. If $s_1$ of $s_0$ processed or pending rows were added this way,
$s_1R_*u^{-60}\le s_0R_*u^{-150}$. Stopping at a first possible crossing of $16[h+b]$ excludes it since fewer than $4[h+b]$ rows were actually presented.

In assigning indices drop only colors already old before this batch. The previous stopping rule means each row loses fewer than $R_*u^{-60}$ indices, with at least half capacity remaining per other color. Use integral flow, from the source to each vertex with capacity $\lceil(1-u^{-30})R_*\rceil$, from the vertex to each ticket with capacity the number of remaining indices drawing it, and from tickets to the sink with residual capacities. For any $s$ vertices of the batch the capped total is at least
\[
 sR_*(1-u^{-150}-u^{-60})\ge s\lceil(1-u^{-30})R_*\rceil .
\]
This is the cut condition. At termination of integral augmentations the reachable set gives a cut of capacity equal to the flow, so all demands are met. This allows repeated draws of one ticket by the same vertex.

Start each ordinary vertex's contact count $c_x$ at zero without resetting at level changes. A request in $H$ contacts a currently low ordinary vertex if they have a common narrow ticket at the level used by that vertex and one of its corresponding indices is retained. The requester has $R_*$ indices per level and each ticket supplies at most $C_0$ retained indices. Thus at most
\[
 M_*=(d_*+1)R_*C_0\le[3201]
\]
vertices are contacted in a round. If there is a contact use a contacted vertex with maximum $c_x$ as reply and add one to each other contacted vertex's count. The common narrow ticket gives the edge. As in \us{13}, $\sum_x\exp(c_x/(2M_*))$ does not increase. Thus $c_x\le2M_*\ell$ for every survivor. Take the potential on all ordinary vertices from activation, with none joining later. Handle requests making no contact by the other rules.

Fix a continuously low vertex in an interval without changing its level. Even losing all unretained indices costs at most $u^{-30}$ in the average. A direct request in $H$ damaging any of the remaining indices gives a counted contact. Each such loss is at most $R_*/\sigma$ in the average, for a total at most
\[
 2M_*\ell R_*/\sigma\le u^{-790}.
\]
This applies only to direct requests in $H$. Below we deal separately with members of $H$ used as low-degree replies, voluntary internal choices, and positions used by the last members of $S'$.

\head{Three deletion estimates}
For degrees into a main clique use the level-$h$ layer, the present ticket edges and completeness within each original right clique. Always exclude the vertex itself.
\begin{enumerate}
\item If $y\in H$ has degree at most $\lambda_j$ into a main clique, deleting $y$ costs nothing in any ordinary vertex's $F_{b(x)}$. Indeed for each narrow ticket of $y$ the wide holder count in that main clique is at most $\lambda_j$, so $r_\gamma$ is already zero. If the requested main clique vertex is also deleted only this latter deletion needs to be counted.
\item Deleting one main clique vertex costs at most $1/(2\lambda_j)$ in each $F_{b(x)}$. Deleting a vertex of $H$ outside the first rule costs at most $R_*/\sigma$. Dropping an entire main clique as a target or decreasing $\lambda_j$ cannot lower the protected scores.
\item In a dyadic interval, voluntary choices in a main clique can avoid the wide holders of all tickets at all levels with $v_\gamma(Q)<4\lambda_j$ and the low-degree neighborhoods in the clique. The historical union of these vertices has size at most
\[
 O\bigl((d_*+1)[h-100]\cdot z[h+30000]+mz[h+30000]\bigr).
\]
Start the first term when a ticket first becomes low and the second when an ordinary degree first becomes low. There are fewer than $m$ low vertices by \us{1}. We may use the interval's largest threshold. Voluntary choices in $H$ can avoid narrow holders of all tickets with $n_\gamma<\sigma$ at any level. Their historical union is $o([3h/2+12000])$ by summing $[h+b-100]\sigma$ over levels.
\end{enumerate}
The first priority for ordinary vertices below is to use the corresponding low-degree or low-$F$ vertices. This lets us count ordinary forced deletions together. Positions chosen on owner requests require the additional time-interval estimate \ue{23}.

\subsection{Phase three. The number of cliques and reservations}

\head{Initial partition}
Now $|S'|<l$. The right cliques still in use are the \emph{main cliques}. Their number $j$ starts at $j_0\le k_1$. From now on count only their current vertices in $V$. Write $O$ for the long-list owners and put
\[
 p=[3h/2+90000],\qquad D_1=[2h+80000],\qquad T_z=z[h+92000].
\]
If the left clique was empty initially, enter this phase directly with $k_1=j_0=k_0$ and $U=S'=\varnothing$. When $S'$ is empty skip all operations involving separate cliques.

Otherwise assign distinct ordinary tickets to the nonanchors in $S'$ by the first condition. Each anchor uses its private copy. Each underlying ticket is used at most twice. Color the vertices in each main clique independently and uniformly with two colors. We can put at least a third of every current level-$h$ neighborhood of an internal right vertex in each main clique, and a third of each long list, in the first color. At the same time at least a third of the incoming holders of each chosen ticket in each eligible main clique have the second color. For long lists keep only the first color and trim to $\lfloor P/10\rfloor$. Use the same truncation when the actual partition is unnecessary.

In each eligible main clique $Q$ we can give every member of $S'$ a private set of
\[
 p_Q=\lfloor\beta/[w+4000]\rfloor
\]
positions in the second color using incoming holders of its ticket. Indeed each ticket has at least $\beta/(6[w+400])$ choices. By the incoming incidence upper bound and the proof of \ue{A}, for at most $l$ copies it suffices that the individual count dominate $\pi l p_Q+(p_Q+1)\ell$, allowing a factor two for copies. The displayed parameters suffice. No edges between positions in distinct cliques are needed here.

From these positions in $Q$ we can select $\lfloor p_Q/p\rfloor$ disjoint \emph{separate cliques}, each consisting of exactly $p$ positions per member of $S'$, all within one original right clique. Select only as many as needed below. Each main clique vertex still has initial degree at least $\lambda/6$ into each other main clique. Between parts of one original right clique use completeness. Each main clique still has size at least $M/3$. There are enough separate cliques since $p_Q\gg p$ and
\[
 \sum_{Q\ {\rm eligible}}\lfloor p_Q/p\rfloor\ge k_1D/(16p[w+4000]).
\]
This selection takes place only once.

\head{How many to keep}
Use dyadic intervals $z\le j<2z$ for powers of two $z$. At the start of each interval with $j>J_*$ keep
\[
 c_z=\lceil T_z/p\rceil
\]
separate cliques. When $j$ first drops to $J_*$ or below, keep only one, called $H$. If $j_0\le J_*$ select only one initially. These quotas are necessary while $S'$ remains. If $S'$ empties before the choice of $H$, release all separate cliques. If $H$ has been chosen, move it into $U$ only when its size is at most $G_0$, at which point $S'$ must be empty. Stop the ticket system of Section~\ref{sec:layer-tickets} when $H$ moves.

While $j>J_*$, if main clique low-degree priority uses at least $p/(100\ell^2)$ vertices from a separate clique during the current interval, release that clique immediately. At interval changes and selection of $H$ only reduce the quota. Do not replenish retained positions. Releasing a clique moves its remaining vertices together into $U$, cancelling the lists of $S'$ there. Adjust one main clique at a time and finish the resulting separate clique adjustments before handling the next main clique. Charge releases at interval changes to the preceding interval. Monitor degrees to all main cliques for every vertex of a separate clique throughout, including after entry to $U$. Monitor the reverse protection only when a separate clique is the target of the system of ticket levels.

\head{Activation and new owners}
When just $H$ is first retained, choose levels for ordinary vertices as in Section~\ref{sec:layer-tickets}. Those with $F_a(x)<1-u^{-10}$ become new owners $E$ and are removed from their main cliques or $U$. Stop monitoring them as ordinary vertices. The initial count gives
\[
 |E|<[h+a]\le[3h/2+5000].
\]
Give each a list of
\[
 P_1=[3h/2+20000]
\]
neighbors in every main clique. Allow arbitrary overlap between owners, so multiplicity is at most $|E|$. When arriving from the previous range, $j=J_*$ and each has degree at least $\lambda_{J_*}/2$ into every main clique by the preservation estimate below. Use completeness in its own former clique. If $j_0\le J_*$ we have the initial margin $\lambda/6$. Both are much larger than $P_1+|E|$. Separate these new lists from the long lists by two-coloring. First take four times the required number of new positions, retain $P_1$, and trim the long lists to $\lfloor P/50\rfloor$. The colors do not change clique membership. When a main clique is withdrawn, cancel the new owners' lists in that clique only. Withdrawal of $H$ leaves these lists in force.

Extracting $E$ costs at most $|E|$ extra deletions. If $j_0<J_*$ then $|E|\le j_0[h+1]$. Its cost in main clique degrees and in $F$ is therefore negligible compared with $\lambda_j$ and $u^{-10}$, respectively. Check main clique sizes immediately after extraction. Until these checks are finished a clique affected by this operation may be up to $|E|+2$ vertices below $jD_1$, which is covered by the slack in the density estimates.

\subsection{Compression and exit}

\head{Adjustments and replies}
Whenever a main clique drops below $jD_1$, retire it early into $U$, cancelling its new-owner lists, and recompute $j$. If $|U|<m$ and $j\ge3$, take a smallest main clique. If it has no original long-list owner, retire it into $U$ as an ordinary retirement. If it does, play another round. When $|U|<m$ and $j\le2$ end this phase. Recheck after each adjustment and use the preceding rules for separate cliques. We verify that a clique with a long-list owner cannot retire early and the last main clique cannot be lost.

For each main clique check the degrees of all internal right vertices outside it, including vertices in separate cliques. Call a vertex low in degree at most $\lambda_j$. While the ticket levels are in use also test ordinary vertices for $F_{b(x)}(x)\le1-u^{-5}$. A deletion threatens a low-$F$ vertex if deleting the requested vertex alone could lower a narrow or wide count still contributing below its upper cutoff. Include equality and the crossing margins detailed below. The requested vertex itself leaves the source set. All required reply edges are among the specified edges.
\begin{enumerate}
\item On a main clique request first use a neighbor low into this clique or an ordinary low-$F$ vertex threatened by the deletion, choosing freely between these priorities. On a request in $H$ first use an ordinary low-$F$ vertex by the contact rule. These priorities count as forced deletions.
\item Next service original long lists and new lists in the main cliques. On a request at an original owner take a uniform surviving position in its list, avoiding low-degree neighborhoods in that clique and the wide holders of low tickets at all levels as above. On a request at a new owner take a uniform surviving position of its list in any main clique, without exclusions. On a request at a position use the maximum-damage rule of \us{13}, counting separately for the two classes.
\item For other main clique requests try $U$ when $|U|\ge m$. On failure or with a small pool choose internally with the exclusions for an original owner request. First take a legal free vertex and, when forced, choose uniformly from all legal live list positions. For a request in $U$ try $U$ first. On failure take a neighbor in any main clique, counting this as forced.
\item For remaining requests at positions in separate cliques use the corresponding owner in $S'$. Pair requests in $S'$ internally while possible. The last member takes one of its positions in any separate clique. Release all an owner's positions in separate cliques upon departure. For a free request in a separate clique take a legal free vertex there first. Failing this take a position from a least-charged list among lists with legal positions. In $H$ avoid the low narrow ticket holders described above. Other separate cliques have no exclusions.
\end{enumerate}

\head{Counts in a dyadic interval}
While $z\le j<2z$, fewer than $m$ vertices ever become low in degree into each main clique. Use the largest $\lambda_j$ of the interval and the last target set in the lower density bound of \us{1}, since $zD_1\gg[h]z[h+30000]$. The historical low-score count for the ticket levels is $O(z[h+1])$. There are only $O(z)$ additions to $U$ in this interval since there are also $O(z)$ separate cliques. Between additions, main clique requests miss a large pool at most $m$ times and pool requests miss the pool at most $2m$ times. Hence these misses and forced deletions total $O(z[h+1])$ in the interval. Even from the start of this interval through all later compression their total is $O(z[h+1])$ by geometric summation. The one-time extraction of $E$ has this order as well.

For $j>J_*$ we have $T_z/p\ge[7000]/2$. At most
\[
 O(z[h+1]\ell^2/p)=o(T_z/p)
\]
separate cliques are cancelled through forced deletions per interval. Thus enough remain for the next interval or the choice of $H$. For a surviving separate clique the cumulative forced losses in its preceding intervals total $o(p)$. After the choice of $H$ all forced deletions total $O(J_*[h+1])=o(p)$.

When an internal choice in a separate clique must charge a list, every surviving list has legal positions. Stop at the first possible drop below half a list. Even then the whole set to avoid is much smaller than $p$. Between forced charges a list must be released or the later free request must previously have been in the set to avoid. The latter cases total fewer than $[3h/2+12000]$. For the rest use least charge. Even charging all the extra cases to one list would cost $o(p)$. More explicitly, a surviving list's cumulative charge is at most the average among surviving lists plus one. Least charge keeps the spread at most one. Deleting a list increases the average by at most the reciprocal of the remaining count. Ordinary charges occur at most once between successive releases, contributing a harmonic sum to the average. Each extra charge increases it by at most one. Thus all lists retain at least $p/2$ positions. When $H$ reaches $G_0$, no member of $S'$ remains.

\head{Both classes of lists in the main cliques}
Count separately between assignments, colorings and fixed-factor truncations. Multiplicity divided by original length is at most $1/[1000]$ and $1/[15000]$ for the long and new lists, respectively, still small after the constant factors. A long-list owner taking a position avoids at most
\[
 O\bigl((d_*+1)m[h+10][h+30000]\bigr)=o(P)
\]
vertices. A new owner has no exclusions. The rules of \us{13} and \ue{23} give losses of smaller order than length for same-class owner and position requests. Other forced losses for long lists total $O(k_1[h+1])=o(P)$. For new lists count only from activation, giving at most $O(J_*[h+1])=o(P_1)$.

In a size interval $t\le\beta<2t$ write $j'$ for the largest main clique count there. Then $2t\ge j'D_1-2-|E|$. By Section~\ref{sec:layer-tickets} and the low-degree count the historical exclusions for voluntary choices in this clique number
\[
 O\bigl(\ell(d_*+1)m j'[h+30000]\bigr)=o(t/[1000]).
\]
At interval start there are at most $O(t/[900])$ owners with lists here. A forced uniform choice from list positions has at least $t/2$ possibilities. Before a repeat a list must be released or the request must have been in the historical exclusions. For initial length $P'$ equal to $P$ or $P_1$, conditional hit probabilities in this interval sum to at most
\[
 O\bigl((1+t/[900])\min(1,2P'/t)\bigr).
\]
If this list survives in the clique then $2t$ is at least a fixed fraction of its initial length. The proof of \ue{23} over all size intervals bounds losses by $o(P')$. Again stop at the first possible failure to retain half the starting length of the current phase. We conclude that long lists retain at least $P/200$ positions and new lists at least $P_1/2$. A main clique with a long-list owner cannot retire early.

\head{Preserving degrees and $F$}
Trace a low degree from its last time at threshold or from entry to the strategy, with $j'$ main cliques at that time. Forced deletions and extraction of $E$ cost $O(j'[h+1])$ in all. Apart from two extra vertices at the low crossing, while low every ordinary request capable of damage triggers priority. Voluntary choices and long-list owner replies avoid this neighborhood. For new owner replies apply \ue{23} to the starting neighborhood, losing its size times $O(u^{-15000})$ plus $O(\ell)$. Thus degrees are always at least $\lambda_j/2$. The threshold $\lambda_j$ cannot increase at a change of count and the initial $\lambda/6$ suffices. Check degrees only into main cliques still serving as targets.

Trace $F_{b(x)}(x)$ similarly within each dyadic interval and each interval of constant personal level. On the main-clique side forced deletions and extraction of $E$ have total impact $O(z[h+1]/\lambda_j)$. Using a member of $H$ for main-clique low-degree priority cannot lower the current score. The only other voluntary damage to $H$ that must be charged is one position taken by the last vertex of $S'$, costing at most $R_*/\sigma$. During a low-$F$ interval, a request in a main clique which could lower the score triggers priority. For requests in $H$ the retained indices and contact estimates add at most $u^{-30}+u^{-790}$ per interval. Include in all exclusions and triggers narrow counts up to $\sigma+R_*$ and wide counts up to $4\lambda_j+1$ so the step crossing a cutoff is covered. The historical bounds have room for these margins. While $F$ is low, voluntary choices and long-list owner replies do no damage to it.

For replies to new owners, fix a ticket of the level used and a main clique. After the wide count first drops to $4\lambda_j+1$ or below in this interval, at most
\[
 O(u^{-15000}z[h+30000]+\ell)
\]
of these holders are lost to such replies. This follows from \ue{23} simultaneously for all times, tickets and main cliques. Earlier choices cannot lower the truncated term.

It is important to take the minimum defining $r_\gamma$ without summing losses across main cliques. Fix the starting lower bound for each ticket. In each main clique, once the wide count could lower this bound, use the last display and the forced losses in this clique. The bound is uniform in the clique. Thus for the minimum deduct it only once per ticket, divided by the smallest $2\lambda_j$ of the interval. There is a further point when the low-degree priority deletes $y\in H$. Each narrow ticket of $y$ already has $r_\gamma(Q)=0$ in some main clique $Q$. Even if $Q$ is later withdrawn, count the ticket as damaged for the rest of the interval. Its contribution at the start is at most the allowed error just computed, since the same wide-count estimate holds until the value reaches zero. For each index witnessing such a deletion use the main clique giving zero at the first such deletion. For any other index use the clique attaining the final minimum. Either way a single clique's bound suffices. Now average over the indices.

Allow once more for the step crossing the low threshold. All dyadic intervals and all switches in \ue{F3} cost $o(u^{-5})$ in total. Thus after activation we always have
\begin{equation}\label{u-eq:F4}
F_{b(x)}(x)\ge1-2u^{-5}.
\end{equation}
For clarity, while a ticket is saturated a hit not triggering priority can at most reduce its count to the edge of saturation. For its decrease below the starting value begin at the last saturation. Equivalently on main clique requests during a low-$F$ interval one may always trigger priority when the requester holds the corresponding wide ticket, regardless of saturation. Continue to use exactly the retained-index rule in $H$. The priority count is unchanged.

\head{Net mass}
Set $X=V-|U|-|O|-|E|+m$, with $E$ empty before activation. The initial separate cliques have total size at most $l(T_z+p)$ or $lp$, negligible compared with $k_1D$. Hence $X\ge k_1D/4$. At entry with no left clique, the same follows from the initial clique sizes and multiplicity. Since $j_0\le k_1\le[h+10]$,
\[
 X/\Phi(j_0)\ge[w+h/2+260000].
\]
Before an ordinary retirement $|U|<m$, $|O|\le200V/[1000]$ and $|E|\le[3h/2+5000]$. Assume up to the current point that $X/\Phi(j)\ge[w+h/2+250000]$. The smallest main clique has size at most $(1+O(1/[900]))X/j$. Thus relative to \ue{B} an ordinary retirement costs an extra factor $1-O(1/(j[900]))$, with product $1-o(1)$. If we wait because a smallest clique has an original long-list owner, all main cliques have at least $P/200$ vertices and $X/\Phi(j)\ge[w+h/2+260000]$ again. Restart just before the last such reply.

In an interval early main clique retirements cost $O(z^2D_1)$ in net mass. Forced deletions, extraction of new owners and main clique requests missing a large pool cost another $O(z[h+1])$. Outside waiting, main clique replies using the pool, internal pool replies and list pairs cannot decrease net mass. Neither can internal separate clique replies or replies involving $S'$. While $j>J_*$ all separate clique cancellations in the interval cost at most $2lT_z$. Since then $z>J_*/2$,
\[
 lT_z/z^2=O(\ell[w+h/2+87000]).
\]
Once chosen, $H$ moves to $U$ only once, at size at most $G_0$. All these costs divided by the corresponding $\Phi(j)$ and summed over intervals are $o([w+h/2+250000])$. Here $w\ge3h/2$ controls the term in $D_1$. Test the loss of the last main clique with the denominator before its proposed retirement. This rules out both a first breach and loss of all main cliques. Since each round deletes two vertices, we reach $|U|<m$ and $1\le j\le2$.

\head{Final assignments}
Retain one list in a main clique for each original and each new owner. If no $H$ remains, give each vertex of $U$ any $[h+10000]$ neighbors in one main clique, with multiplicity at most $m$. With one clique use triples and with two apply Section~\ref{sec:two-short}. If $H$ remains and there is just one main clique, handle $U$ likewise and retain the private lists of $S'$ in $H$. This is again a two-clique case. Different classes can first be separated by random coloring.

Suppose $H$ and two main cliques remain. The original and new owners on the main cliques and $S'$ on $H$ have lists as in \ul{T}. By \ue{F4}, for each $x\in U$, at least half its indices at level $b(x)$ simultaneously satisfy
\[
 n_\gamma\ge\sigma/2,\qquad v_\gamma(Q)\ge3\lambda_j
\]
in both main cliques. At each personal level assign distinct qualifying tickets to the vertices using that level. If $t\le m$ vertices had fewer than $t$ such tickets in their union, \ue{F1} applied to these vertices and tickets would give at most $10[1000-h-b]mt+20t\ell<tR_*/2$ incidences.

Use the tickets to give each vertex $60$ distinct narrow holders in $H$ and $P_0$ distinct wide holders in each main clique, with $P_0$ as in \ul{F}. To check simultaneous assignment across levels, suppose $t$ tickets at one level in $H$ have fewer than $60(d_*+1)t$ neighbors. By \ue{F1} and $t\le m$,
\[
 t\sigma/2\le600(d_*+1)[1000-h-b]mt+10(1+60(d_*+1))t\ell ,
\]
a contradiction. This argument includes repeated draws. In a main clique replace $60(d_*+1)$ by $P_0(d_*+1)$ and use wide density $[200-h]$ and the bound $3\lambda_j$. Checking $d_*+1$ times the demand per level suffices to combine them. These are exactly the three sets of positions in \ul{F}. Sharing the ticket gives every required adjacency. This proves \ul{M}.
\end{proof}

\head{Allowing a few left loose vertices}\label{sec:left-extra}
When the left clique in \ul{M} is nonempty, allow also a set $I$ of fewer than $l$ left loose vertices in the level-$w$ group, each with at least $[5h+500000]$ neighbors in $A$. The following changes suffice.

On a left clique request handle anchor cancellations first. If still unanswered use a left loose vertex before the other rules. On a request at a left loose vertex use an adjacent nonanchor. In ordinary choices inside the left clique first avoid the neighborhoods of surviving left loose vertices. Every request touching one of these neighborhoods triggers an anchor operation or loose-vertex priority. An ordinary forced hit exhausts the available nonanchors outside these neighborhoods. Before another such hit a loose vertex must leave or anchor status must change. There are $O(l+N)$ such operations. Misses initiated by $F$ total $O((k_0+1)l)$. Failed trials requiring a violator and first tight-set replies have the old bounds. At most $N$ anchors are assigned. Hence each surviving left loose vertex loses usable degree at most
\[
 O(l+N+(k_0+1)l+s+l_2)=o([5h+500000]).
\]
Replies involving left loose vertices add at most $l$ losses to the left size estimate. By $k\le[h+10]$ and $w\le2h$ these vertices are gone by $|A|\le R(k)$, leaving phases two and three unchanged.

Only the small-pool exit can still have left loose vertices. With no right clique first give the pool vertices their twelve positions, then assign twelve positions in $A$ per left loose vertex, using degree much larger than $24l$. With one right clique make the left loose vertices owners with $[w+1000]$ neighbors in the left clique and multiplicity at most $l$. Use the same two-clique list rules at height $w$ until all owners depart or a clique falls to $40l$. Multiplicity divided by length is again below $u^{-20}$ for these left lists. A clique at this threshold has no lists left. The trials and combination are as before.

\section{One-sided exits and the edge count}\label{u:19}
\subsection{High parents and the middle stage}

\head{Entry}
For the one-unit exit from the root stage use $w=3d$. At all other one-sided exits use the height $w$ of the original parent on the surviving side. Here $h=d$. Write $E'$ for loose vertices outside the parent and $U$ for pool vertices inside it. Cancel the checks and restore the active mass of all small cliques. Frozen, temporary and standby vertices are in blocks still active, since otherwise they would have been released to the pool. They are therefore all inside the parent.

At a marking exit return standby and temporary vertices to their blocks. Of the frozen positions return only those actually selected below, moving the rest into $U$. In the other cases put all separately held vertices into $U$. At the root exit we have only the individual clique degree bounds. Merge the active vertices of each level-$d$ group into a block, adding degrees with height $d$ within the group. Put blocks below $[S+w+d+278]$ into $U$. This last step at the root costs at most $2[S+2w+278]$. By \ue{18},
\[
 |E'|<2L,\qquad V-|U|-|E'|\ge[S+2w+294].
\]
At the marking exit the vertices returned to each block are an $o(1)$ fraction, as checked below for frozen positions. All these vertices already had individual protection, so in the applicable cases of \ue{17} we need only replace the two in the last denominator exponent by three.

For $S_0/2<w\le3d$ every vertex has the relative base-degree bound into every block at the actual height. Apply \ul{H3}. For $2d<w\le S_0/2$ proceed as follows.

\head{The remaining middle heights}
For $2d<w\le S_0/2$ a block of height $h$ starts with $\beta_0\ge[S+w+h+280]$. Give each outside vertex $P_B=\lfloor\beta_0/[T+10]\rfloor$ private positions there by the argument of \us{14}. We have $P_B\ge[T+R_0+269]$ and $\beta_0/[T+10]\gg[w+2h+200000]$. Put
\[
 X=V-|U|-|E'|+2L+J_w .
\]
Use blocks as units, with ordinary retirement of a smallest block whenever $|U|<J_w$ and at least three remain. Stop with one or two and a small inner pool. In each interval $z\le j<2z$ reset the block counters. Retire a block early and cancel its lists whenever at least one of the following conditions holds
\[
 \beta<[S+275+2h],\qquad R_B>\beta/[w+10],\qquad
 z\ge[T-w]\ \text{and}\ R_B>\beta/[T+20].
\]
On a block request first use a neighbor in the parent low into this block at $\beta/[k_B(x)+3]$. Next handle owners and positions by pairs. Otherwise try the inner pool, taking an internal active neighbor on a miss. Charge $R_B$ for actual deletions there in low-degree rounds and misses. There are $O(zJ_w\ell)$ such rounds in an interval. After division by $\Phi(j)$ the cost of exceptions and early retirement is
\[
 O([S+275+2h]/z)+\Os(2w+20).
\]
Use $z\ge[T-w]$ for the stricter counter. Initially $j\le[w-h]$, and $2w\le S_0$. By \ue{B} and since owner rounds do not decrease $X$, we have $X/\Phi(j)\ge[S+290+2h]$ throughout.

All intervals with $z<[T-w]$ give $\Os(T)$ exceptions in all. Larger intervals have the stricter counter, so surviving lists retain at least half their length. For an internal vertex continuously low from size $t$, exceptional losses are $O(\ell t/[w+10]+\ell)$ and owner rounds number at most $2t/P_B$, since each surviving owner has a list in this block. This preserves degree at least $\beta/[k_B(x)+4]$ and justifies the fallback.

At stopping assign $p=[w+2h+200000]$ positions per owner per block, including inner pool vertices as new owners. The outside lists suffice. Split the fewer than $J_w$ inner pool vertices by height. Use \ue{A} outside a block's group up to $J_k$ sources and individual degrees inside up to $J_h$. For more use (a). Inside the group actual heights between leaves may be below $h$, but individual degrees suffice since $w+2h\le S_0$ implies
\[
 J_hp\ll[S+275+2h]/[h+4].
\]
Also $J_wp\ll[S+275+2h]$ and $p\ll[S+275+2h]/[w+4]$. These estimates allow $4(T+1)$ times the demands separately before combining. Apply \ul{smallheight}.

\subsection{Lists and the color partition at a final-stage exit}
\head{Before marking}
Suppose $d<w\le2d$. First consider an exit during deferral, including the case of no marking at any level. Give each outside vertex $[K_w+610000]$ private positions in every block. Within the common level-$g$ group use \ue{17} and \ue{A}, splitting by actual height. Since $\beta\ge[T+K_w+R_0+280]$ and there are at most $2L$ outside vertices, we may check $4(T+1)$ times the demand per class. A vertex of $E$ has $[S+g+285-k]$ base neighbors in any large clique for its height $k\ge g$. By $K_w\le4d$ and $g>3d$,
\[
 4(T+1)\bigl([K_w+610000]\,2L/[k]+[K_w+610000]\ell\bigr)
 =o([S+g+285-k]).
\]
Check the same multiple of these demands before combining.

\head{During marking}
Recall $P(w)=\max(3d,w+3d/2)$. Give each outside vertex a list in every block of length
\[
 p_*=[P(w)+610000].
\]
Each list uses one color from one alphabet, possibly different for different owners. We allow multiplicity $[3d+5000]$.

For $E$ and vertices of the surviving side first assign $[P(w)+d+620000]$ positions, then take a most frequent free color. For $E$ the absolute degree into a surviving large clique suffices since $g>2d+w$ implies $g+d\ge P(w)+d$. Separated vertices of the same side have $[S+276]$ neighbors, also enough. Split the classes by actual height and apply \ue{A} to batches of at most $[d]$ vertices, with height at least $d$. This gives private positions within batches with total multiplicity below $[3d+4]$. For the opposite old roster use the live frozen lists in the block, with at least $[P(w)+d+R_0+70]/2$ positions by \us{9}, and again take one free color. At most $2Lp_*$ frozen positions are actually returned to the block, which is $o(\beta/u^{100})$ since $4d+P(w)\le6d+w$. For the temporary vertices of \us{9}, count the second kind of record at its current marking length and designated vertices separately by their global count. This too gives $o(\beta/u^{100})$.

For type 1 and type 2 vertices in the opposite level-$3d$ parent, make the following choices per block.
\begin{enumerate}
\item For ordinary rows without records, records of the second kind and $B^2$ rows use a live reservation if marked and the current score otherwise. The length exponent is at least $P(w)-2$ in each case, using the height at designation for a marked pair.
\item For a $B^1$ row use the actual exponent at designation if marked and the current actual exponent otherwise. If at least $P(w)-2$, proceed as in the first case. Otherwise use $A^1$. By the auxiliary-row argument at the end of \us{9} there is no shortfall, and the $A^1$ exponent is at least $K_w$.
\end{enumerate}
Live reservations are disjoint and each has a single color. In the remaining cases the score is at least $a_w/2$. For ordinary rows, $A^1$ and $B^2$, split by row family as in \us{8} and assign exclusive elements to groups of at most $[d]$ rows each. By the count from \ue{20}, ordinary rows and $A^1$ obtain $p_*$ positions from one label. A $B^2$ row obtains them from the exclusive labels associated to one state, all of the same color. A position occurs at most $[10]$ times per group. For $B^1$ use groups of at most $[d+l_w]$ vertices with the uncapped assignment. Take one exclusive state. It again supplies $p_*$ positions with at most $[10]\Lambda_w$ uses per position in the group. As there are fewer than $2L$ owners the total multiplicity stays below $[3d+5000]$. No further rows need to be activated here.

\head{Reducing to one or two blocks}
In both cases use the same $X$, inner pool threshold and block size threshold as in the middle exit, dropping the counters. On a block request first take an internal neighbor of low base degree into it at $\beta/[k_B(x)+4]$. Next handle outside owners and positions by the multiplicity rules of \us{13}, then try the inner pool and on a miss take an internal neighbor in any block in use. Cancel lists in fully retired blocks. Low degrees and misses cost $O([w-d]J_w\ell)=o([3d+100])$ rounds. Other damage to lists is controlled by \ue{23} and the position request count, so each keeps at least half. Even deducting $2L$ rounds involving owners leaves internal degrees at least $\beta/[k_B(x)+5]$, since $S_0+2d-w\ge5d$. By \ue{B}, normalized early retirement loss in an interval is $O([S+275+2d]/z)$, and $X/\Phi(j)\ge[S+290+2d]$ throughout.

At stopping the one or two remaining blocks have size at least $[S+275+2d]$ each, and fewer than $J_w$ inner pool vertices remain. Make the latter owners too. In the unmarked case give each new owner any $[K_w+580000]$ base neighbors per block and trim old lists to this length. Multiplicity is at most $1+J_w$. Apply \ul{6} since $2w+d\le S_0$ and $w+2d\le S_0$. Only the marked case remains.

\head{Partition by color}
Choose the larger block for the right set $R$ and the other for the left set $L'$. If there is one block put $L'=\varnothing$. All owners keep just a right list. Give each new owner $[P(w)+580000]$ base neighbors on the right of one free color and trim the old lists to this length. Indeed degrees are at least $[S+270+2d-w]$ and $P(w)+d\le9d/2$.

If $L'$ exists, take a largest class of its free coloring for the left clique $A$, of size at least $[S+d+275]$. Fewer than $J_d$ other left vertices have degree below $|A|/(4[d])$ into $A$ in the level-$d$ layer, by \us{1}. Make these owners too, giving them the same right lists as new owners. No vertex of $A$ is removed. If there is no left set use $A=\varnothing$.

For each right vertex list all colors of its incoming labels together with its free color, distinguishing the alphabets. There are at most $[11]$ entries. Independently choose one entry uniformly for each vertex. This partitions $R$ into at most $[d+2]$ right cliques, by the color edge rules. Each list position has probability at least $1/[11]$ of taking the prescribed color, so we can keep $[P(w)+570000]$ positions of every list in a single clique simultaneously. Multiplicity is at most $[3d+5001]$. Do not yet retire any small clique.

\head{The difference of the two sizes}
Continue to write $L'$ for the left set after removing the additional owners. Write $O$ for all owners and define
\[
 \Delta=|R|-|L'|-|O|,\qquad H_0=[6d+900000].
\]
Initially $\Delta\ge-3L$. Use $L'\setminus A$ as pool first. At $\Delta\ge H_0$ switch permanently to all of $L'$, no longer keeping $A$ separate. If $L'$ was empty treat the switch as already made. Test for a switch before stopping with fewer than $J_w$ pool vertices.

On a right request first use an internal neighbor low in base degree towards all of $R$ at $|R|/[k+9]$, with $k=d$ for right vertices and $k=w$ for left vertices. Before the switch, on a request in $A$ first take a left neighbor outside $A$ of low degree into $A$ in the level-$d$ layer at $|A|/[d+9]$. Then handle owners and positions, otherwise try the pool and on a miss take an internal neighbor in $R$. The two successive pools only shrink, so low degrees and misses cost $O(J_w\ell)$ rounds. Use \us{13} for lists without changing their designated right cliques. Each list retains at least half. Owner pairs and pool replies do not decrease $\Delta$, and before the switch an ordinary pool reply to a request in $A$ increases it by two. Thus before switching $A$ loses at most
\[
 O(H_0+L+J_w\ell)=o(|A_{\rm in}|).
\]
Before the switch $|R|\ge|A|+\Delta\gg H_0$, and after it $|R|\ge H_0/2$. Trace the low degrees, applying \ue{23} to replies to owners in $R$. Other losses are only $O(J_w\ell)$, so base degrees into $R$ stay at least $|R|/[k+10]$. Before the switch each left vertex outside $A$ still has at least $|A|/[d+10]$ neighbors in $A$ in the level-$d$ layer. Use the estimates up to a first possible breach, which also verifies all fallbacks.

\head{Applying the many-clique lemma}
Without a switch take $\widehat w=\max(w,3d/2)$ and retain $A$. The fewer than $J_w$ final pool vertices are left loose vertices with at least $[5d+500000]$ neighbors each in $A$. After a switch take $\widehat w=3d/2$ with no left clique, and make the final pool vertices new owners. Since all right cliques are in one level-$d$ group we may use this smaller $\widehat w$ in this case. New owners need not be in the same level-$\widehat w$ group as the right cliques. Put $P_1=\widehat w+3d/2$.

Remove all right cliques of size below $[P_1+321000]$ and then perform the static preparation of Section~\ref{sec:initial-tickets}. With no left clique only the low degrees in the level-$d$ layer need attention. At most $[d+P_1+321004]$ right vertices are removed. No small clique so removed carries an old list, and the further static losses are only $O([d+2]J_d+J_{2d})$. At least one right clique remains. Make every removed right vertex a new owner as well. Each new owner has at least
\[
 [P_1+d+800000]
\]
base neighbors in the remaining right union. For a vertex originally on the right use $|R|/[d+10]$ and $P_1\le7d/2$. Left vertices become new owners at this step only after a switch, when $P_1=3d$ and $|R|/[w+10]$ suffices since $w\le2d$.

For each new owner in turn assign $[P_1+310000]$ positions in one right clique. Skip positions throughout the right cliques already used $[P_1+300000]$ times in these new lists. There are fewer than $[d+P_1+340000]$ such positions. Among the remaining neighbors some right clique supplies the required number. Trim old lists to the same length. Total multiplicity is less than $[P_1+309000]$. The clique sizes and internal degrees now meet \ul{M} with $h=d$ and height $\widehat w$. When $A$ is present, its size and the static ticket conditions also hold. This lemma and the supplement in Section~\ref{sec:left-extra} complete the one-sided exit.

\subsection{Counting the edges}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:upper}]
Sections~\ref{u:10}--\ref{u:12} resolve the two-sided case, and the preceding arguments resolve every one-sided exit from \us{9}. Each play therefore ends at a single vertex. All necessary graph properties hold simultaneously with probability tending to one. The expected total number of ticket edges in Sections~\ref{u:16}--\ref{u:18} is $O(T^3[5000]n^2/[T])$. Add the expectations from Sections~\ref{u:1}, \ref{u:6} and \ref{u:8}, and use Markov's inequality for the sum to fix one graph with all the required properties and the asserted order of edge count. By the parameters in \us{1},
\[
 \begin{aligned}
 \log f(n)&\le 2\log n-(T-10040)\log u+O(\log T)\\
 &=\left(2-\frac{4d}{8d+5d}\right)\log n+O((\log n)^{4/5})\\
 &=\frac{22}{13}\log n+O((\log n)^{4/5}).
 \end{aligned}
\]
Here the fixed additive constants in the denominator defining $u$ and in the edge estimate contribute $O((\log n)/d)$, and the floor in $u$ contributes $o(1)$ after multiplication by $T$. This proves the upper bound.
\end{proof}

\clearpage
\section*{Guide to the notation and the exits}\label{sec:directory}
\addcontentsline{toc}{section}{Guide to the notation and the exits}
\runningtitle{Guide to the notation and the exits}
This page collects notation for the construction. In the global reduction $w$ is the height before a step and $v=w-1$ is the height after it. In a local lemma $w$ is the height of an enclosing group and $h$ the height of a smaller group. The two heights need not be consecutive. Subscripts on $J$ denote heights. We use $[a]=u^a$, $J_a=[a]\lceil100\log n\rceil$ and $L=J_T$.

\subsection*{Following a vertex through the reduction}
\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{23mm}p{100mm}r@{}}
\toprule
Notation & Meaning in the reduction & Location\\
\midrule
$V,\pool,j$ & Number of active vertices, pool of loose vertices, and number of active units. A retired vertex stays in play. & \us{9}\\
$\Phi(j)$ & Divisor for the net mass, chosen so that retiring a smallest unit preserves the normalized lower bound. & \ue{B}\\
$Q,B,\beta$ & A leaf clique, a block and its active size. The blocks are the individual cliques at first, then the surviving parts of level-$d$ groups. & \ue{17}\\
$I,J$ & Active vertices of cliques declared small at earlier levels and at the current level, respectively. & \hyperref[sec:net-mass]{Net mass}\\
$Z,Z_f,Z_p$ & Standby vertices, frozen positions and temporary vertices. All three classes are kept out of the pool. & \ue{18}\\
$g,H,E$ & Height of the least common group of the two sides, $H=g-2d$, and surviving vertices outside the sides. & \hyperref[sec:split-degrees]{Separation}\\
$X_k$ & A batch separated from its side at height $k$, with $2d<k\le3d$. These vertices have type 1. & \hyperref[sec:batches]{Batches}\\
$F,G_i,F^*$ & Scores for a row in one target, for its possible inputs across a group of targets, and for reserved records. & \hyperref[sec:scores]{Scores}, \ue{20}\\
$q',\kappa$ & Length exponent for counting a mark and length exponent for assigning its positions. The triggering row can differ from the row used for assignment. & \ue{21}, \ue{22a}\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Which argument finishes the game?}
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{63mm}p{89mm}@{}}
\toprule
State at the end of the reduction & Continuation\\
\midrule
Both sides reach height $d$ & Use \us{10}. If one side must retain a clique, use \us{11}. A successful trial leads to \us{12}.\\
One side, $S_0/2<w\le3d$ & Use \ul{H3} with $h=d$.\\
One side, $2d<w\le S_0/2$ & Reduce to at most two blocks and apply \ul{smallheight}.\\
One side, $d<w\le2d$, before marking & Use the private lists in \us{19} and the overlapping-list case of \ul{6}.\\
One side, $d<w\le2d$, during marking & Choose a color for each list, partition into cliques and apply \ul{M}. Its last step uses \ul{F} and the score bound \ue{F4}.\\
\bottomrule
\end{tabular}
\end{center}

\head{Three estimates used at several stages}
The union bound for a history of tight sets is \ue{C}. The damage to a given set of positions when an owner chooses a reply at random is bounded in \ue{23}. For a change of ticket level in the last case of the table, \ue{F3} compares the two scores index by index.

\clearpage
\runningtitle{Matching with unrestricted requests}
\section*{Further questions}
\addcontentsline{toc}{section}{Further questions}
The first question is whether $f(n)=n^{5/3+o(1)}$ along the odd integers. The lower bound points to a related problem. Let $a_r(n)$ be the minimum of $e(F_r(\mathcal S))$ over good graphs of order $n$ and their winning strategies, for $n\ge 2r+1$. We have $a_r(n)\le a_{r+1}(n)\le f(n)$ whenever both terms are defined. Does a fixed number of rounds determine the exponent of $f(n)$? It would also be interesting to determine how few rounds suffice for the lower bound of Theorem~\ref{thm:lower}.

\section*{Use of AI and computation}
OpenAI Codex was used extensively in developing and checking proof arguments and in preparing the English text and \LaTeX{} source. Python was used for arithmetic and finite examples during development. The proofs do not rely on an exhaustive computer search or on the output of a numerical solver.

\phantomsection

\end{document}